\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Every integer is a sum of two integers whose product has at most four prime factors},pdfauthor={Vamshi Jandhyala}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}[section]
\theoremstyle{remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\title{Every integer is a sum of two integers\\ whose product has at most four prime factors}
\author{Vamshi Jandhyala}
\date{2 January 2027 (version 3). Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
We prove that every integer $N\ge2$ is $a+b$ with positive integers $a,b$ such that $ab$ has at most four prime factors,
counted with multiplicity. The previous bound valid for every $N$ was $32$, due to de Morais, improving Campbell's $33$; an
AI-generated paper posted by Lawler on 1 January 2027 proves, with the same sieve method, four for even $N$ and five for odd $N$.
For even $N$ the bound four is unconditional, and Li and Shen claim three, using the same hypothesis as our odd case. For odd $N$ we show that every
odd $N$ with $\log(N/2)\ge29$ has more than $N/(330\log^2N)$ representations $N=p+2m$ with $p$ prime, $\Omega(m)\le2$ and
$2pm$ squarefree, and we check every odd $N\le8\cdot10^{12}+1$ by computer. The odd case uses the generalised Riemann
hypothesis for Dirichlet $L$-functions, proved in an unrefereed preprint by OpenAI, which enters only through the location of the
zeros of the completed $L$-functions in the character estimates of both sieves; no other estimate for primes in
progressions is used. Combined with
Li and Shen, every $N\ge2$ is $a+b$ with $\Omega(ab)\le3$ for even $N$ and $\Omega(ab)\le4$ for odd $N$; for odd $N$ the bound
three is a binary problem of Lemoine type, beyond the parity barrier of sieve methods.

Without the Riemann hypothesis we prove the even result above with a squarefree product and at least $N/(320\log^2N)$
representations, the bound five for every odd $N$, and, with an explicit switched sieve and published explicit estimates
for primes in progressions, the bound four for every odd $N\ge e^{18106}$, in the form $N=m+2p$ with $\Omega(m)\le2$, an explicit case of Huixi Li's theorem
on $ap+bP_2$. The unconditional results are computer-assisted:
an explicit weighted sieve of dimension two is certified in integer arithmetic above an explicit threshold, with an
interval-sieve certificate and a direct search below it.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The question}
Split $20$ into two positive parts and multiply them. The split $20=7+13$ gives $7\cdot13=91$, a product of two primes,
while $20=4+16$ gives $64=2^6$, a product of six. Every integer $N\ge2$ can be split in at least one way, and one can ask how few
prime factors the product of the two parts can be made to have, for every $N$ at once. Write $\Omega(n)$ for the number of
prime factors of $n$ counted with multiplicity, so that $\Omega(1)=0$, $\Omega(91)=2$ and $\Omega(64)=6$; the question is how
small $\Omega(ab)$ can be made with $a+b=N$. Goldbach's
conjecture would give $\Omega(ab)\le2$ for every even $N\ge4$, and Lemoine's conjecture, that every odd $N\ge7$ is $p+2q$
with $p,q$ prime, would give $\Omega(ab)\le3$ for odd $N$. Both are far out of reach, and the parity problem of sieve theory
stands in the way of any sieve proof of either. The question is what can be proved for \emph{every} $N$, with no
exceptions and no unspecified thresholds.

Rényi's theorem \cite{Renyi48}, that every large even integer is a prime plus an integer with a bounded number of prime
factors, and Chen's theorem \cite{Chen73}, with at most two, answer the asymptotic form. The first explicit bound valid for
all $N\ge2$ is due to Dudek and Dunn \cite{DD26}, who proved $\Omega(ab)\le40$. Campbell \cite{Campbell26} improved this
to $\Omega(ab)\le33$, with the Friedlander--Iwaniec $\Lambda^-\Lambda^2$ sieve applied to $n(N-n)$ and pre-sieving at
the prime $3$, and de Morais \cite{deMorais26} to $\Omega(ab)\le32$, with a ball-arithmetic certificate. For even $N$ much more is claimed: Li and Shen \cite{LS26} state that every even $N\ge4$ is a prime plus an
integer with at most two prime factors, which gives $\Omega(ab)\le3$ for even $N$. Their proof combines an explicit form of
Chen's theorem for $\log N\ge42.83$ with the verification of Goldbach's conjecture through $4\cdot10^{18}$
\cite[Lemma~2.1]{LS26}, and the explicit estimates behind it use the generalised Riemann hypothesis for Dirichlet
$L$-functions, proved in an unrefereed preprint by OpenAI (December 2026) \cite{OAI384} (the authors cite Alpöge's announced proof \cite{Alpoge26}). On the sieve range they use the ordinary and switched sieve estimates of
the Change of Basis Project \cite{CoB26} and, for $N\ge4\cdot10^{18}$, those of Luo, Song and collaborators \cite{LuoSong26};
under the same hypothesis the first proves the even statement for $4\le N<4.002\cdot10^{18}$ and the second for
$N\ge4\cdot10^{18}$, both in Lean. The paper of Li and Shen is itself a preprint, not yet refereed; Guo, Li, Luo,
Shen and Yan \cite{GLLSY26} build on it. Neither paper treats odd $N$. For large odd $N$, Huixi Li \cite{Li19} proved that $N$ is a
prime plus twice a product of at most two distinct odd primes, which gives $\Omega(ab)\le4$, with no explicit threshold; Li
\cite{Li22} extends this to $ap+bP_2$ with $ap$ and $bP_2$ squarefree, for coprime squarefree $a,b$ and large $N$ coprime to $ab$,
even when $a,b$ are both odd and odd otherwise, and the case $a=2$, $b=1$ gives the other orientation
$N=2p+P_2$. Representations $ap+bP_2$ without the condition that $ap$ and $bP_2$ be squarefree go back to Ross's thesis \cite{Ross76}, as cited in
\cite{RLi23}, which also improves the count. For every odd $N$ the bound $32$ was, as far as we know,
the best available.

On 1 January 2027 Mike Lawler reported on X \cite{Lawler27} that an AI-assisted reconstruction of the numerical sieve of
\cite{J27} had been adapted to this problem, and that its certificates ``support'' the bounds $\Omega(ab)\le4$ for even $N$
and $\Omega(ab)\le5$ for odd $N$, for every $N\ge2$. Later that day a paper with certificate programs appeared in his
repository \cite{Lawler27b}. It proves these bounds by transferring the weighted sieve of \cite{J27} to $n(N-n)$, with
exact-arithmetic certificates, and proves again the three estimates of \cite{J27} that it uses; it states that it is
AI-generated and has not been checked by a human mathematician. It is the first public proof of that statement. Theorem~\ref{thm:main}
below, found independently of it and with its own certificates, proves a stronger form: the product can be taken
squarefree, with a lower bound for the number of representations and size conditions on its prime factors. What is new
here is the bound four for odd $N$: for every odd $N$ under the generalised Riemann hypothesis, and without it above an
explicit threshold.

\subsection{Results}
Throughout, logarithms are natural. For an integer $N$ put $h=1$ if $N$ is even and $h=2$ if $N$ is odd.

\begin{theorem}\label{thm:main}
For every integer $N\ge2$ there are at least
\[
 \frac{N}{320\log^2N}
\]
unordered pairs $\{a,b\}$ of positive integers with $a+b=N$, $ab$ squarefree and
\[
 \Omega(ab)\le\begin{cases}4,&N\text{ even},\\5,&N\text{ odd}.\end{cases}
\]
One may require at the same time that every odd prime factor of $ab$ exceeds $N^{1/50}$ and that all but at most one of
them exceed $N^{1/8}$. Among these pairs at least $N^{1/50}/10$ can be chosen so that the odd parts of their products
are pairwise coprime.
\end{theorem}

For odd $N$ the pairs have the form $b=2m$ with $m$ odd, so $ab=2m(N-2m)$ and the prime $2$ occurs exactly once. For even
$N$ both summands are odd. In both cases the theorem is a statement about the product $F=m(N-hm)$ of two linear forms in
an odd variable $m$: it asserts that $F$ is squarefree with $\Omega(F)\le4$ for many $m$. The method gives this in short
intervals and progressions, and for other pairs of linear forms.

\begin{theorem}\label{thm:interval}
Let $N\ge2$, and let $I\subseteq(0,N)$ be an open interval of length $H\ge N^{499/500}$. At least $H/(160h\log^2N)$
integers $b\in I$ have the form $b=hm$ with $m$ and $a=N-b$ odd, $ab$ squarefree, $\Omega(ab)\le4+\one_{N\text{ odd}}$,
every odd prime factor of $ab$ greater than $N^{1/100}$, and all but at most one greater than $N^{1/8}$. More generally, let
$d\ge1$ be an integer and $r$ an odd integer with $\gcd(r(N-hr),d)=1$. If $H\ge dN^{499/500}$, at least
$H/(160hd\log^2N)$ such $b\in I$ satisfy in addition $m\equiv r\pmod{2d}$.
\end{theorem}

\begin{theorem}\label{thm:weighted}
Let $N\ge2$. Let $\alpha,\beta$ be coprime positive integers with $N\equiv\alpha+\beta\pmod2$ and $\gcd(N,\alpha\beta)=1$.
Let $m_*,a_*$ be odd integers with $\alpha m_*+\beta a_*=N$, and $d\ge1$ an integer with $\gcd(m_*a_*,d)=1$. For an integer
$k$ put
\[
 m=m_*+2\beta dk,\qquad a=a_*-2\alpha dk,\qquad F=ma .
\]
Let $I\subseteq(0,N)$ be an open interval of length $H\ge(\alpha\beta d/h)N^{499/500}$. Then at least
$H/(160\alpha\beta d\log^2N)$ integers $k$ give $\alpha m\in I$, $F$ squarefree, $\Omega(F)\le4$, every prime factor of $F$
greater than $N^{1/100}$, and at most one prime factor of $F$ at most $N^{1/8}$. When $H=N$, $\alpha\beta=h$ and $d=1$, the
bound $N^{1/100}$ may be replaced by $N^{1/50}$.
\end{theorem}

Both factors $m,a$ are positive and odd when $\alpha m\in I$, since then $\beta a=N-\alpha m\in(0,N)$. Theorem~\ref{thm:interval}
is the case $(\alpha,\beta)=(h,1)$, $m_*=r$, $a_*=N-hr$ of Theorem~\ref{thm:weighted}, and Theorem~\ref{thm:main}, apart
from its last sentence, is the case $I=(0,N)$, $d=1$: each unordered pair arises from at most two values of $m$ when $h=1$
and from one when $h=2$. As a further example, Theorem~\ref{thm:weighted} applies to $3m+5a=N$ for every even $N$ coprime to
$15$ with $N\ge15^{500}$.

The sieve gives nothing below four prime factors of $F$, but direct computation goes much further in a finite range.

\begin{proposition}\label{prop:finite}
Every even $N$ with $8\le N\le10^7$ is a sum of two distinct odd primes. Every odd $N$ with $3\le N\le10^{11}+1$, apart
from $N=3,5,7,9,15$, is $p+2q$ with $p,q$ distinct odd primes; whenever such a representation exists, one exists with
$q\le2719$, and $2719$ is needed for $N=92\,635\,306\,249$. Consequently $\Omega(ab)\le3$ with $ab$ squarefree is attainable
for every odd $N$ with $3\le N\le10^{11}+1$ (use $a=N-2$, $b=2$ for the five exceptions).
\end{proposition}

The even statement and its record $3\,807\,404=751+3\,806\,653$ are classical: they are the records of the least prime in a
Goldbach partition \cite[Table~4]{OeSHP14}, \cite{OEIS025018}, and we recomputed them independently. Juh\'asz and coauthors
\cite{Juhasz23} verified Lemoine's conjecture, every odd $N>5$ is $p+2q$ with $p,q$ prime (allowing $q=2$ and $p=q$), through $10^{13}$,
and studied the least summands. The records $2719$ and $3617$ of Propositions~\ref{prop:finite} and~\ref{prop:finite2} are
terms of Pfoertner's sequences \cite{OEIS195353} of records of the least doubled prime $q$ in $N=p+2q$ (2011, checked
through $10^{13}$; the entry as displayed on 2 January 2027 reports an extension by Liu through $10^{15}$). His companion
sequences \cite{OEIS194828} record the least undoubled prime $r$ in $N=r+2s$, with largest record $9157$ in Pfoertner's
range; so for $27471<N$ in that range the doubled prime $s$ exceeds $N/3>r$, and the two primes are distinct and odd. The
restriction to distinct odd primes in Propositions~\ref{prop:finite} and~\ref{prop:finite2} therefore also follows from
these computations and a small check. Our searches, through $10^{11}+1$, $4\cdot10^{12}+1$ and $8\cdot10^{12}+1$ for
Propositions~\ref{prop:finite}, \ref{prop:finite2} and~\ref{prop:finite3}, are independent of them, and none of these
external computations is used in any proof.

For odd $N$ a different sieve, with one summand prime, gives four factors for all large $N$, as Li proved \cite{Li19,Li22}, and,
with a longer computation, in a larger finite range.

\begin{theorem}\label{thm:chen}
Let $N$ be odd with $\log N\ge18106$. Then more than $N/(100\log^2N)$ primes $p<N/2$ with $p\nmid N$ have $m=N-2p$
squarefree with at most two prime factors, each at least $N^{1/10}$. In particular $N=m+2p$ with $2pm$ squarefree and
$\Omega(2pm)\le4$.
\end{theorem}

\begin{proposition}\label{prop:finite2}
Every odd $N$ with $3\le N\le4\cdot10^{12}+1$, apart from $N=3,5,7,9,15$, is $p+2q$ with $p,q$ distinct odd primes and
$q\le3617$, and $3617$ is needed for $N=2\,929\,019\,798\,513$.
\end{proposition}

Theorem~\ref{thm:chen} is an explicit form of the case $a=2$, $b=1$ of Huixi Li's theorem on $ap+bP_2$ \cite{Li22}, the
orientation $N=2p+P_2$, which has no explicit threshold; Li's earlier theorem \cite{Li19} is the other orientation
$N=p+2P_2$, that of Theorem~\ref{thm:odd} below. Theorem~\ref{thm:chen} uses, besides the Mertens estimate, the explicit linear sieve of Bordignon, Johnston and Starichkova
\cite{BJS25}, explicit estimates for primes in progressions with exceptional zeros \cite{Bordignon21,Platt16} and an explicit
Bombieri--Vinogradov inequality \cite{AH15}; it uses no form of the Riemann hypothesis. Together with
the verification of Lemoine's conjecture through $10^{13}$ \cite{Juhasz23}, which gives $\Omega(ab)\le3$ there, without any form of the
Riemann hypothesis it leaves $\Omega(ab)\le4$ unproved only for odd $N$ with $10^{13}<N<e^{18106}$. A
computation of Shimizu \cite{Shimizu26}, not independently checked, reports Lemoine representations for every odd $N$ with
$5<N<2\cdot10^{15}$.

The gap is closed by a second switched sieve, in which the generalised Riemann hypothesis for Dirichlet $L$-functions
replaces the estimates for primes in progressions. This hypothesis is proved in an unrefereed preprint by OpenAI
\cite[Corollary~1.2]{OAI384}, whose machine-checked Lean statements pass an independent verification \cite{SutherlandERH},
and we use it as a theorem.

\begin{theorem}\label{thm:odd}
Let $N$ be odd with $\log(N/2)\ge29$. Then more than $N/(330\log^2N)$ primes $p$ satisfy $N=p+2m$ with $m>1$,
$\Omega(m)\le2$ and $2pm$ squarefree.
\end{theorem}

The Riemann hypothesis enters only through the location of the zeros of the completed $L$-functions of primitive
characters, in the zero sums \textup{(O1)}--\textup{(O3)} and the explicit formula \eqref{o:explicit} of Section~\ref{sec:odd}, which
give the character estimates of both the ordinary and the switched sieve; the other analytic input is the explicit Mertens
estimate again.

Theorem~\ref{thm:odd} is an explicit form, under the generalised Riemann hypothesis, of Huixi Li's theorem \cite{Li19}
that every large odd integer is a prime plus twice a product of at most two distinct odd primes.

\begin{proposition}\label{prop:finite3}
Every odd $N$ with $5\le N\le8\cdot10^{12}+1$ is $p+2m$ with $p$ prime, $\Omega(m)\le2$ and $2pm$ squarefree; one can take
$m>1$ unless $N\in\{5,7,9,15\}$.
\end{proposition}

Since $2e^{29}<8\cdot10^{12}$, Theorem~\ref{thm:odd} and Proposition~\ref{prop:finite3} together give the following.

\begin{theorem}\label{thm:allodd}
Every odd $N\ge5$ is $p+2m$ with $p$ prime, $\Omega(m)\le2$ and $2pm$ squarefree. Hence every integer $N\ge2$ is $a+b$
with positive integers $a,b$ and $\Omega(ab)\le4$; for odd $N$ the product can be taken squarefree, and $N=3=1+2$.
\end{theorem}

With Li and Shen's even result \cite{LS26}, which uses the same hypothesis, the bound becomes $\Omega(ab)\le3$ for even
$N$ and $\Omega(ab)\le4$ for odd $N$. For odd $N$ the next step is out of reach of sieve methods as they stand. Indeed $ab$ is even, so
$\Omega(ab)\le3$ forces $\{a,b\}=\{p,2q\}$ with $p,q$ primes, or one of $a,b$ to be $1$, $2$ or $4$ with the other, $N-1$, $N-2$ or
$N-4$, having at most three, two or one prime factors respectively, or $N\in\{3,9\}$. Integers with at most three prime
factors have density zero, so for almost all odd $N$ the bound three is exactly Lemoine's conjecture, a binary problem of the
kind the parity barrier puts out of reach of the sieve.

The two statements $N=p+2P_2$ and $N=2p+P_2$ are the two one-sided relaxations of Lemoine's conjecture. An AI-generated
draft sent by Lawler on 2 January 2027 \cite{Lawler27c} transfers Section~\ref{sec:odd} to the second: under the same
hypothesis, and assuming the estimates of Section~\ref{sec:odd} and the finite computations of
Proposition~\ref{prop:finite2} and Subsection~\ref{ss:odd12}, every odd $N\ge5$ is $2p+m$ with $\Omega(m)\le2$. It does not
change the bound for $\Omega(ab)$.

\subsection{Method, and what is adapted}
The proof is computer-assisted and follows the explicit weighted sieve of \cite[Theorem~4]{J27}, written there for Euler's
form $N=a^2+2m$ with a single quadratic polynomial. Here the sifted sequence is the product of two linear forms, which changes
the local structure: for an odd prime $p\nmid\alpha\beta d$ the two factors each vanish on one class; if $p\nmid N$ these are
two root classes, with one lift each modulo $p^2$ giving $p^2\mid F$, while if $p\mid N$ the two classes coincide and the
whole class has $p^2\mid F$; this collision also appears in
\cite[\S3]{Campbell26}. The argument has three overlapping ranges: a direct
count for $N\le5\cdot10^6$; an interval sieve certificate in $376$ blocks; and, for $\log X\ge87$, a weighted sieve that keeps
integers with exactly one small prime factor, with a single trigonometric square majorising both weights. For Theorems 1--3 the only external
analytic input is an explicit Mertens estimate of Dudek and Johnston \cite[Lemma~A.1]{DJ25}. No theorem on Goldbach or
Lemoine representations is used, and in particular the even case does not rest on \cite{LS26}.

The logarithmic charge in \eqref{s:strategy} is Richert's weight, in the form derived in \cite[\S3]{Franze11}, and the
scale-invariant Poisson model of Section~\ref{sec:law} is classical \cite[\S2]{ABT99}. Its finite certified form, with the
Bernoulli--Poisson construction, the truncation and the certified recurrence, is taken from \cite[\S10.6]{J27}, and Sections~\ref{sec:scale}--\ref{sec:lower} as a whole follow
\cite[\S\S10.4--10.7]{J27}, with the local densities and parameters of Section~\ref{sec:setup} in place of those for
Euler's form. Relative to \cite{J27} the new parts are: the treatment of the two linear forms and of the primes dividing $N$; general
intervals, progressions and weighted equations; the size conditions on the prime factors; a quartic single-hit weight and new
cut-offs; a sharper bound for the peak of the smoothing kernel; a split of the cost of square divisors at $e^{2w}$, which
sieves the expensive repetitions instead of bounding them without a sieve; and the selection argument for pairwise coprime products.
All numerical steps are certified with integer and rational arithmetic.

\subsection{Organisation}
Section~\ref{sec:setup} fixes the two linear forms, the ranges and the analytic input. Section~\ref{sec:finite} gives the
direct checks and the proof of Proposition~\ref{prop:finite}, and Section~\ref{sec:middle} the interval sieve.
Sections~\ref{sec:scale}--\ref{sec:lower} prepare the weighted sieve, which Section~\ref{sec:large} completes.
Section~\ref{sec:coprime} proves the last assertion of Theorem~\ref{thm:main}, and Section~\ref{sec:chen} proves
Theorem~\ref{thm:chen} and Proposition~\ref{prop:finite2}. Section~\ref{sec:odd} proves Theorem~\ref{thm:odd} and
Proposition~\ref{prop:finite3}. Section~\ref{sec:limits} records a model computation on why the weighted sieve stops short
of four factors for odd $N$, and Section~\ref{sec:lean} describes a Lean formalisation of the logical skeleton.
Appendix~\ref{app:comp} lists the programs and their outputs. The programs, their outputs and the Lean files are in the
folder \texttt{two-almost-primes-every-n} of the GitHub repository \texttt{jvvk/mathematics} and in the Zenodo archive
doi:10.5281/zenodo.25887049; the Hexagon source holds only the \LaTeX.

\section{Set-up}\label{sec:setup}

\subsection{The strategy}
If a squarefree integer $F$ has at least five prime factors, then for every $Y>1$
\begin{equation}\label{s:strategy}
 \sum_{p\mid F,\ p<Y}\Big(1-\frac{\log p}{\log Y}\Big)\ \ge\ 5-\frac{\log F}{\log Y},
\end{equation}
since the terms omitted from the sum over all prime divisors are nonpositive. The number of bad values of $F$ can therefore be
bounded above by counts in single residue classes, with a separate allowance for square divisors. Section~\ref{sec:middle}
uses candidates free of every small prime factor. At very large scales it becomes important to keep also the candidates with
exactly one small prime factor. Sections~\ref{sec:scale}--\ref{sec:lower} prepare the two estimates this needs: a square of a
trigonometric polynomial that bounds a weighted count from above, and lower bounds, obtained by telescoping over successive
primes, for the integers with no small prime factor or exactly one. Section~\ref{sec:large} combines them, including the cost
of square divisors, into a surplus that is positive uniformly in the scale. Figure~\ref{fig:charge} shows the weights
behind \eqref{s:strategy} in the form used there.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.95cm,y=2.2cm,>=stealth]
 \fill[black!6] (0,-0.6) rectangle (1,1.1);
 \fill[black!14] (1,-0.6) rectangle (5.2,1.1);
 \draw[->] (0,0) -- (8.6,0) node[right] {$t=\log p/w$};
 \draw[->] (0,-0.6) -- (0,1.25);
 \draw[thick] (0,1) -- (8,{1-8/5.2});
 \node[right] at (3.3,0.62) {$1-t/y$};
 \foreach \x/\l in {1/1,5.2/y}{\draw (\x,0.03) -- (\x,-0.03) node[below] {$\l$};}
 \node[below left] at (0,0) {$0$};
 \node[above] at (0.5,1.1) {\small prefix};
 \node[above] at (3.1,1.1) {\small charge primes};
 \node[above] at (6.9,1.1) {\small $p\ge Y$};
 \filldraw (0.55,{1-0.55/5.2}) circle (1.8pt);
 \draw[<-] (0.62,0.84) -- (1.5,-0.45) node[right,align=left,font=\small] {single hit $r$, weight $a_r^2$};
 \node[align=left,font=\small] at (6.9,0.45) {terms here\\ are $\le0$};
\end{tikzpicture}
\caption{The weights in the main inequality \eqref{a:9}. A prime factor $p$ of $F$ with $\log p=tw$ contributes
$1-t/y$. If $F$ is squarefree with $\Omega(F)\ge5$, these contributions, summed with multiplicity over all prime factors,
are at least $5-\log F/(yw)$. Factors in the unshaded region $p\ge Y$ contribute at most $0$, and a product of positive weight
has at most one factor in the prefix (a single hit $r$, kept with weight $a_r^2$). So the charge primes must carry at least
$W_0$ or $W_r$, and the sieve shows that on average they cannot. The prefix boundary is drawn schematically; Section~\ref{sec:scale}
defines it by the product scale.}\label{fig:charge}
\end{figure}

\subsection{The two linear forms}\label{ssec:forms}
Sections~\ref{sec:setup}--\ref{sec:coprime} prove Theorem~\ref{thm:weighted}; Theorems~\ref{thm:main} and~\ref{thm:interval}
were reduced to it in Section~\ref{sec:intro}, apart from the last sentence of Theorem~\ref{thm:main}. The odd results of
Sections~\ref{sec:chen} and~\ref{sec:odd} are proved separately. The conditions $\alpha m\in I$ and $k\in\Z$ confine $k$ to an open interval of length
\[
 T=\frac H{2\alpha\beta d}\ge\frac{N^{499/500}}{2h}.
\]
On it $0<m,a<N$, and squaring $\alpha m-\beta a$ gives $4\alpha\beta F\le(\alpha m+\beta a)^2$, so
\[
 F\le\frac{N^2}{4\alpha\beta}\le\frac{N^2}{4h}.
\]
The parity condition forces $h\mid\alpha\beta$, and $H\le N$ gives $\alpha\beta d/h\le N^{1/500}$.

For an odd prime $p$ call a residue class of $k$ modulo $p$ a \emph{root} if $p\mid F$ on it. If $p\nmid\alpha\beta d$ both
slopes $2\beta d$ and $-2\alpha d$ are units modulo $p$, so each factor vanishes on exactly one class. The two classes coincide
exactly when $p\mid N$, and then $p$ divides both factors, so $p^2\mid F$ on the whole class. Otherwise there are two distinct
roots, and on each exactly one class modulo $p^2$ gives $p^2\mid F$. If $p\mid d$ there are no roots, since
$\gcd(m_*a_*,d)=1$. If $p\nmid d$ divides $\alpha$, then $a\equiv a_*$ is constant modulo $p$ and nonzero, because $\beta a_*\equiv N$ and
$\gcd(N,\alpha\beta)=1$, so only $m$ has a root; symmetrically, if $p\nmid d$ divides $\beta$, then $m\equiv m_*\not\equiv0$
and only $a$ has a root. In both cases there is one root with a single lift. In all cases a prime $p\mid N$ has at most one
actual root class and a prime $p\nmid N$ at most two lifts modulo $p^2$. We enlarge the set of roots arbitrarily to two
distinct classes for every odd prime, and call membership of either a \emph{hit}; a hit may be artificial, and all estimates
below allow for this. Since $m$ and $a$ are odd the prime $2$ plays no role. Every odd prime dividing $\alpha\beta d$ is at most
$N^{1/500}$, so every prime above that size has unit slopes; this covers every prime that can cause a repetition after the
size conditions imposed below.

\subsection{Ranges}
From now on $q=101/100$. The proof uses three overlapping ranges.
\begin{itemize}
\item $N\le5\cdot10^6$: direct computation (Section~\ref{sec:finite}).
\item $X=T$ with $q^{1320}\le X\le q^{8840}$: an interval-sieve certificate (Section~\ref{sec:middle}).
\item $X=T/2$ with $\log X\ge87$: the weighted sieve (Sections~\ref{sec:scale}--\ref{sec:large}).
\end{itemize}
They overlap since $(5\cdot10^6)^{499/500}>4\cdot10^6$, so that $T>10^6>q^{1320}$ beyond the direct range, and
$8840\log q>87.7>87+\log2$. These comparisons are checked in \texttt{prior.py} and \texttt{prep.py}. The letter $X$ changes
meaning between the second and third ranges.

\subsection{The analytic input}
For Theorems~\ref{thm:main}--\ref{thm:weighted} the only external number-theoretic input is the following explicit Mertens estimate of Dudek and Johnston
\cite[Appendix, Lemma~A.1, (A.1)--(A.2)]{DJ25}. With $M(x)=\prod_{p\le x}(1-1/p)^{-1}$ over all primes and $\gamma$ Euler's
constant,
\[
 e^\gamma\log x<M(x)<e^\gamma\log x+2e^\gamma/\sqrt x\qquad(2\le x\le4\cdot10^9),
\]
\[
 \frac{e^\gamma\log x}{1+0.841/(\log x)^3}\le M(x)\le\frac{e^\gamma\log x}{1-0.841/(\log x)^3}\qquad(x\ge\exp(22)).
\]
In words: the product of $(1-1/p)^{-1}$ over the primes up to $x$ is $e^\gamma\log x$, with an explicit relative error. Part
(A.2) is Vanlalngaia's Theorem~5 \cite{Vanlalngaia17} at $\eps=-1$. We use the lemma including its finite part (A.1). No
linear or higher-dimensional sieve theorem is assumed.

Since $e^{22}<4\cdot10^9$ the two ranges overlap. For $x\ge95000$ the ratio $M(x)/(e^\gamma\log x)$ lies between $1/1.00008$
and $1.0006$, also for left limits, because $0.841/22^3<0.00008$, $\sqrt{95000}>308$, $\log95000>11$ and
$2/(308\cdot11)<0.0006$. Taking logarithms of the ratio of left limits and using $-\log(1-t)\ge t$ and
$2(0.0006+0.00008)<0.002$ shows that the sum of $2/p$ over the primes in $[u,v)$ is at most twice the logarithm of the ratio of $\log v$ to
$\log u$, plus $0.002$:
\begin{equation}\label{s:mertens}
 \sum_{u\le p<v}\frac2p\le2\log\frac{\log v}{\log u}+0.002\qquad(v>u\ge95000).
\end{equation}

\section{The direct range and the finite proposition}\label{sec:finite}

\subsection{The direct range}
Let $N\le5\cdot10^6$. Then $N^{1/500}<25/24$, so $\alpha\beta d=h$ and $d=1$. Interchanging the factors if necessary and
reflecting the interval, we may take $\alpha=h$, $\beta=1$, and the progression runs through all odd $m$. An interval of length
$H\ge N^{499/500}>24N/25$ inside $(0,N)$ contains $(N/25,24N/25)$. Also $N^{1/50}<3$ and $N^{1/8}<7$, so the size conditions
hold whenever $15\nmid F$, $F$ is odd and $F$ is squarefree. The program imposes this stronger sufficient condition; it is not
equivalent (for $N=8$, $F=3\cdot5$ meets the size conditions).

The program \texttt{direct.c} adds one at every multiple of every prime power $p^j\le10^7$ and flags the multiples with
$j\ge2$. When the outer loop reaches an index $p\ge2$ whose count is still zero, $p$ is prime, since every composite has a
smaller prime divisor. Counts are at most $23$ and the next power is at most $10^{14}$, within $64$-bit arithmetic. For each
$N$ and each $h$ the program scans the odd $m$ with $N/25<hm<24N/25$, testing $\Omega(m)+\Omega(a)\le4$ with $a=N-hm$, that
neither repetition flag is set, that $3$ and $5$ do not both divide $F$, and that $\gcd(m,a)=1$ by successive remainders. The
gcd test excludes exactly the repetitions across the two factors. It requires $\lceil N/(160h\,l^2)\rceil$ successes, with
$l=1,6,10$ for $3\le N\le1000$, $1000<N\le36000$ and $N>36000$ respectively, these being lower bounds for $\log N$ (checked
in \texttt{prep.py}); for $N=2$ one success suffices since $\log2>1/2$. All $2\,500\,000$ even and $2\,499\,999$ odd inputs
pass (\texttt{direct.out}).

\subsection{Proof of Proposition~\ref{prop:finite}}
For the even statement and for odd $N\le10^7$, the first loop of \texttt{direct.c} scans the odd $m\ge3$ with $hm<N$ until
$m$ and $a$ are distinct primes or the candidates run out, and prints every exception; the exceptions are $N=2,4,6$ and
$N=3,5,7,9,15$.

For odd $10^7<N\le10^{11}+1$ the program \texttt{finite.c} indexes the odd number $2i+1$ by $i$. It sieves the odd primes up
to $320000$ by marking from the square of each successive unmarked integer, which suffices since
$320000^2>10^{11}+1$. In blocks of $64\cdot65536$ indices it sets all bits, clears the bit of $1$, and marks the odd
multiples of each odd prime $p$ from $p^2$ in steps of $p$ indices; by the smallest-divisor argument the surviving bits are
exactly the odd primes in the block. For each $64$-index word a mask selects the targets $5\cdot10^6\le i\le5\cdot10^{10}$,
and the program ANDs it with the complement of the prime bitmap shifted by $q$ places, for successive odd primes $q$, until no
selected bit remains. The bit used at $i$ is then the bit at $i-q$, which tests whether $N-2q$ is prime. Writing $q=64j+s$ with
$0\le s<64$, the word $j$ places back is shifted by $s$, the low $s$ bits coming from the preceding word. Assertions check
$q\le16384$, so $256$ retained words of the previous block suffice; the first block contains no targets and
$N>3\cdot16384$, so $N-2q>q$. Words are unsigned $64$-bit, every shift count lies in $[0,63]$, and index arithmetic stays below
$10^{12}$ in magnitude. The population count and a final assertion cover all $49\,995\,000\,001$ required indices
(\texttt{finite.out}); the largest $q$ needed is $2719$, against $743$ below $10^7$. To show that $2719$ is needed,
\texttt{record.py} tests the successive odd primes $q\le2719$ for $N=92\,635\,306\,249$ by trial division of $q$ and $N-2q$ up
to their square roots, and the first success,
\[
 92\,635\,306\,249=92\,635\,300\,811+2\cdot2719,
\]
is at the $396$th odd prime (\texttt{record.out}). None of this is used in the proofs of the theorems. \qed

\section{The interval sieve}\label{sec:middle}
In this section $X=T$, so that
\[
 N\le(2hX)^{500/499},\qquad F\le hX^2(2hX)^{2/499}.
\]
For a half-open interval of length $x$ let $S$ be the number of \emph{survivors}, the integers of the interval hitting no class
at the primes of a given initial list of odd primes, and put $V=\prod(1-2/p)$ over the list. Let $U(x)$ and $D(x)$ be upper
bounds for $S/x-V$ and $V-S/x$ respectively, uniformly over intervals and classes, both initially $1/x$. Appending a prime $p$
gives valid bounds
\[
 V'=V(1-2/p),\qquad U'(x)=U(x)+\frac2pD\Big(\frac xp\Big),\qquad D'(x)=\min\Big(V',\,D(x)+\frac2pU\Big(\frac xp\Big)\Big).
\]
Indeed subtract the counts in the two new classes: each class is a progression, an interval of length $x/p$ with two forbidden
classes at each old prime, by invertibility. The cap follows from $S\ge0$. The same holds in a class to any modulus coprime to
the list. The bounds also hold for open intervals: an open interval of length $x$ contains the same integers as a half-open
interval of length at most $x$ and at least $x-1$, so the initial discrepancy is still at most $1/x$, and the pullback of an open
interval to a progression is again an open interval.

The $376$ blocks are indexed by $i=1320,1340,\dots,8820$, with $e=i+20$, and cover $q^i\le X\le q^e$. Sieve by the odd primes
below the first prime $z>q^{\max(140+\lfloor i/10\rfloor,\,\lceil(i+180)/8\rceil)}$, and put
\[
 b=\min\big(\lfloor0.72i\rfloor,\lfloor0.8i\rfloor-300\big),\qquad A=2e+108,\qquad W=5b-A,\qquad j_0=\lfloor\log_qz\rfloor .
\]
Here $b$ is an exponent. Since $q^{70}>2$ and $e\le8840$,
\[
 \log_qN<(e+140)\tfrac{500}{499}<e+160,\qquad\log_qF<2e+70+\tfrac{2(e+140)}{499}<A .
\]
The program checks $2b>e+160$, $8j_0\ge e+160$, $j_0<b<i$ and $W>0$. In particular every prime factor of a survivor exceeds
$N^{1/8}$.

Store the bounds at thresholds $x\ge q^k$, starting from $q^{-k}$. For $h_p=1+\lfloor\log_qp\rfloor$ the old index $k-h_p$
serves for $x/p$; when it is negative use the deficit bound $V$, which holds since $S\ge0$, and the excess bound $1+pq^{-k}$. With the final list put
$G=V-D_i$ and $H_j=V+U_{i-j-1}$. Then $S/X\ge G$, and a single class of a further prime in the bin $q^j\le p<q^{j+1}$, $j<b$,
contains at most $XH_j/p$ survivors.

Call a survivor \emph{bad} if $F$ is not squarefree or $\Omega(F)\ge5$. Charge primes $z\le p<q^b$ dividing $F$, in bin $j$,
as follows: for $p\nmid N$ charge $b-j$, raised to at least $W$ if $p^2\mid F$; for $p\mid N$ charge $W$ on its one actual
class; and charge $W$ for a common divisor $p\ge q^b$ of the two factors. These are all possible repetitions in that range,
since $p^2>N$ there. Every bad survivor is charged at least $W$: repetitions directly, and in the squarefree case by summing
$b-\log_qp$ over the prime factors with multiplicity and dropping the nonpositive terms, as in \eqref{s:strategy}. The
following amounts bound the total charge divided by $X$.
\begin{enumerate}
\item Allow two classes per prime with coefficient $C_j=(b-j)H_j$, costing $\sum_{j=j_0}^{b-1}C_j\sum_{q^j\le p<q^{j+1}}2/p$;
including the whole first bin only increases this. Below the bin $J=\lfloor\log_q100000\rfloor$ use the explicit primes, and
from $J$ on use
\[
 \sum_{j=J}^{b-1}\big(2C_j/j+0.002(C_j-C_{j-1})_+\big),
\]
with predecessor $0$ at the start. Indeed $q^J>95000$, and \eqref{s:mertens} bounds the mass on each run of consecutive bins
by the sum of $2/j$ plus $0.002$, since $\log(1+1/j)\le1/j$; integrating over the heights of the coefficients, the number of
runs above a height is the number of upward crossings. The same applies to the upward-rounded coefficients.
\item For $p\mid N$ in these bins add $\lfloor(e+160)/j_0\rfloor\max_{j_0\le j<b}(W-2(b-j))_+H_jq^{-j}$. The number of such
primes is bounded because their product divides $N$, and the first item already allowed twice the ordinary charge. At most one
prime $p\ge q^b$ divides $N$, so add $W(q^{-b}+q^{-i})$ by the unsieved bound for one class.
\item For $p\nmid N$ with $z\le p\le P=100000$ and $2h_p\le i$, the lifts cost at most an additional
$2(W-(b-h_p))_+(V+U_{i-2h_p})/p^2$; using $h_p$ in place of $h_p-1$ only increases this, and irrelevant primes may be included.
For the remaining lifts add $2W(1/(P-1)+q^{b-i})$, and $2W/(p_0-1)$ if a first prime $p_0\le P$ from $z$ on fails
$2h_p\le i$. This sums the unsieved bound $2W(1/p^2+1/X)$ over the remaining primes, by integral comparison and because there
are fewer than $q^b$ of them.
\end{enumerate}
If $\mathcal T$ is the total, at least $X(G-\mathcal T/W)$ good integers remain. All arrays in \texttt{prior.py} are scaled by
$10^{32}$; powers of $q$ are enclosed by directed division, reciprocal powers are bounded above, bins are checked against both
enclosures (no positive integral power of $q$ is an integer), $V$ is enclosed, and $U,D$ are upper bounds computed by the
displayed recursion with upward division. The test $A/b+\mathcal T/(bG)<5$, with $G,W>0$, is $\mathcal T<WG$. The count
coefficient is rounded down using
\[
 \frac{X(G-\mathcal T/W)\log^2N}{H/(\alpha\beta d)}\ \ge\ \frac{(WG-\mathcal T)\,i^2}{4W\cdot101^2},
\]
since $X=H/(2\alpha\beta d)$ and $\log N\ge\log X\ge i\log q>i/101$. The output is
\begin{verbatim}
R = 5 blocks = 376 max = (49972, 8820, 72707, 6350)
min count coefficient in millionths, i = (16345, 8820)
\end{verbatim}
so all blocks pass with maximum test value $4.9972<5$, and the count coefficient is at least $0.016345>1/160$. This proves
Theorem~\ref{thm:weighted} in the middle range, with every prime factor of $F$ above $N^{1/8}$.

\section{A scale for primes}\label{sec:scale}
For the rest of the proof $X=T/2=H/(4\alpha\beta d)$, with $T$ the length of Section~\ref{ssec:forms}. In
Sections~\ref{sec:scale}--\ref{sec:large} several letters ($q$, $B$, $L$, $C$, $K$, $P$, $Q$, $T$, $U$, $W$, and $h$, $d$
inside expectations and scale ratios) are reused with meanings fixed locally; we follow the names in the programs of
Appendix~\ref{app:comp}, so that each inequality can be matched with the line of code that certifies it. Put $c=0.9125$. For each prefix of the odd primes define
\[
 V=\prod(1-2/p),\qquad w=c/\sqrt V .
\]
Write $w_0(p),w_1(p)$ for the values before and after a prime $p$ is appended. Its segment $(w_0,w_1]$ has mass
\[
 \lambda_p=\int_{w_0}^{w_1}\frac{2\,du}u=-\log(1-g_p),\qquad g_p=2/p .
\]
Thus $g_p\le\lambda_p\le g_p/(1-g_p)$, and $\lambda_p/g_p\le1+1/(p-2)$ by the logarithm series. We need
\begin{equation}\label{a:2}
 \log p\le w_0(p)\quad(p\ge7),\qquad(\log3-w_0(3))_++(\log5-w_0(5))_+<0.22,
\end{equation}
and also $\log p\ge d\,w_1(p)$ in each row of the following table.
\[
\begin{array}{ccc}
 \text{minimum }w_1&d&\text{additional lower bound on }p\\\hline
 5.4&0.970&199\\
 10&0.997&199\\
 11&0.999&59000\\
 16&0.9997&59000
\end{array}
\]
The program \texttt{prep.py} checks these for primes up to $100000$. Above this,
\[
 w_1(p)=\frac{cM(p)}{2\sqrt{C(p)}},\qquad C(p)=\prod_{3\le r\le p,\ r\text{ prime}}\big(1-(r-1)^{-2}\big),
\]
and likewise with left limits for $w_0$. The product $C(p)$ through $p<100000$ lies in the interval
$[0.660162345,\,0.660162346]$, and the tail
multiplies it by at least $0.99998$, by summing reciprocal squares over integers. Using the estimate of
Section~\ref{sec:setup} together with $1.78107<e^\gamma<1.78108$, one obtains \eqref{a:2} and the first three rows of the
table by substitution, as checked in \texttt{prep.py}; for example, the two comparisons for large primes are
\[
 (0.9125\cdot1.78107/1.00008)^2>4\cdot0.6601625,\qquad(0.9125\cdot1.78108\cdot1.0006\cdot0.999)^2<4\cdot0.6601618\cdot0.99998,
\]
using the lower and upper bounds for $M(x)/(e^\gamma\log x)$ respectively; the identity for $w_1$ follows from
$1-2/r=(1-1/r)^2(1-(r-1)^{-2})$. For the last row, the preceding row gives $\log p\ge15.984>15.9$, so $\sqrt p>2800$ and the
upper bound $1.0006$ improves to $1.00009$ in both ranges of the Mertens estimate; the same squared comparison with $1.00009$
and $0.9997$ succeeds. In particular the segments extend to infinity.

The certifications in \texttt{prep.py} are elementary. Products are rounded outward at scale $10^{30}$ and integer square
roots are used. After extracting a power of two, $\log((1+t)/(1-t))=2\sum_{i\text{ odd}}t^i/i$ is summed through $i=79$
with $0\le t\le1/3$; the tail is at most $2(1/3)^{81}/(1-1/9)$. In fixed point the input loses less than one unit, each odd
power loses at most the previous error divided by $9$ plus $3$ units by multiplication, and division loses less than one
further unit per term. An allowance of $10^6$ units covers all errors, including the multiple of $\log2$. For $n=10^6$,
integral comparison gives $H_n-\log n-1/n\le\gamma\le H_n-\log n$, each scaled harmonic term losing less than one unit; the
logarithm computed by the exact fraction series and then floored loses less than two units (in the upper comparison the
harmonic sum has at least two exact terms); the program allows two units for it in the lower comparison for $\gamma$
and in the upper enclosure of $\log100$. Exponentials use terms through $100$, giving lower bounds for nonnegative
arguments; at arguments up to $1$ the tail is at most $2/101!$, covered by the slack in the upper comparisons.

\section{Smooth counting and a square majorant}\label{sec:smooth}
Let $K_x$ be the density of the sum of $12$ independent uniform random variables on $[-x/12,x/12]$. We use the count
$\sum_{k\in\Z}K_x(k-b)f(k)$ with an arbitrary centre $b$. Restricting to a class modulo $d$ replaces $x$ by $x/d$, changes
the centre and multiplies the count by $1/d$, by scaling. In the application $x=X$ and $b$ is the midpoint of the interval for $k$; the density vanishes outside its open
support, which has length $2X=T$, and at its endpoints, so only admissible $k$ carry weight. Moreover
\begin{equation}\label{a:sup}
 \sup K_x=K_x(0)=\frac{655177}{277200\,x}<\frac{2.4}x .
\end{equation}
Indeed, averaging an even function that is nonincreasing on the positive half-line over $[t-a,t+a]$ preserves both properties
(compare the parts gained and lost as $t\ge0$ increases); apply this starting from one uniform density. For the value at $0$,
rescale to the sum of twelve uniform variables on $[0,1]$ at the point $6$. Its distribution function at $u$ is
$\frac1{12!}\sum_{j=0}^{12}(-1)^j\binom{12}j(u-j)_+^{12}$: the simplex of nonnegative coordinates with sum at most $u$ has volume
$u_+^{12}/12!$, and coordinates above $1$ are excluded by inclusion and exclusion. Differentiate at $6$ and multiply by $6/x$
(checked in \texttt{prep.py}).

\begin{lemma}\label{lem:smooth}
Let $P(k)$ be a finite sum of exponentials $e(k\theta)$ with rational frequencies of reduced denominators at most $D$, and
let $\E_0$ denote the average over a common period. If $D^2\le x/6$, then
\begin{equation}\label{a:3}
 \sum_kK_x(k-b)|P(k)|^2\le(1+0.000005)\,\E_0|P|^2 .
\end{equation}
\end{lemma}

\begin{proof}
The Fourier transform of the density is $(\sin(\pi xt/6)/(\pi xt/6))^{12}$, by integrating the uniform density and
multiplying. For a frequency difference $\alpha$, the sum of the twisted samples $\sum_kK_x(k-b)e(\alpha k)$ is a sum over
$t\in\Z-\alpha$ of these transforms times unimodular phases, by periodising $K_x(u-b)e(\alpha u)$ with period one and
evaluating at zero. (Integration over a period gives the indicated Fourier coefficients, which are absolutely summable; a
continuous periodic function with zero coefficients vanishes, since its convolutions with the Fej\'er kernels
$n^{-1}|\sum_{j=0}^{n-1}e(jt)|^2$ vanish and tend uniformly to the function, the kernels having integral one and tending
uniformly to zero away from the integers.) Combine equal frequencies modulo $1$. In a fixed row of the expanded square the
frequency differences, including all integer translates, have spacing at least $1/D^2$, by cross multiplication. The term at
zero gives the diagonal. All others have absolute row sum at most $2\sum_{n\ge1}(\pi n)^{-12}<0.000005$, using $\pi>3$ and
integral comparison. Then $2|ab|\le|a|^2+|b|^2$ and orthogonality over the period give \eqref{a:3}.
\end{proof}

The same calculation on a single progression of step $d$ bounds the relative error from the density $1/d$ by
$2.2(2d/x)^{12}$. Another bound for that progression is $1/d+6/x$, obtained by conditioning on $11$ of the uniforms and
counting in an interval of length $x/6$.

\subsection*{A probabilistic parametrisation} Take any prefix of the odd primes, optionally omitting one prime other than $3$ and
$5$. Keep the full scale $w$, and write $V_*$ for the product over the active primes. Let $I_p(k)$ be the indicator of a hit
at $p$. Under $\E_0$ the indicators are independent with probabilities $g_p$, by the Chinese remainder theorem. Separately
form a random set $D'$ by independent inclusions with probabilities $g_p$ over the full prefix; extra randomness is allowed.
Given a nonnegative random variable $h$ with positive mean, vanishing unless the product of the active primes in $D'$ is at
most $\sqrt{x/6}$, put
\[
 P(k)=\frac{\E\big[h\prod_{p\in D'\ \mathrm{active}}(1-I_p(k)/g_p)\big]}{\E h}.
\]
Its frequencies satisfy the condition of \eqref{a:3}, since each term is periodic modulo the corresponding product. It
equals $1$ at no hit, and at a single active hit $r$ it equals
\begin{equation}\label{a:4}
 1-\frac{\E[h\mid r\in D']}{\E h}.
\end{equation}
Moreover
\begin{equation}\label{a:5}
 \E_0P^2\le V_*\frac{\E h^2}{(\E h)^2}.
\end{equation}
In fact the products for distinct active subsets are orthogonal, by their zero-mean factors. The squared norm for a subset
$S$ is $\prod_{p\in S}(1-g_p)/g_p$, and the probability of $S$ is $V_*$ divided by this norm. Squaring the coefficients
gives \eqref{a:5} by the conditional mean-square inequality. Dummy randomness, including any omitted prime, causes no
difficulty.

\section{A finite distribution that works at every scale}\label{sec:law}
The following construction supplies $h$ and makes all computations independent of the number of large primes. Use a grid of
size $1/B$ and bounds $L\le w\le H'$, where $H'=0$ in the code denotes an unbounded upper endpoint. The variable $J$ is a
nonnegative integer.

On a segment of labels $t=u/w$ place random points with intensity $2\,dt/t$. Precisely, on disjoint pieces use independent
Poisson counts whose means are the masses, with points independently distributed according to the normalised mass on each
piece; it suffices to split at the finitely many prime and grid boundaries. A count of mean $a$ has probabilities
$e^{-a}a^n/n!$, and sums over disjoint pieces are Poisson with the summed means, by multiplying generating functions.
Include a prime when its segment contains a point. The resulting probabilities are exactly $1-e^{-\lambda_p}=g_p$.
\begin{itemize}
\item \emph{Finite upper endpoint.} Handle the first $24$ odd primes, through $97$, by independent Bernoulli choices, or the
whole prefix if it is shorter. Each selected prime adds $\lceil B\ell_p/L\rceil$ to $J$, where $\ell_p$ is the upper bound
for its logarithm in \texttt{initial.txt}. For a short prefix set $q=B$; otherwise set $q=\lfloor B\underline w_0(101)/H'\rfloor$
using the tabulated lower bound $\underline w_0(101)$. Use points on $(q/B,1]$ for the remaining primes, retaining extra
points before their segments as dummy points. Each point in $((j-1)/B,j/B]$ adds $j$ to $J$. By \eqref{a:2} the logarithm of
the selected product is at most $wJ/B$.
\item \emph{Infinite upper endpoint.} Use $q=1$, with the same grid points above $1/B$ for all primes, including dummy points
as needed. On the parts of the prime segments below $1/B$ use independent points with the same intensity, without adding them
to $J$, and write $U$ for the sum of $Bt$ over these points. Only labels above $c/w>0$ are needed. Discard the event $U>20$
by setting $h=0$ there. Its probability is below $10^{-13}$: conditioning on the Poisson counts and using their exponential
series,
\[
 \E e^{2U}\le\exp\Big(2\int_0^1(e^{2t}-1)\frac{dt}t\Big),\qquad\int_0^1(e^{2t}-1)\frac{dt}t=\sum_{n\ge1}\frac{2^n}{n!\,n}\le2+1+\frac{e^2-5}3<4,
\]
so the probability is below $e^{-32}<10^{-13}$. On the retained event the logarithm of the product is at most
$w(J+20)/B+0.22$, by \eqref{a:2}. The event is independent of $J$.
\end{itemize}

For a lower threshold $s\le\log x/w$, truncate $h$ to $J\le i$, with
\begin{equation}\label{a:6}
 i=\Big\lfloor\frac B2\Big(s-\frac{1.80}L\Big)\Big\rfloor\qquad\text{or}\qquad i=\Big\lfloor\frac B2\Big(s-\frac{2.24}L\Big)\Big\rfloor-20
\end{equation}
in the finite and infinite cases respectively; the program rounds the subtracted fraction upward first. The support
condition of \eqref{a:5} follows, since $\log6<1.80$.

\subsection*{Certifying the law} The function \texttt{Law} in \texttt{large.cpp} uses the scale $10^{18}$ for probabilities,
$H_0=10^{14}$ for logarithms, $R=10^9$ for $L,H'$ and $Q=10^{12}$ for the final quantities; all arrays have index at most
$4B$. For the point part alone the generating function is
\[
 (q/B)^2\exp\Big(\sum_{j=q+1}^B2\log\frac j{j-1}\,z^j\Big),
\]
and differentiation gives the recurrence
\[
 kP_k=\sum_{j=q+1}^{\min(k,B)}2j\log\frac j{j-1}\,P_{k-j}\qquad(k\ge1),
\]
where $P_k$ is a probability and the constant coefficient is $(q/B)^2$. The code encloses the multiplier via
$4j\sum_{n\text{ odd}}(2j-1)^{-n}/n$ through $n=39$. Before multiplication by $4j$, $50$ units of $1/H_0$ cover the $20$ floored
powers and divisions (the iterated power floors are exact floors of the scaled powers), and the omitted tail is less than one
unit, since $2j-1\ge3$. Then each Bernoulli convolution is applied in descending index order; all increments are
nonnegative, so no term beyond the array can affect an entry. The arrays \texttt{low} and \texttt{high} use floors and
ceilings throughout, and their total difference in probability units is checked to be at most $10^{-7}$.

For an index $i$, let $C_i,M_i,U_i$ denote the stored values in real units: the zeroth, first and second moments of $J/B$ on
$J\le i$ for the lower masses, rounded down, down and up respectively to $1/Q$. If $h$ is the truncation indicator,
\eqref{a:3}--\eqref{a:6} bound the smooth no-hit count divided by $V_*$ by $1.00001/C_i$, allowing also for the discarded
event.

\section{Lower bounds for zero and one hit}\label{sec:lower}
For full prefixes containing $3$ and $5$, still allowing one omission other than these, let $E_+$ and $E_-$ be the positive
parts of the relative excess and deficit of the smooth no-hit count compared with $V_*$, uniformly over the classes and the
centre. The parameter is $s=\log x/w$.

If $F(r)$ bounds the opposite error at all earlier stages with parameter at least $r$, then for $s\ge3.2$,
\begin{equation}\label{a:7}
 E_\pm\le10^{-10}e^{-(s-3.2)}+s^{-2}\int_s^\infty2tF(t-1)\,dt .
\end{equation}
To see this, start immediately after $5$. By the progression bound after Lemma~\ref{lem:smooth}, the initial error in final
units is at most $(w/w_1(5))^2\cdot2.2(30e^{-ws})^{12}$, since the survivors there form a union of classes modulo $15$. This
decreases in $w\ge w_1(5)>2$ and is bounded by the first term of \eqref{a:7}, using $e^{6.4}>600$. Telescope the changes of the
unnormalised error at fixed $x$. At a new active prime subtract the counts in its two classes, using scale $x/p$ in each; the
change for an upper bound uses a lower bound there, and conversely. The coefficient of the opposite relative error, after
dividing by the final product, is at most
\[
 w^2(2/p)/w_0(p)^2=s^{-2}\int_{\log x/w_1(p)}^{\log x/w_0(p)}2t\,dt .
\]
Omitting a prime can only decrease the ratio of the earlier to the final product, and its own step is skipped. Throughout each
integration segment $\log(x/p)/w_0(p)\ge t-1$, by \eqref{a:2}. These segments are disjoint up to endpoints. For each new active prime $p$, the earlier classes pulled back along either class
modulo $p$ still come in pairs, since $p$ is invertible modulo every earlier prime, so the assumed uniform bound applies inside
each such progression. This proves
\eqref{a:7}, and shows that its right side evaluated at a threshold is valid for every larger parameter.

First, $E_-\le\min(1,e^{8-s})$, and $E_+\le e^{8-s}$ for $s\ge7$. The deficit bound $1$ holds since counts are nonnegative. Induct on the length of
the prefix, using \eqref{a:7} for the upper error from $7$ and for the lower error from $8$, with $F(t-1)=e^{9-t}$. After
division by $e^{8-s}$ the integral contributes $2e(s+1)/s^2<0.89$, and the initial term suffices by itself at the first stage.

The procedure \texttt{tables} in \texttt{large.cpp} refines this as follows. All entries are bounds at thresholds
$s\ge i/T$, where $T=1000$ is a grid denominator from here to the end of Section~\ref{sec:large}. For $3200\le i\le6000$, first make an upper-error cap, the maximum of $1.00001/C_{i'}-1$ with $i'$ the
index in \eqref{a:6}, over the following cases.
\begin{itemize}
\item Prefixes of lengths $2$ through $23$, with their tabulated scale endpoints and $B=600$.
\item From the lower endpoint for length $24$, successive blocks $[L,\lfloor1.06LR\rfloor/R]$, the next start being the
previous end, while $L<300$, with $B=1100$.
\item For $w\ge300$, the infinite case with $B=9000$.
\end{itemize}
Initialise the deficit table \texttt{D} by the exponential bound, using $(1+1/T)^{-1}\ge e^{-1/T}$ and upward rounding. The
transform applied to an opposite table $F$ in real units is
\[
 10^{-10}+\frac{10^{-6}T^2+\sum_{j=i}^{30T-1}(2j+1)F_{j-T}}{i^2}.
\]
This uses the left threshold on each cell in \eqref{a:7} and the original exponential bound for the tail,
$\int_{30}^\infty2te^{9-t}\,dt=62e^{-21}<10^{-6}$. In $30$ passes, set \texttt{A} to the transform of \texttt{D} from index
$3200$, taking the minimum with the cap where available, and decrease \texttt{D} by taking its minimum with the transform of
\texttt{A} from index $4200$. Each pass uses established bounds; there is no limiting argument. Selected entries of the output,
in units of $10^{-12}$, are
\begin{verbatim}
s*1000=3200 U=1625844797821 D=1000000000000
s*1000=5249 U=330094362628 D=315278460757
s*1000=6249 U=77393982204 D=79678225437
s*1000=7249 U=12826265723 D=12763420909
\end{verbatim}

\section{The main weighted inequality}\label{sec:large}
Assume $\log X\ge87$. Put $v=7.25$, $v_0=7.2498$ and $y=5.2$. Take the shortest prefix with scale $w\ge\log X/v$; thus
$w\ge12$. The last prime of the prefix is at least $59000$, so by the ratio of scales and $7.25\sqrt{1-2/59000}>7.2498$,
\[
 v_0w\le\log X\le vw .
\]
Use the full prefix, with product $V=(c/w)^2$, and smooth weights of radius $X$ centred as in Section~\ref{sec:smooth}. Divide
all smooth counts in this section by $V$. Fix a block $L\le w\le H'$, or $w\ge L$, as in the function \texttt{score}. Write
\[
 m_0=2v+0.03+2.11/L,\qquad Y=e^{yw},\qquad W_0=5-m_0/y,\qquad W_r=4-(m_0-\log r/w)/y .
\]
Since $N\le(4hX)^{500/499}$, $F\le4hX^2(4hX)^{2/499}$ and $\log8<2.1$,
\[
 \frac{\log N}w\le\Big(7.25+\frac{2.1}{12}\Big)\frac{500}{499}<7.45,\qquad
 \frac{\log F}w\le2v+\frac{2v}{499}+\frac{2.1(1+2/499)}L<m_0 .
\]
We run the calculation with the cut-off $\rho=0.08$ below. We also run it separately for the full interval, $H=N$,
$\alpha\beta=h$, $d=1$: then $X=N/(4h)$ and $F\le4hX^2$, and we use $m_0=2v+2.1/L$ and $\rho=0.155$ instead, recomputing
$W_0,W_r$. In either case $W_0$ and $W_r$ are lower allowances for products with five prime factors; the smaller product bound
of the full interval lets us drop more of the small primes.

Give each integer $k$ a weight $b(k)$ equal to $1$ if it has no hit, $a_r^2$ if it has exactly one hit, at the prime $r$, and
zero otherwise, where
\begin{equation}\label{a:8}
 A(t)=t(0.59+0.09t-0.16t^2+0.05t^3),\qquad a_r=\big(A(w_0(r)/w)-1/(r-2)-6/Q\big)_+
\end{equation}
when $w_1(r)\ge5.4$, $w_1(r)/w\ge\rho$ and $w_0(r)/w\ge1/B$, and $a_r=0$ otherwise. On $[0,1]$ the function $A$ is increasing
with $0<A'<1$, since $0.59-0.48>0$ and $0.59+0.18+0.2<1$, and $A(t)/t\le0.59+0.09t-0.11t^2<0.61$. We have $0<W_0<2.22$ and
$0<W_r<1.405$ on this range.

Call the primes beyond the prefix and below $Y$ \emph{charge primes}. At every admissible $k$ with $F$ squarefree and
$\Omega(F)\ge5$,
\begin{equation}\label{a:9}
 b(k)\begin{cases}W_0&\text{no hit},\\W_r&\text{one hit at }r,\\0&\text{otherwise}\end{cases}
 \ \le\ b(k)\sum_{p\text{ charge},\ p\mid F}\Big(1-\frac{\log p}{yw}\Big).
\end{equation}
Indeed the sum over all prime factors with multiplicity is $\Omega(F)-\log F/(yw)$; the omitted larger terms are
nonpositive, and for a single hit, even an artificial one, the prefix contributes at most $1-\log r/(yw)$. We bound the right
side over all integers from above, and the left side from below after excluding all nonsquarefree products.
Figure~\ref{fig:charge} shows the two sides. The surplus
measures how much weight must lie on squarefree products with at most four prime factors.

\subsection{The left side before exclusions}
The no-hit contribution is at least $W_0(1-D_{\lfloor Tv_0\rfloor})$. At a single hit $r$, require survival at every other
prime and apply the previous subsection with $r$ omitted, in each of its two classes. This gives the lower bound
\[
 a_r^2W_r\frac{g_r}{1-g_r}\big(1-D_{\lfloor T(v_0-\log r/w)\rfloor}\big).
\]
A different valid deficit bound may be used at each label. In particular $g_r/(1-g_r)\ge\lambda_r$, and on the segment of the
prime in the variable $t=u/w$ we have $\log r/w\le t$. Thus we may integrate pointwise lower bounds against the mass
$2\,dt/t$, even when the segment crosses grid boundaries; equivalently, each pointwise bound for the coefficient of the mass
holds for the full single-prime count divided by $\lambda_r$.

For the cell $[j/B,(j+1)/B]$ inside $[0,1]$ use only $j\ge\max(\lceil\rho B\rceil,\lceil5.4B/L\rceil)$. Let $t,t_1$ be the
lower endpoint rounded down and the upper endpoint rounded up, in units $1/Q$. Throughout the cell $w_1(r)\ge5.4$ and
$w_1(r)/w\ge\rho$, by the exact endpoint test. Use $d=0.997$ if $tL\ge10$ after downward rounding and $d=0.970$ otherwise, and the lower bound $p_*\ge199$ for $r$
given by the maximum of $199$ and the rounded-down exponential of $d\min(20,tL)$ (the program \texttt{ex} sums through $60$
terms with downward rounding, capping at $10^8$). By Section~\ref{sec:scale}, $\log r/w\ge dt$. Also
\[
 w_0(r)/w\ge t\sqrt{1-2/r}\ge t\big(1-1/(p_*-1)\big),
\]
The exact grid endpoint is at least $0.08$, and $0.08(1-1/198)>1/B$ for every grid used, which gives the grid condition of
\eqref{a:8}. Use this lower argument in $A$, subtract $1/(p_*-2)+10/Q$, and take the positive part to bound $a_r$ from below.
The function \texttt{shape} rounds down: at an argument in units $1/Q$ the linear and quadratic terms inside the parentheses
each lose less than one unit, the cubic term, computed with two floored products and a division by $20$, less than $1.1$
units, and the outer product less than one, a total below $4.1/Q$, or $5.1/Q$ if the argument is first floored, since
$0<A'<1$. The remaining factors are bounded below by
\[
 4-(m_0-dt)/y,\qquad1-D_{\lfloor T(v_0-t_1)\rfloor}.
\]
The mass of the cell is at least $2/(j+1)$. These are the terms summed in \texttt{single}.

\subsection{A joint upper bound for the right side}
For each charge prime $p$, each of its at most two classes gives a smooth sum with scale $x=X/p$ and multiplier $1/p$. Use its
segment in the same coordinate $t=u/w$, now above $1$. On the whole segment
\[
 \delta t\le\log p/w\le t,\qquad\delta=0.9997\ (L\ge16),\quad\delta=0.999\ (L<16).
\]
In the cell with endpoints $t,t_1$ rounded as above, take $s=v_0-t_1$ in \eqref{a:6}. We bound the smooth sum of $b$ at this
smaller scale by $V$ times a number $K_i$ depending on the index $i$ in \eqref{a:6}, uniformly for every such class.

Set $C=C_i$, $M=M_i$ and $\mu=\lfloor QM/C\rfloor/Q$. Use the random variable
\begin{equation}\label{a:10}
 h=\one_{J\le i}\big[1+\kappa(\mu-J/B)\big],
\end{equation}
also zero on the discarded event of the previous subsection. Here $\kappa$ is a real slope (called \texttt{k} in
\texttt{score}). Choose $0\le\kappa\le1$ with $\kappa(i/B-\mu)\le1$; this makes \eqref{a:10} nonnegative and nonincreasing in
$J$. The code checks these conditions, $C\ge0.1$ and $\mu<3$.

For every integer $1\le j\le\min(i,B)$ let $A_j$ be the downward evaluation of $A(j/B)$ in \texttt{ar}. Choose the slope so that
\begin{equation}\label{a:11}
 C_{i-j}+10^{-6}-\kappa\big[M_{i-j}+(\lfloor Qj/B\rfloor/Q-\mu)C_{i-j}\big]\le(1-A_j)C .
\end{equation}
The bracket is \texttt{den} in units of $1/Q^2$, and the excess at slope zero is \texttt{num} in those units. The program
checks that the denominators are nonnegative, ignores nonpositive excesses, and otherwise takes the maximum of the required
slopes, rounding the numerator up and the denominator down before an upward division. For $j>i$ a shift by $j$ kills
\eqref{a:10}.

The following error details connect \eqref{a:11} with \eqref{a:4}. Temporarily ignore the discarded event and write $h_0(J)$
for \eqref{a:10}. The true mean is at least $C-6/Q$. Indeed on the lower masses the total is between $C$ and $C+1/Q$, the first
moment between $M$ and $M+1/Q$, and $0\le M-\mu C\le C/Q$; additional masses contribute nonnegatively. The true expectation of
$h_0(J+j)$ is at most the left side of \eqref{a:11} minus $5\cdot10^{-7}$: the coefficient of the mass is at most $4$, the first
moment enters with a nonpositive sign, and the extra probability beyond the lower masses is at most $10^{-7}$; the rounding of
the mass adds at most $4/Q$. Consequently
\begin{equation}\label{a:12}
 \E h_0(J+j)\le(1-A_j)\,\E h_0(J).
\end{equation}

For an eligible single hit $r$, all points in its segment belong to the point part of the law: $r\ge199$, and in the unbounded
case its segment starts at or above $1/B$. Let $j=\lceil Bw_0(r)/w\rceil$; each such point adds at least $j$. The indicator of
inclusion is bounded by the number of points in the segment. For a Poisson count $Z$ of mean $a$,
$\E[Zf(Z)]=a\E f(Z+1)$, by shifting the series. Apply this on the separate pieces of the segment, conditioning on all other
counts. Monotonicity, independence of the discarded event and \eqref{a:12} give
\[
 \frac{\E[h\mid r\in D']}{\E h}\le\frac{\lambda_r}{g_r}(1-A_j).
\]
Since $0\le A(j/B)-A_j\le5.1/Q$ by the rounding rules and $0<A'(t)<1$, the quantity \eqref{a:4} is at least $a_r$ whenever
$a_r>0$. At no hit it is $1$. Hence $P^2\ge b$ everywhere. This is why the two types of integers can share one upper bound.

For the numerator in \eqref{a:5}, expanding the square on the lower masses gives
\[
 \E h^2\le C+\kappa^2(U_i-\mu^2C)+4\cdot10^{-6}.
\]
In detail, the linear cross term is at most $6/Q$, since $\mu C\le M$; in the quadratic term the rounding of the total mass
adds at most $9/Q$; and the extra probability contributes at most $16\cdot10^{-7}$. The discarded event only decreases the
numerator. For the denominator, $\E h\ge(1-10^{-13})(C-6/Q)$. Thus a valid cost, including \eqref{a:3}, is
\begin{equation}\label{a:13}
 K_i=1.00001\,\frac{C+\kappa^2(U_i-\mu^2C)+4\cdot10^{-6}}{C^2}.
\end{equation}
The program rounds this up, checking that the rounded variance term is nonnegative. All computed costs are at most $8$.

Use $g_p\le\lambda_p$ and integrate the cost over the segments of the charge primes. The upper bound for the charge is
\begin{equation}\label{a:14}
 \sum_{j\ge B,\ \delta j/B<y}\frac2j\big(1-\delta t/y\big)K_{i(v_0-t_1)} ,
\end{equation}
with $t,t_1$ again the rounded endpoints of the cell. For every label in the segment of a charge prime the corresponding cell
bounds the contribution of the entire prime per unit of $g_p$. Thus splitting segments and including extra nonnegative terms
are valid, and $2/j$ bounds the mass of the cell from above.

\subsection{The cost of the exclusions}
Here the separation into two linear factors is useful. All losses below are deductions from the left side of \eqref{a:9}, in
smooth units divided by $V$ and \emph{multiplied by $w$}; only terms of positive weight matter. For an eligible single hit,
\[
 W_ra_r^2\le1.405\,(0.61/0.97)^2(\log r/w)^2\le0.56\,(\log r/w)^2,
\]
and $\sum_{p\mid N}\log p\le\log N<7.45w$. There are six contributions.
\begin{enumerate}
\item \emph{A single hit $r\mid N$.} Count only the artificial class. There is one actual class, and the two classes received
identical lower allowances, so its removal costs at most half the allowance of that prime: before multiplication by $w$, at
most $W_ra_r^2/(r-2)$, using $g_r/(1-g_r)=2/(r-2)$. This is a deduction from the guaranteed lower bound and needs no upper
estimate for the actual class. Since $r\ge199$, $\log199<5.3$ and $\log t/(t-2)$ decreases there, the loss is at most
$0.56\cdot7.45\cdot5.3/197$.
\item \emph{A single hit $r\nmid N$.} A repetition requires one of two classes modulo $r^2$; in each require no other hit.
Since $\log r\le w$ the parameter for the estimate with $r$ omitted is at least $v_0-2>5.249$, and Section~\ref{sec:lower}
bounds the normalised count of the two classes by $2(1+0.5)/(r^2(1-2/r))<3.1/r^2$. Summing over odd integers $r\ge199$, and
using that the decreasing function $(\log t)^2/t^2$ has integral over $[r-2,r]$ at least twice its value at $r$, the loss is at
most
\[
 \frac{0.56\cdot3.1}{11}\cdot\frac{5.3^2+2\cdot5.3+2}{2\cdot197}.
\]
\item \emph{A charge prime $p\mid N$.} There is one class to exclude, and at most seven such primes since $\log p\ge0.999w$.
By \eqref{a:13} and the cost check the normalised smooth sum of $b$ over one class is at most $8/p$, without the factor
$1-\log p/(yw)$, and the left multiplier is at most $2.22$. Since $we^{-0.999w}$ decreases and $e^{10.989}>59000$, the loss is
at most $2.22\cdot8\cdot7\cdot11/59000$.
\item \emph{Charge primes $p\nmid N$ with $p\le e^{2w}$.} Use the two lifts modulo $p^2$, at scale $X/p^2$, where the parameter
is at least $v_0-4=3.2498$. The majorant built for the charge cell $j=4B$ in \eqref{a:14} serves: this cell occurs since
$4\delta<y$, its rounded upper endpoint $t_1$ is at least $4$, so its index is built for a parameter below $3.2498$; and the
proofs of $P^2\ge b$ and of \eqref{a:13} use only a lower bound for the parameter and are uniform in the classes and the centre.
Its cost is at most $8$, so the two lifts cost at most $16/p^2$ in units of $V$. Summing over integers from $e^{0.999w}$, the loss
is at most $2.22\cdot16w/(e^{0.999w}-1)\le2.22\cdot16\cdot11/58999$.
\item \emph{Charge primes $p\nmid N$ with $p>e^{2w}$.} Ignore the hit conditions and use $b\le1$. Each lift has smooth count at
most $1/p^2+6/X$, there are fewer than $Y$ such primes, and $Y/X\le e^{-2.04w}$. The loss is at most
\[
 \frac{4.44w^3}{c^2}\Big(\frac1{e^{2w}-1}+6e^{-2.04w}\Big).
\]
\item \emph{Primes $p\ge Y$.} Here $p^2>N$, so a square divisor requires a common prime factor of $m$ and $a$, which divides
$N$; there is at most one. Ignoring the hit conditions on its class costs at most $2.22\,w^3c^{-2}(e^{-5w}+6e^{-7w})$.
\end{enumerate}
The last two expressions decrease for $w\ge11$; all six bounds are evaluated at $w=11$, which is weaker than $w\ge12$. Rounded
up in millionths by \texttt{prep.py} they are
\[
 112242,\quad16299,\quad23179,\quad6623,\quad10,\quad1,
\]
with sum $158354<170000$. Dividing by $w$, a deduction of $0.170/L$ suffices in every block. Splitting item 4 from item 5 at
$e^{2w}$ keeps the unsieved bound away from the most expensive repetitions.

\subsection{The final certificate}
The loop calling \texttt{score} in \texttt{large.cpp} starts at $L=12$, takes $H'=\lfloor1.02LR\rfloor/R$, and continues from
$H'$ until reaching or passing $1500$, with $B=1700,2200,3200$ for starting values below $40$, from $40$ to below $100$, and from
$100$ respectively. A last block $L=1500$, $H'=0$, $B=18000$ covers all $w\ge1500$. Each block gives one row for the general
case and one for the full interval. The first and last pairs of rows are
{\footnotesize\begin{verbatim}
L H B base singleton charge loss margin
12000000000 12240000000 1700 2144233550708 339355540438 2465800924428 14166666667 3621500051
12000000000 12240000000 1700 2150087357346 340886662224 2465800924428 14166666667 11006428475
1500000000000 0 18000 2177349009496 438773663305 2612841854624 113333334 3167484843
1500000000000 0 18000 2183045870833 433009472031 2612841854624 113333334 3100154906
blocks 245 minimum general 3167484843 full 3100154906
\end{verbatim}}
The first two columns have scale $10^9$ and the last five $10^{12}$. The program adds the lower bounds for the base and the
single-hit contribution (computed with the upward-rounded $m_0$) and subtracts the upper bounds for the charge and the loss. The
margin exceeds $0.0031$ in all $245$ blocks. The functions \texttt{down} and \texttt{up} are floor and ceiling of nonnegative
quotients, \texttt{mul} and \texttt{hi} lower and upper scaled products, and \texttt{ceilratio} an upward scaled quotient;
intermediate products use signed $128$-bit arithmetic with trapping on overflow, each narrowing division checks that its result
fits, and indices from the cut-off calculation are checked against the array bounds. The program \texttt{audit.py}
recomputes the grid coverage, the base terms, the losses and the margins of all $490$ rows in rational arithmetic.

By \eqref{a:9} the surplus comes from $k$ with $F$ squarefree, $\Omega(F)\le4$ and positive weight. A prime beyond the prefix
has $\log p\ge0.999w>(\log N)/8$. At most one prefix prime divides a product of positive weight, and then
$\log r\ge0.97\rho w>0.01\log N$ by \eqref{a:8}, and $>0.02\log N$ in the full-interval calculation. By \eqref{a:sup} each such
$k$ contributes at most $2.22\cdot2.4/(XV)$. Hence their number is at least
\[
 \frac{0.0031\,XV}{2.4\cdot2.22}\ \ge\ \frac{0.0031\,c^2\cdot7.24^2}{4\cdot2.4\cdot2.22}\cdot\frac H{\alpha\beta d\log^2N}
 \ >\ \frac H{160\,\alpha\beta d\log^2N},
\]
using $X=H/(4\alpha\beta d)$ and $\log N\ge\log X\ge7.24w$; the last comparison is in \texttt{prep.py}. With
Sections~\ref{sec:finite} and~\ref{sec:middle} this proves Theorem~\ref{thm:weighted}, and hence Theorem~\ref{thm:interval}
and Theorem~\ref{thm:main} except for its last sentence. \qed

\section{Pairwise coprime products}\label{sec:coprime}
Take $H=N$, $\alpha=h$, $\beta=d=1$ and write $D=N^{1/50}$. If $D\le10$ one pair suffices. Otherwise $\log N>115$, so we are in
the smooth range with $w>15$ and $D\le e^{0.149w}$. Give every good $k$ of the full-interval calculation its left-hand weight
in \eqref{a:9} times $K_X(k-b)/V$, with $b$ the centre, keeping only positive weights. Their total exceeds $0.0031$: on bad $k$
the left side of \eqref{a:9} is at most the right side, which is nonnegative everywhere, so the surplus is carried by good $k$.
We bound the total weight of the good $k$ for which a given prime divides $F$.
\begin{itemize}
\item \emph{A prefix prime $r$.} Positive weight with $r\mid F$ requires a single hit at $r$ with $t=\log r/w\ge0.97\cdot0.155
>0.15$. At scale $X/r$ the parameter is at least $6.2498$, where the upper error of Section~\ref{sec:lower} is below $0.08$.
Omitting $r$ as in item 2 above gives at most
\[
 0.56\,t^2\,\frac{2\cdot1.08}{r-2}\le1.23\,t^2e^{-tw}\le1.23\cdot0.15^2e^{-0.15w}<\frac{0.028}D,
\]
since $r=e^{tw}\ge199$ and $t^2e^{-tw}$ decreases for $t\ge0.15$, $w>15$.
\item \emph{A charge prime $p$.} By \eqref{a:13}, in at most two classes, the total is at most $2.22\cdot16/p<36e^{-0.999w}$.
\item \emph{A prime $p\ge Y$.} The two unsieved classes give at most $4.44(w/c)^2(e^{-5w}+6e^{-7w})<36e^{-0.999w}$, since
$4.44\cdot7(w/c)^2e^{-4w}$ decreases and is below $36$ at $w=15$.
\end{itemize}
Choose any remaining $k$ and delete every $k'$ whose product shares a prime factor with that of $k$. This deletes $k$ itself,
since $F>1$ for $N>3$, and the other ordering of the same pair. The product of $k$ has at most one prefix prime and at most four
prime factors in all, so the deleted weight is below $0.028/D+144e^{-0.999w}<0.029/D$, using $e^{0.85\cdot15}>144000$ (checked
in \texttt{prep.py}). Repeating until nothing remains selects more than $0.0031D/0.029>D/10$ pairs whose products have pairwise
coprime odd parts. \qed

\section{Odd \texorpdfstring{$N$}{N} above \texorpdfstring{$e^{18106}$}{exp(18106)}: a switched sieve}\label{sec:chen}
This section proves Theorem~\ref{thm:chen} and Proposition~\ref{prop:finite2}. It is independent of
Sections~\ref{sec:middle}--\ref{sec:coprime}. The sifted quantity is $m=N-2p$ with $p$ prime, so one summand is a prime and
the other is sieved; the upper bound for $m$ with three prime factors uses Chen's switching principle, which counts primes in
the complementary variable and so escapes the obstruction of Section~\ref{sec:limits}. The statement is the case $a=2$, $b=1$ of Huixi Li's theorem
on $ap+bP_2$ \cite{Li22}, made explicit; the prime is the doubled summand. The combinatorial charges follow the
two-cut-off scheme of the Change of Basis Project \cite{CoB26}, also used in \cite[Lemma~2.4]{LS26}; the pointwise inequality is proved directly below, and none of the estimates of
\cite{LS26} is used. Throughout, $N$ is odd and $L=\log N\ge18106$; the other conventions are in Subsection~\ref{ss:chen1}.

\subsection{Inputs and conventions}
\label{ss:chen1}

All logs are natural. Products or sums indexed by \(p,q,r,s,\ell\) in prime
counts are over primes. Write \(\varphi\) for Euler's totient, \(\mu\)
for Möbius, \(\theta(x)=\sum_{p\le x}\log p\),
\(\psi(x,\chi)=\sum_{p^j\le x}\chi(p^j)\log p\) with \(j\ge1\), and
\(\psi(x;q,a)\) for the same sum with \(\chi\) replaced by the indicator
of residue \(a\). A star restricts characters to primitive ones.

The following published results are used with their numerical constants, which we have not recomputed; where a table
offers several choices, the one used is named. No form of the Riemann hypothesis beyond the numerical verification in
Platt's theorem is used, so this section does not rely on \cite{OAI384}, and no result on Goldbach or Lemoine
representations is used.

\begin{itemize}
\tightlist
\item
  Bordignon, Johnston and
  Starichkova, \emph{An explicit version of Chen's theorem and the
  linear sieve}~\cite{BJS25} (BJS; equation numbers of arXiv v6, 25 June 2025), Theorem 6, (3)--(11) and Table 1. For a
  nonnegative summable arithmetic sequence \(a(n)\), a set of primes
  \(\mathcal P\), \(z_0\ge2\), put \(P=\prod_{p\in\mathcal P,p<z_0}p\).
  For each \(n\), let \(g_n\) be multiplicative with \(0\le g_n(p)<1\)
  on \(\mathcal P\). Set \[
   r(d)=\sum_{d\mid n}a(n)-\sum_n a(n)g_n(d),\quad
   X_A=\sum_n a(n)\prod_{p\mid P}(1-g_n(p)).
  \] For \(\mathcal Q\subseteq\mathcal P\) of product \(Q_0\), suppose
  for every \(n,\,1<u<z_0\) \[
   \prod_{u\le p<z_0,\ p\in\mathcal P\setminus\mathcal Q}(1-g_n(p))^{-1}
   <(1+\epsilon)\log z_0/\log u,\qquad 0<\epsilon\le1/74 .
  \] With \(s=\log D/\log z_0,\ R=\sum_{d\mid P,d<Q_0D}|r(d)|\), the sum
  over \((n,P)=1\) is bounded above for \(D\ge z_0\) by
  \((F(s)+\epsilon C_1 e^2 h(s))X_A+R\) and below for \(D\ge z_0^2\) by
  \((f(s)-\epsilon C_2 e^2 h(s))X_A-R\). Here
  \(h=e^{-2},e^{-s},3e^{-s}/s\) respectively on
  \([1,2],[2,3],[3,\infty)\). For
  \(0<s\le2,\ sF(s)=2e^\gamma,\ f(s)=0\), and beyond 2,
  \((sF)'=f(s-1),(sf)'=F(s-1)\). Use
  \(\epsilon=1/10000,\ C_1=106,\ C_2=108,\ \mathcal Q=\varnothing\). We
  use the sum defining \(X_A\) in (9), with (11) for constant densities.
  The trailing factored expression in (9) only makes sense for constant
  densities. Equivalently apply the same upper and lower sieve
  coefficients separately to each density in the main term, as in
  Proposition 13, and sum the remainders only after combining the
  sequences.
\item
  BJS Lemma 17 (48) and Lemma 25. For \(x\ge2\),
  \(\sum_{p\le x}1/p\ge\log\log x+M_0-2.964\cdot10^{-6}/\log x\), where
  \(M_0=\lim_{t\to\infty}(\sum_{p\le t}1/p-\log\log t)\), and
  \(\theta(x)<x(1+9\cdot10^{-7}/\log x)\).
\item
  Dudek and Johnston,
  \emph{Almost primes between all squares}~\cite{DJ25}, Lemma A.1. For
  \(M(x)=\prod_{p\le x}(1-1/p)^{-1}\),
  \(e^\gamma\log x<M(x)<e^\gamma(\log x+2/\sqrt{x})\) for
  \(2\le x\le4\cdot10^9\), and \[
   (1+.841/\log^3 x)^{-1}\le M(x)/(e^\gamma\log x)
   \le (1-.841/\log^3 x)^{-1}\quad(x\ge e^{22}).
  \]
\item
  Bordignon, NYJM 27
  (2021)~\cite{Bordignon21}, Theorems 1.1--1.2 and Table 6 (also BJS Theorem 26 for the
  zero statement). The product of the Dirichlet \(L\)-functions modulo
  \(q\) has at most one zero \(\beta+i t\) in
  \(\beta\ge1-1/(6.3970\log\max(q,q|t|))\) (we use \(q\ge3\)). Such a
  Siegel zero is real, simple and from a real nonprincipal character.
  For the uniqueness assertion we use just real zeros. Among primitive
  characters of moduli \(\le Q\) there is at most one real zero with
  \(\beta\ge1-1/(2\cdot2.0452\log Q)\). Use \(Q>400000\). For positive
  \(\alpha_1,\alpha_2\) with table entry \(C=C(\alpha_1,\alpha_2,Y_0)\),
  \(Y_0=\log\log X_0,\ x\ge X_0,\ q\le(\log x)^{\alpha_1},\ (a,q)=1\),
  both \[
   \frac{\varphi(q)}x|\psi(x;q,a)-x/\varphi(q)|,\qquad
   -1+x^{-1}\sum_{\chi\bmod q}|\psi(x,\chi)|
  \] are less than \(C/\log^{\alpha_2}x+x^{\beta_0-1}/\beta_0\),
  omitting the second term if there is no Siegel zero \(\beta_0\) modulo
  \(q\). Use \((\alpha_1,\alpha_2,Y_0,C)=(10,5,9.1,.19)\) for ordinary
  estimates and \((8,4,8.6,.0012)\) for switched estimates.
\item
  Platt, \emph{Numerical
  computations concerning the GRH}~\cite{Platt16}, Theorem 7.1. For primitive
  characters of modulus \(q\le400000\), GRH holds to height
  \(\max(10^8/q,A/q+200)\), \(A=7.5\cdot10^7\) for even \(q\),
  \(3.75\cdot10^7\) for odd \(q\) in the version cited. Only the absence of real zeros \(\beta>1/2\) is used, which this theorem gives; a zero at
  \(s=1/2\) would not matter.
\item
  Akbary and Hambrook, \emph{A
  variant of the Bombieri--Vinogradov theorem with explicit constants
  and applications}~\cite{AH15}, Theorem 1.2. For \(x\ge4,\ Q>0\), \[
   \sum_{q\le Q}\frac q{\varphi(q)}\sum_{\chi\bmod q}^{*}
   \max_{y\le x}|\psi(y,\chi)|
   < c_0(4x+2\sqrt x Q^2+6x^{2/3}Q^{3/2}+5x^{5/6}Q)(\log x)^{7/2}.
  \] Here \(c_0=\frac{2^{13/2}}{9\pi\log 2}(\frac13+\frac{3}{2\log2})
  \frac{2+\log(\log2/\log(4/3))}{\log2}\sqrt{\psi(113)/113}=48.83236\ldots<49\),
  with untwisted \(\psi\). Only this primitive-character result is used.
\end{itemize}

\subsection{Parameters, densities and numerical
\label{ss:chen2}
conventions}

Set \[
 z=N^{.1},\quad y=N^{.3},\quad Z=N^{.2},\quad
 D=N^{.4835},\quad H=\sqrt N/L^{7.5},\quad B=4\cdot10^6 .
\] Use the odd primes not dividing \(N\), called eligible, with
\(g(p)=1/(p-1)\), extended multiplicatively to squarefree numbers. Put
\(V(v)=\prod_{p<v\ {\rm eligible}}(1-g(p)),\ V=V(z),\ W=NV/2\). Strict
upper endpoints use left limits. The following bounds will be useful. \[
 V>5/L,\quad V(Z)\le .50005 V,\qquad V(N^{.05})\le2.001 V. \tag{C1}
\] Indeed \(1-g(p)=(1-1/p)(1-1/(p-1)^2)\), and the product of
\(1-1/j^2\) for integers \(j\ge2\) telescopes to \(1/2\). Thus
\(V(v)\ge1/M(v)\). In the ratios apply the two bounds for \(M\), using
at most 10 omitted primes dividing \(N\) in \([z,Z)\), and in the other
direction a tail product loss at most
\((1-1/(\lfloor N^{.05}\rfloor-2))^{-1}\) by telescoping.

The linear sieve hypothesis holds even for any subset of eligible primes
\(\ge B\) and any upper endpoint. For \(u\ge B\), the lower prime
reciprocal bound gives
\(\log M(u-)\ge\gamma+\log\log u-2.964\cdot10^{-6}/\log u-1/(u-2)\).
Indeed the limit of the higher terms of \(\log M\) is \(\gamma-M_0\),
with omitted tail bounded by summing \(1/(j(j-1))\). The upper bound at
\(v>u\) is \(M(v-)\le1.00008 e^\gamma\log v\) by the two ranges of Lemma
A.1. The extra inverse product from the squares costs at most
\((1-1/(u-2))^{-1}\). Together these give a factor below \(1.0001\).
Replace \(u<B\) by \(B\) if needed, with empty products automatic.

Write \(I_i=[N^{i/10000},N^{(i+1)/10000})\). For \(1000\le i\le4500\),
\[
 \sum_{p\in I_i}1/(p-1) \le G_i =
 10^{-15}\lceil10^{15}/i\rceil+3\cdot10^{-10}. \tag{C2}
\] Use \(\log(M(v-)/M(u-))\), adding at most \(1/(u-2)\), then
\(\log(1+1/i)\le1/i\) and the errors at logs at least 1810. Thus the
reciprocal sums on \(z\le q\le N^{1/3}\) and \(y\le r\le N^{.45}\) are
respectively below 1.3 and .5. For \(x\ge N^{.3}\),
\(\pi(x)\le1.005x/\log x\) by splitting at \(x^{.997}\) and applying
\(\theta(x)\le1.00001x\) above the split.

Decimal constants are rationals. \texttt{check.py} and
\texttt{margin.py} certify the numerical comparisons. We use
\(1.781<e^\gamma<1.7815\) from \(0<\sum_{j\le n}1/j-\log n-\gamma<1/n\)
by integral comparison. In the code \(\log x\) for \(1\le x\le4\) uses
the first 40 odd powers in \(2\operatorname{arctanh}((x-1)/(x+1))\),
error at most \(4(.6)^{81}/81\). The exponential series on \([0,60]\)
through degree 249 has tail below \(2\cdot60^{250}/250!\). All endpoint
tests involving \(\log L/L\) or fixed powers of \(L\) against \(N^\eta\)
use monotonicity from \(L=18106\) (differentiate). Useful scales are \[
 N^{.004}>L^7,\quad N^{.1}>L^{150},\quad
 e^{152.3}L^{7.5}D/2\le H,\quad 4e^{152.3}L^5D\le H . \tag{C3}
\]

\subsection{Two distribution
\label{ss:chen3}
estimates}

For either \(Q=L^{7.5}/2\) (ordinary) or \(Q=L^5\) (switched), let \(k\)
be the conductor of the unique possible exceptional primitive zero in
the region with denominator \(2\cdot2.0452\log Q\) above. If present,
\(400000<k\le Q\). In this section a modulus is allowed if it is
\(\le H\) and is not divisible by \(k\), the latter restriction vacuous
in its absence. We will only use odd squarefree moduli or four times odd
squarefree moduli.

We give details of the character arguments. Characters on the reduced
classes give the orthogonality relation by summing a geometric series on
each cyclic component of the finite abelian group (equivalently
diagonalize its commuting unitary translations, whose common eigenspaces
are one-dimensional since values follow from the value at the identity).
By the Chinese remainder decomposition, each character for our moduli is
induced by a unique primitive character of conductor \(l\) dividing the
modulus, retaining exactly the nontrivial local factors, including the
factor modulo 4 if nontrivial. Induction changes an \(L\)-function only
by Euler factors \(1-\chi(p)p^{-s}\), nonzero for positive real part, by
the Dirichlet series identity and continuation. Thus at every allowed
\(3\le l\le Q\) any Siegel zero term is at most
\(2\exp(-\log x/(4.1\log Q))\).

For each such allowed \(l\), for ordinary \(N^{.99}\le x\le N\), or
switched \(x\ge N^{.3}\) up to \(2N\), respectively, we have \[
 \sum_{\chi\bmod l,\ \chi\ne\chi_0}
 \left|\sum_{p\le x}\chi(p)\log p\right|
 \le x L^{-b},\qquad b=5\ \text{or}\ 5/2 . \tag{C4}
\] Indeed \(.3 L\ge e^{8.6},\ .99L\ge e^{9.1}\) and
\(L^5<(.3L)^8,\ L^{7.5}<(.99 L)^{10}\). Write \(C,a\) for the
corresponding table constant and exponent \(\alpha_2\). The principal
\(\psi(x,\chi_0)\) is at least \(x(1-C/\log^a x)-2L^2\), by adding the
estimates modulo 3 (no real zero \(\beta>1/2\) modulo 3, by Platt's theorem), then removing powers of
primes dividing \(l\). The contribution per prime removed is at most
\(\log x\). Prime powers of exponent at least 2 cost at most
\(2L\sqrt x\) per character, since each base contributes at most
\(\log x\). Apply Bordignon's character estimate and subtract the
principal term. The bound divided by \(x\) is at most \[
 2C/\log^a x+2\exp(-\log x/(4.1\log Q))+2L^2/x+2L^9/\sqrt x .
\] For ordinary use \(.99L/(4.1\log Q)>6\log L\). For switched use
\(.3L/(4.1\log Q)>2.5\log L+1.3\). The ratios \(L/((\log Q)\log L)\)
increase, proving (C4). Here \(\log Q\) in the ordinary case can be
enlarged to \(7.5\log L\) throughout this check.

For sums over induced characters we use \[
 \sum_{j\le t}1/\varphi(j)\le e(1+\log t)
\] for \(t\ge1\), by expanding
\(j/\varphi(j)=\sum_{d\mid j}\mu^2(d)/\varphi(d)\) and bounding
\(\prod_p(1+1/(p(p-1)))\le e\). This is \(\le1.5L\) at \(H\). For
switched small conductors use \[
 \sum_{l\le L^5}1/\varphi(l)\le 3(1+5\log L).
\] We keep this last bound explicitly below.

\subsubsection{3.1 Ordinary}

Take primes \(2<p<N/2,\ p\nmid N\) with weight \(\log p\). For allowed
odd squarefree \(d\) coprime to \(N\), write \(A_d\) for the weight with
\(d\mid N-2p\). Then \[
 \sum_d|A_d-(N/2)/\varphi(d)|\le 10^{-5}N/L . \tag{C5}
\] The class \(N/2\bmod d\) uses the inverse of 2. The exclusions of 2
and primes dividing \(N\) cost at most \(2L\) for each modulus. The
untwisted sum at \(x=N/2\) differs from \(x\) by at most
\(.19x/\log^5 x+2L\sqrt x+2L\) by the same modulus-3 argument.
Orthogonality produces the character sums divided by \(\varphi(d)\).
Replacing them by the corresponding primitive sums, including the
principal one, costs at most \(2L^2\) per modulus after averaging.
Writing \(d=jl\) and using \(\varphi(jl)\ge\varphi(j)\varphi(l)\), the
small nonprincipal conductors cost at most
\(1.5L\cdot3(1+8\log L)N/L^5\) by (C4).

For larger conductors put \(R=2^iQ,\ i\ge0,\ R<H\), and take
\(R<l\le\min(2R,H)\). We may return to \(\psi\) before summing over
primitive characters, at cost at most \(2LH\sqrt N\) over the original
moduli, since there are at most \(\varphi(d)\) characters per modulus.
The Akbary--Hambrook bound gives for the remainder \[
 1.5 L\,49 L^{7/2}
 \sum_R(4N/R+8\sqrt N R+17N^{2/3}\sqrt R+10N^{5/6}).
\] Use
\(\sum1/R\le2/Q,\ \sum R\le2H,\ \sum\sqrt R\le4\sqrt H,\ \#R\le L\).
These inequalities give (C5), also including \(d=1\). For example the
last display in units \(N/L\) is bounded by
\(74(32/L^{2}+68L^{11/2}N^{-1/12}+10L^{13/2}N^{-1/6})\). Indeed
\(8/Q=16/L^{7.5}\) and \(16H/\sqrt N=16/L^{7.5}\). The power-saving
terms inside parentheses together are below \(.01/L^2\), since
\(N^{1/12}>L^{125}\) by (C3). All remaining terms in the same units are
bounded by \((4.5(1+8\log L)+10)/L^3\) using the bounds above and
\(\sqrt N>L^{750}\).

\subsubsection{3.2 Switched}

Cover \(N^{.332}\le s\le N^{.6}\) by consecutive half-open intervals
\([S,Y)\), starting at \(N^{.332}\) and multiplying by \(1.002\) each
time, including the interval starting at the last endpoint if necessary.
There are at most \(140L\) intervals. In each let \(X=N/S\). Form a box
of pairs \[
 n=qr\le X,\quad z\le q\le N^{1/3},\quad
 \max(y,q)\le r\le N^{.45},\quad r<Y,\qquad S\le s<Y .
\] The \(n\) are distinct within a box. Use weight
\(c_n=(1+[q\ge y])/2\). Denote the total weight over all boxes by
\(T_0\). We will use any fixed reduced class modulo each allowed
\(d'=4d\) with \(d\) odd squarefree. Let \(T_{d'}\) be the weight with
\(ns\) in that class. Then \[
 \sum_{d'} |T_{d'}-T_0/\varphi(d')|<.00015 N/L^2. \tag{C6}
\] Boxes have \(XY=1.002N\) and \(X,Y\ge N^{.332}\). By (C2) and the
prime count above the numbers of \(n,s\) are at most \(5X/L,4Y/L\)
respectively. For \(n\), sum the prime bound at \(X/q\) only when
\(X/q\ge y\).

In the principal term account for the restriction to products coprime to
the modulus as follows. Each prime divisor of \(d'\) which divides some
\(n\) or \(s\) is at least \(z\), so at most \(2XY/z\) pairs per divisor
are lost. Hence the total cost is at most
\(140L\cdot 1.5L\cdot 4L\cdot1.002N/z\).

For nonprincipal terms fix \(d'=jl\), \(l\) the primitive conductor.
Retain \((n,j)=1,(s,j)=1\) in the two sums. For \(1<l\le Q=L^5\), (C4)
and partial summation for any interval \(I\subseteq [N^{.3},U]\),
\(U\le 2N\), give \[
 \sum_{\chi\bmod l}^{*}\left|\sum_{p\in I,\ (p,j)=1}\chi(p)\right|\le 11U/L^{7/2}.
\] Use two endpoint bounds and the integral of \(1/(t\log^2t)\) over the
interval after bounding \(t\le U\) in the numerator. These cost at most
\(3U/(.3L^{7/2})\). Endpoint adjustments cost at most \(2l\), and
exclusions for \(j\) at most \(2Ll\), covered by (C3).

For a fixed \(q\) coprime to \(j\), the two sums over \(r\) and \(s\)
are independent, with respective upper endpoints bounded by \(X/q\) and
\(Y\). The box weight only depends on \(q\). The sum over primitive
characters of the absolute products is at most the product of the two
sums of absolute values. Summing over \(q\) costs at most 1.3 in
reciprocal weight. Thus the small-conductor part of (C6) costs at most \[
 1.5 L\cdot3(1+5\log L)\cdot140L\cdot11^2\cdot1.3\cdot1.002 N/L^7<.00001 N/L^2. \tag{C7}
\]

Here is a proof of the elementary large sieve bound used for the rest.
For coefficients \(a_m\) supported on \(1\le m\le U\), \[
 \sum_{l\le 2R}\frac l{\varphi(l)}
 \sum_{\chi\bmod l}^*\left|\sum_m a_m\chi(m)\right|^2
 \le(4R^2+13U)\sum_m |a_m|^2. \tag{C8}
\] For primitive \(\chi\), the finite Fourier transform of \(\bar\chi\)
equals \(\chi(m)\) times its value at 1. For units this follows by
substitution. For nonunits multiply the summation variable by a unit
\(b\equiv1\bmod l/(m,l)\) with \(\chi(b)\ne1\), which exists by
primitivity as reduction of units onto a divisor is surjective. Parseval
by the geometric sum gives squared modulus \(l\) at 1. Thus character
orthogonality after enlarging the Fourier side to all characters bounds
the left side by \(\sum_\alpha|A(\alpha)|^2\) over reduced fractions of
denominator \(\le2R\) modulo one, \(A(t)=\sum a_m e^{2\pi i mt}\). These
are spaced by \(1/(4R^2)\). On disjoint intervals of that length
centered there, bound each value of \(|A|^2\) by its mean plus the
integral of the absolute derivative. Integration and Cauchy--Schwarz
bound the latter total by \(4\pi U\sum |a_m|^2\), giving (C8). For
example, \(4\pi<13\) follows from \(\pi/4=\arctan(1/2)+\arctan(1/3)\) by
bounding each arctangent by \(x-x^3/3+x^5/5\) via integration.

Apply (C8) for each fixed \(j\) to \(n\) and \(s\), with their
coprimalities to \(j\) retained. Cauchy--Schwarz for \(R<l\le2R\) as in
paragraph 3.1 of Subsection~\ref{ss:chen3}, and \(\varphi(jl)\ge\varphi(j)\varphi(l)\), give per box before
the factor \(1/\varphi(j)\) at most \[
 \frac{5XY}L\left(\frac{13}R+8(X^{-1/2}+Y^{-1/2})+\frac{4R}{\sqrt{XY}}\right).
\] Summing the parentheses costs at most
\(26/Q+16L N^{-.166}+8/L^{7.5}<28/Q\). This gives in total
\(1.5L\cdot140L\cdot140\cdot1.002 N/(LQ)<.00009N/L^2\). Together with
(C7) and the principal error this proves (C6).

\subsection{Pre-sieving without using the exceptional
\label{ss:chen4}
modulus}

Apply the ordinary sieve to \(m=N-2p\) in (C5). Apply the switched one to
\(m'=|N-ns|/2\), restricted to \(ns\equiv N-2\bmod4\). These are
positive odd integers and \(d\mid m'\) for eligible squarefree \(d\)
asks for \(ns\equiv N\bmod d\). This and the condition modulo 4 specify
a reduced class modulo \(4d\). Thus in the two cases divisibility by
\(d\) has main term \(M_*g(d)\), with \(M_*=N/2,T_0/2\) respectively.
The targets for sieving are eligible primes below \(v=z,Z\)
respectively. On the ordinary side we also use an upper bound with one
eligible prime \(q\in[z,y)\) marked, i.e.~required to divide \(m\). This
inserts \(g(q)\) into the main term and replaces the linear sieve level
\(D\) by \(D/q\).

\subsubsection{4.1 The exceptional
factors}

If the possible exceptional \(k\) divides any modulus of the form under
consideration before exclusions (odd squarefree in the first problem, 4
times odd squarefree in the second, all odd factors eligible), write
\(h\) for its odd part. Otherwise this entire step is vacuous. Thus
\(h\) is squarefree, \(h>400000\) or \(h>100000\), respectively,
\(h\le Q<z\), and all its primes are eligible. No offending modulus can
occur if we use only proper divisors of \(h\) and then factors coprime
to \(h\).

Let the binary variables \(x_p\) indicate divisibility by \(p\mid h\).
The independent model used for main terms has hit probabilities
\(g(p)\). Let \(J\) indicate no hits. Write \(t\) for the smallest prime
of \(h\). Use the upper weight \[
 U=J+[\,\text{all hit}\,]\quad(\omega(h)\text{ odd}),\qquad
 U=J+[\,\text{all except }t\text{ hit and }t\text{ misses}\,]\quad(\omega(h)\text{ even}),
\] where \(\omega\) counts distinct primes. The coefficient of the full
product vanishes, and all remaining coefficients have absolute value at
most one. In the even case this follows since the coefficient at \(h/t\)
also cancels. For composite \(h\) we have
\(0\le U-J\le C=[h/t\text{ divides}]\), itself supported on a proper
divisor. Put \(V_h=\prod_{p\mid h}(1-g(p))\). Then \[
 \frac{\mathbb E C}{V_h}=\frac{t-1}{t-2}\prod_{p\mid h/t}\frac1{p-2}
 \le .002\ \text{ordinary},\quad \le .0034\ \text{switched}. \tag{C9}
\] For two prime factors the larger is at least 633 or 317. For
\(t\ge21\) use \(20/19\) for the first fraction. Otherwise the larger
exceeds \(400000/21\) or \(100000/21\), and use 2. With at least three
factors \(h/t\ge h^{2/3}>5400\) or \(2154\). With at most four primes in
\(h/t\), the product of \(1-2/p\) over them is at least
\((3/5)(5/7)(9/11)(11/13)>.29\). With more,
\(\prod(p-2)\ge3\cdot5\cdot9\cdot11\cdot15\). These give (C9). For prime
\(h\), \(U=1\) and \((\mathbb E U)/V_h=1+1/(h-2)\). Thus in all cases
the relative upper factors are at most \(1.002,1.0034\). The ordinary
lower bound for prime \(h\) requires a different correction, given in
paragraph 4.4 of Subsection~\ref{ss:chen4}. When the step is vacuous use \(h=1,U=J=1,C=0,V_h=1\).

\subsubsection{\texorpdfstring{4.2 All other primes below
\(B\)}{4.2 All other primes below B}}

For the remaining eligible primes below \(B\) let \(J_0\) indicate no
hits and \(V_0=\mathbb E J_0\). Expand \(\prod(1-x_p)\) in decreasing
order of primes as a binary tree. A node has a signed monomial on a
squarefree product \(d\) multiplied by the unprocessed factors. Stop a
branch the first time \(d\ge e^{137}\), replacing the unprocessed
product by 1 for a positive sign or 0 for a negative one. Call this
upper polynomial \(U_0\) and let \(C_0\) be the sum of the unsigned
stopped monomials. Thus \(0\le U_0-J_0\le C_0\), and each polynomial has
coefficients of magnitude at most 1 with support \(d<e^{152.3}\). Indeed
the selected primes up to the last selection determine every decision
before stopping, and the final factor is less than \(B<e^{15.3}\). We
have \[
 \mathbb E C_0\le e^{-137/5}\prod_{3\le p<B}(1+p^{1/5}/(p-1))
 <.0000021<.0001 V_0. \tag{C10}
\] For the last comparison \(V_0\ge1/M(B)>.029\). For the product,
\(\sum_{3\le p<B}1/(p-1)\le\log M(B)-\log2+1/2<3.4\), by summing
\(1/(p(p-1))\). Replacing \(1/(p-1)\) by \(1/p\) in the increments with
numerator \(p^{1/5}-1\) costs at most
\((3/2)\sum_{j\ge2}j^{-9/5}\le1.875\). The decreasing function
\(b(x)=(x^{1/5}-1)/(x\log x)=\int_0^{1/5}x^{u-1}du\) and the bound for
\(\theta\) give by partial summation \[
 \sum_{p<B}(p^{1/5}-1)/p
 \le1.00001\left(2b(2)+\int_2^B b(x)dx\right)
 \le1.00001\left(.22+\sum_{j\ge1}\frac{(15.3/5)^j}{j\,j!}\right).
\] The last integral bound expands the exponential after putting
\(v=\log x\) and extending down to \(v=0\). The series is below 8.65
(bound the tail from 31 by twice its first term). Thus log product
\(<14.2\), proving (C10).

\subsubsection{4.3 Applying the linear
sieve}

On the remaining eligible primes \(\ge B\) not dividing \(h\), use the
linear sieve at endpoint \(v\), with level as specified at the start of
Subsection~\ref{ss:chen4}. In the upper sieve multiply the original nonnegative weights by
\(UU_0\). For the lower sieve start with \(UU_0\) and subtract upper
estimates for \(CU_0\) (composite \(h\)) and \(UC_0\). This works since
\(UU_0-JJ_0=(U-J)U_0+J(U_0-J_0)\). For prime \(h\), use instead of
\(CU_0\) the count with \(h\) hit and all other primes sifted exactly,
since one can first subtract \(UC_0\).

Here are details on errors when the total mass differs from its model
\(A\), which equals \(M_*\) times the model mean of the pre-weight and
any marking density. For each remaining divisor \(d\) write the actual
mass on multiples as \(A g(d)+E_d\), including \(d=1\). We may use the
linear sieve with main term \(A\prod_{\rm remaining}(1-g(p))\) and total
error at most \(2\sum |E_d|\). If actual mass is below \(A\), add the
difference at 1, at cost at most \(|E_1|\) afterwards. If above, assign
density zero at primes to the excess, usual density to the rest. Mass
can be split into distinct indices with the same divisibility pattern on
the finite sieve primes by adding multiples of their product. Then for
\(d>1\) the remainders are exactly \(E_d\), and \(X_A\) in Subsection~\ref{ss:chen1} increases
by \(E_1\). For the lower bound the increase can be dropped and for the
upper bound it costs at most \(2E_1\) since our upper factors are below
2. This also follows by evaluating the sieve polynomials at zero
densities, where their constant coefficient is 1.

In each application expand the pre-weight. The divisors come uniquely
from the exceptional primes, the other small primes and the remaining
primes. For the sum of marked applications the marked prime is also
unique, being the only one at least \(z\) in those moduli. No
coefficient exceeds 1 in magnitude. By (C3) the resulting moduli,
including 4 in the switched case, are allowed. Therefore \(\sum|E_d|\)
costs at most (C5) per ordinary application, counting the entire marked
sum as one, or (C6) for the switched application.

For reference, writing \(u=\log(\text{level})/\log v\), we may use \[
 \begin{gathered}
 F(u)\le \frac{3.563}u(1+P((u-3)_+)),\qquad
 P(w)=w^2/4-w^3/(6(1+w))\quad(1\le u\le5),\\
 f(4.835)\ge\frac{3.562}{4.835}\log(3.835).
 \end{gathered}\tag{C11}
\] Indeed \(F\) has its initial formula through 3 and
\(sf(s)=2e^\gamma\log(s-1)\) on \([2,4]\). The correction to
\(uF(u)/(2e^\gamma)\) from 3 to \(3+w\) is
\(\int_0^w\log(1+x)/(2+x)\,dx\). Convexity of \(1/(1+x)\) bounds the
logarithm by the trapezoid \(x(2+x)/(2(1+x))\). Hence the integrand is
at most \(x/2-x^2/(2(1+w))\). This gives \(P\), increasing for
\(w\ge0\). For the lower bound integrate \(F(s-1)\ge 2e^\gamma/(s-1)\).
Add at most .0108 for the upper sieve error, reduced to .0072 for
\(u\ge2.41\) and .004 for \(u\ge3\) since
\(.0108 e^{-.41}<.0072,\ .0108/e<.004\). The lower sieve at 4.835 loses
at most .0005 since \(.0108(3/4.835)e^{-2.835}<.0005\). Our upper
factors at 4.835 are below 1.2, and at 2.4175 and throughout
\([1.835,3.835]\) below 2 (split at 3).

\subsubsection{4.4 Ordinary correction for a prime exceptional
conductor}

Suppose \(h=k\) is prime. We bound the ordinary weight on \(k\mid m\)
with all other eligible primes below \(z\) excluded by \(.0004W\).
Discard \(p<w=N^{.05}\) at cost at most \(wL\). Write \(p\) in the
single residue modulo \(k\) with \(k\mid N-2p\), so the index runs over
an interval of length \(N/(2k)\). For each odd prime
\(\ell<w,\ \ell\ne k\), exclude divisibility of \(p\) or \(m\) by
\(\ell\). This excludes \(\nu_\ell=1+[\ell\nmid N]\) distinct residues
of the index. All remaining candidates pass these exclusions, since
\(p\nmid N\). Put
\(b(\ell)=\nu_\ell/\ell,\ c(\ell)=b(\ell)/(1-b(\ell))\), extending by
multiplication to squarefree products of these primes. Write
\(R_1=N^{.19},\ G=\sum_{d\le R_1}c(d)\) on such products.

The candidate count is at most \[
 N/(2kG)+R_1^4. \tag{C12}
\] Here are details. For squarefree \(d\le R_1\), let \(I_d\) indicate
that the index is in the excluded residues at every prime of \(d\).
Majorize the survivor indicator by \((\sum\lambda_d I_d)^2\), with
\(\lambda_1=1\). The count for \(I_d I_e\) is the interval length times
\(b([d,e])\) with error at most \(\prod_{\ell\mid[d,e]}\nu_\ell\le de\),
by the Chinese remainder theorem, where brackets denote lcm. The main
quadratic form is \(\sum_j (\sum_{j\mid d}\lambda_d b(d))^2/c(j)\) by
expanding \(1/b((d,e))\) over divisors. Set the inner sum to
\(\mu(j)c(j)/G\). Inversion gives \[
 \lambda_d=\frac{\mu(d)c(d)}{b(d)G}
 \sum_{i\le R_1/d,\ (i,d)=1}c(i).
\] Thus \(\lambda_1=1\) and \(|\lambda_d|\le1\) since
\(c(d)/b(d)=\sum_{j\mid d}c(j)\), whose products with these \(i\) all
occur distinctly in \(G\). This proves (C12).

Under the independent law with probabilities \(b(\ell)\) the mean log
product is at most \(2\sum_{\ell<w}\log\ell/\ell\le2.01\log w\), by
partial summation with \(\theta(t)\le1.00001t\). Hence the probability
of product at most \(R_1\) exceeds .45 since the complementary
probability times \(\log R_1\) is at most that mean. The probability of
a particular product \(d\) is \(c(d)\prod(1-b(\ell))\), so
\(1/G\le\prod(1-b(\ell))/.45\). The product is \[
 \frac{2V(w)}{M(w-)(1-2/k)}< 50 V/L,
\] by (C1) and Lemma A.1. Multiply (C12) by \(L\) and use \(k>400000\),
(C1) and (C3) to get the claimed cost, including \(wL\).

\subsection{Counting good primes}
\label{ss:chen5}

Start with ordinary candidates sifted at \(z\), total weight \(A\).
Since \((p,N)=1\), any prime dividing \(N\) cannot divide \(m\). Thus
the sifted \(m\) has no prime below \(z\). Let \(B_1\) count with the
same weights each distinct hit \(q\in[z,y)\), and let \(B_2\) count each
candidate with \(m=qrs,\ q\le r\le s,\ r\ge y\), with multiplier
\(c_{qr}\) of paragraph 3.2 of Subsection~\ref{ss:chen3}. Prime factors may coincide. The weight of squarefree
\(m\) with \(\Omega(m)\le2\) is at least \[
 A-B_1/2-B_2-L\left(N/(z-1)+\sqrt N\right). \tag{C13}\label{c:charge}
\] Indeed any repeated prime costs at most the last allowance summed
over squares, using the trivial count of positive \(m<N\) divisible by
each square with base at least \(z\). For squarefree \(m\) with three or
more factors, either at least two are below \(y\), or the second is at
least \(y\). In the latter case a fourth would give \(m\ge zy^3=N\), and
the charges total one. In detail, with three prime factors $q<r<s$ and $r\ge y$: if $q\ge y$ then $B_2$ charges the full weight through
$c_{qr}=1$; if $q<y\le r$ then $c_{qr}=1/2$, and the other half comes from $B_1/2$, since $q\in[z,y)$ is a hit
(compare \cite[Lemma~2.4]{LS26}). With two factors below $y$, $B_1/2$ alone charges at least the full weight.

Normalize all terms by \(W\). Excluding distribution errors until the
end, paragraphs 4.1--4.4 of Subsection~\ref{ss:chen4} give the following lower estimate for \(A/W\): \[
 .9902-.0005-
 1.2(.002\cdot1.0001+.0001\cdot1.002)-.0004. \tag{C14}
\] Here .9902 is below the lower expression of (C11). The two nonnegative
upper weights have model means at least the corresponding exact
densities. We have allowed both the composite and the prime correction.

For \(B_1/(2W)\), upper-sieve once for each marked prime. In bin \(I_i\)
use \[
 u_i=(4835-i-1)/1000,\quad
 K_i=\frac{3.563}{u_i}(1+P((u_i+.001-3)_+))+
 \begin{cases}.004&u_i\ge3,\\ .0072&2.41\le u_i<3,\\ .0108&u_i<2.41.\end{cases}
\] The actual parameter is between \(u_i\) and \(u_i+.001\). This gives
the upper bound \[
 1.002\cdot1.0001\cdot\frac12\sum_{i=1000}^{2999} G_i K_i
 <1.002\cdot1.0001\cdot.6950 . \tag{C15}
\]

To bound \(B_2\), the terms with \(s<N^{.332}\) have \(m<N^{.996}\) and
cost at most \(LN^{.996}\). Those with \(p<Z\) cost at most \(LZ\). All
others have \(s<N^{.6}\), \(q\le N^{1/3},\ r\le N^{.45}\) by ordering.
They occur in the boxes of paragraph 3.2 of Subsection~\ref{ss:chen3}, with the required residue modulo 4. The
prime \(p=m'\) passes the switched sieve at \(Z\). We upper-bound
\(\log p\) by \(L\).

For fixed \(q,r\) any \(s\) counted in the boxes is below
\(1.002N/(qr)\), with no duplication across boxes. The condition \(r<Y\)
implies \(qr^2<1.002N\), so for \(q\in I_i,r\in I_j\) we have
\(i+2j\le10000\), since \(N^{1/10000}\ge e^{1.8106}>1.002\). Counting
primes up to \(1.002N/(qr)\) by Subsection~\ref{ss:chen2} (at least \(N^{.3}\) whenever the box
contributes) gives \[
 T_0\le1.002\cdot1.005\cdot(N/L)\,\mathcal T,\quad
 \mathcal T=\sum_{i=1000}^{3333}
 \sum_{j=\max(3000,i)}^{\lfloor(10000-i)/2\rfloor}
 G_iG_j\frac{1+[i\ge3000]}2\frac{10000}{10000-i-j-2}.
\] The divisor \(10000-i-j-2\) uses the upper log endpoints of both
bins. With switched level \(D\), parameter \(2.4175\), our bound for
\(B_2/W\) apart from errors and the small terms is therefore \[
 1.0034\cdot1.0001\cdot1.0001\cdot1.002\cdot1.005
 \ \underbrace{\frac12(3.563/2.4175+.0072)\mathcal T}_{<.2830}. \tag{C16}
\] Indeed the switched starting mass is \(T_0/2\), the ordinary one
\(N/2\), and \(V(Z)/V\le1.0001/2\).

All numeric bounds on these sums are certified by \texttt{margin.py}. It
rounds each summand up in units \(10^{-15}\) before the outer halving,
and uses a lower log series for (C14). The normalized errors are at most

\begin{itemize}
\tightlist
\item
  .0002 for \(2L\cdot.00015N/L^2\) from (C6) and paragraph 4.3 of Subsection~\ref{ss:chen4}, by \(W>2.5N/L\),
\item
  .0001 for the combined ordinary errors (at most \(8\cdot10^{-5}N/L\)
  from (C5), counting at most three applications for (C14) and one summed
  application for (C15)), the repeated factors in (C13), and
  \(L(N^{.996}+Z)\), by (C1) and (C3).
\end{itemize}

Subtracting (C15), (C16) and these two errors from (C14) gives more than
\(.004\) by the exact computation. Since each prime weighs at most
\(L\), the count exceeds \(.004W/L>.01N/L^2\), as asserted. Finally
\(m\) is odd and \(p\nmid m\), so \(2pm\) is squarefree.

\subsection{Proof of Proposition~\ref{prop:finite2}}
Up to $10^7$ this is the first search of \texttt{direct.c} with $h=2$ (Section~\ref{sec:finite}). Above it,
\texttt{chen/extend.cpp} tests, for every odd $N$ from $10^7+1$ through $4\cdot10^{12}+1$, the odd primes $q$ in increasing order
until $N-2q$ is prime, using a bitmap of the odd primes built by a segmented sieve with periodic masks for the primes up to
$97$, and shifted word operations for the test; assertions enforce $q<8192$, $p>q$, and the count of targets in every block.
The outputs \texttt{extend.out} and \texttt{more.out} cover $40$ blocks and $1\,999\,995\,000\,001$ odd integers, and
\texttt{chen/record.py} checks their endpoints, totals and largest least $q$, and confirms the record
\[
 2\,929\,019\,798\,513=2\,929\,019\,791\,279+2\cdot3617
\]
by trial division. \qed

\section{Every odd $N$: a prime plus twice an almost prime}\label{sec:odd}
% DRAFT (round 4, Codex proof of 2 January 2027, codex-r4/proof.md): Claude read of §2-§7 and clean rerun passed;
% Fable check pending. Subsections 2-14 below are converted from that proof with light edits; house-voice pass still owed.

This section proves Theorem~\ref{thm:odd} and Proposition~\ref{prop:finite3}. The sieve is again switched, as in
Section~\ref{sec:chen}, but both sieves now start from primes and all distribution estimates come from the explicit
formula for Dirichlet $L$-functions with every zero on the critical line. The two charges and the pointwise inequality come from the
Change of Basis Project \cite{CoB26}, which uses them with an ordinary and a switched sieve under the same hypothesis for
even $N<4.002\cdot10^{18}$; Li and Shen use the same pointwise inequality \cite[Lemma~2.4]{LS26}, with the estimates of
\cite{CoB26} and, for $N\ge4\cdot10^{18}$, of \cite{LuoSong26}; here they are used with a
continuous second cut-off, and the character estimates below are new. The new estimate treats the whole convolution of the three factors of
the switched sum at once: two factors get an integrated square bound, so their cut-offs can be steep, and the first factor
gets a pointwise bound. This avoids covering the region of triples by rectangles.

The ordinary sieve starts from primes in one class modulo $4$; its elementary weights pay for every composite except a
specific triple convolution. The switched sieve starts from that convolution and uses only odd moduli.
Subsections~\ref{ss:odd3}--\ref{ss:odd6} prove the two character estimates, Subsections~\ref{ss:odd7}--\ref{ss:odd8} turn
them into bounds for the two charges, and the certificate of Subsections~\ref{ss:odd9}--\ref{ss:odd11} computes a positive
lower bound for their difference. Subsections~\ref{ss:odd12} and~\ref{ss:odd14} cover the finite range: the first for the orientation $N=2q+m$ of Theorem~\ref{thm:chen}, the second for Proposition~\ref{prop:finite3}. All decimal constants are rationals.

\subsection{Inputs}
\begin{itemize}
\item[(G1)] The generalised Riemann hypothesis for Dirichlet $L$-functions, including the Riemann hypothesis: for every
Dirichlet character $\chi$, $L(s,\chi)$ has no zero with $\Re s>1/2$. This is proved in the unrefereed preprint
\cite{OAI384}: its Theorem~1.1 is the Riemann hypothesis for every Dedekind zeta function, and its Corollary~1.2 places
every zero in the critical strip of every finite-order Hecke $L$-function, in particular every primitive Dirichlet
$L$-function, on $\Re s=1/2$; its Lean statements pass an independent verification \cite{SutherlandERH}. An imprimitive
character has the zeros of its primitive inducing character in the strip, since the missing Euler factors vanish only on
$\Re s=0$. The hypothesis is used only through the location of the zeros of the completed $L$-functions: in
\textup{(O1)}--\textup{(O3)}, in the explicit formula~\eqref{o:explicit} and in the zero sums derived from them.
\item[(G2)] The explicit Mertens estimate of Dudek and Johnston \cite[Lemma~A.1]{DJ25}, as in Section~\ref{sec:setup}.
\item[(G3)] Classical facts. For a primitive character $\chi$ of conductor $f$ and parity $\epsilon$, with $d=1$ if $f=1$
and $d=0$ otherwise, the completed function $\Xi(s)=[s(s-1)]^d(f/\pi)^{(s+\epsilon)/2}\Gamma((s+\epsilon)/2)L(s,\chi)$ is
entire of order one and satisfies $\Xi(s)=\omega\overline{\Xi(1-\bar s)}$ with $|\omega|=1$, and has a Hadamard product
\cite[Chapters~9, 11 and~12]{Davenport}; $\zeta(s)=1/(s-1)+\gamma+O(s-1)$ \cite[25.2.4--25.2.5]{DLMF}; the Euler product
for $\Re s>1$; $\psi(w)=-\gamma+\sum_{n\ge0}(1/(n+1)-1/(n+w))$ and $\psi(1/2)=-\gamma-2\log2$ \cite[5.7.6, 5.4.13]{DLMF};
Fourier inversion and Plancherel's theorem on $L^2(\mathbb R)$ \cite[Chapter~I]{SteinWeiss}.
\end{itemize}
No explicit estimate for primes in progressions and no sieve lemma from the literature is used.

\subsection{The two charges}
\label{ss:odd2}

Put \(M=N/2=e^x,\ B=x+\log2\). Lowercase \(z,y\) are \textbf{logs} of
cutoffs. Use \[
 z\ge3,\quad y\ge8.5,\quad y>z+1,\quad z+3y\ge x,\qquad
 r(v)=\min(1,\max(0,(v-y)/w)),\quad w=1/2.
\] The sieving primes are odd \(\ell\nmid N\), called eligible. Use
\(g(\ell)=1/(\ell-1)\),
\(V_N(s)=\prod_{\log\ell<s,\ \ell\ {\rm eligible}}(1-g(\ell))\),
\(V=V_N(z)\), and \(V_*(s)\) for the same product with no omissions.
Only odd primes occur in these products.

Take primes \(p<N,\ p>e^y,\ p\nmid N,\ p\equiv N-2\bmod4\), and
\(m=(N-p)/2\). Thus \(m\) is positive odd and coprime to \(N\). Keep
those \(m>1\) free of prime divisors below \(e^z\). Weight by
\((\log p)(p/N)(1-p/N)\) and normalise by \(MV/6\). Write \(S\) for the
resulting mass. Make the following deductions from it.

\begin{itemize}
\tightlist
\item
  For each distinct prime \(q\mid m\), deduct \((1-r(\log q))/2\) times
  its weight. Call this total \(D/2\).
\item
  For each \(q^2\mid m\) deduct a further \(1/2\) if \(\log q\le y\),
  and 1 otherwise. Call this \(E/2\).
\item
  For every \textbf{ordered} prime triple \(qrs'=m\) with distinct
  primes deduct \[
   \tfrac14(1-r(\log q)/3)\,r(\log r)\,r(\log s')
  \] times the weight. Below the last two primes will usually be denoted
  by their log variables \(u,v\).
\end{itemize}

A repeated prime exhausts the score. With four or more factors at least
two are at most \(e^y\), since \(m<M\le e^{z+3y}\). With three distinct
factors, independently call each large with probability \(r\) at its
log. With \(k\) large, the first deduction averages \((3-k)/2\), and the
last averages 0 for \(k=0,1\), \(1/2\) for 2, and 1 for 3. This follows
by summing the ordered expression at the zero-one outcomes, then using
multilinearity. Thus every positive score has the asserted squarefree
shape (Figure~\ref{fig:odd}). Each score, including the deductions, is at most its initial
weight.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
 \fill[black!6] (0,-4.3) rectangle (1.2,1.5);
 \draw[->] (0,0) -- (10.2,0) node[right] {$\log q$};
 \draw[->] (0,0) -- (0,1.5) node[left] {$r$};
 \draw[thick] (0,0) -- (4,0) -- (5,1) -- (9.8,1);
 \draw[dashed] (5,0) -- (5,1);
 \node[left] at (0,1) {\small $1$};
 \foreach \x/\l in {1.2/z,4/y,5/y+w,9.8/x}{\draw (\x,0.05) -- (\x,-0.05) node[below] {\small $\l$};}
 \node[above,font=\small] at (0.6,1.5) {sieved};
 \node[above,font=\small] at (2.6,1.05) {small: $r=0$};
 \node[above,font=\small] at (7.4,1.05) {large: $r=1$};
 \begin{scope}[yshift=-1.4cm]
  \draw[black!40] (0,0) -- (9.8,0); \filldraw (3,0) circle (2pt) (7,0) circle (2pt);
  \node[right,font=\small,align=left] at (10,0) {$m=q_1q_2$\\ score $\ge0$};
 \end{scope}
 \begin{scope}[yshift=-2.7cm]
  \draw[black!40] (0,0) -- (9.8,0); \filldraw (2,0) circle (2pt) (6,0) circle (2pt) (8.2,0) circle (2pt);
  \node[right,font=\small,align=left] at (10,0) {$m=qrs'$\\ score $\le0$};
 \end{scope}
 \begin{scope}[yshift=-4.0cm]
  \draw[black!40] (0,0) -- (9.8,0); \filldraw (6.5,0) circle (2pt);
  \node[right,font=\small,align=left] at (10,0) {$m$ prime\\ score $\ge\frac12$};
 \end{scope}
\end{tikzpicture}
\caption{The score of $m=(N-p)/2$ in Subsection~\ref{ss:odd2}, drawn on the log scale of its prime factors. Each prime
factor $q$ costs $(1-r(\log q))/2$, so a small factor costs $1/2$ and a large one nothing; each ordered triple of factors
costs $\frac14(1-r_1/3)r_2r_3$. A prime scores at least $\frac12$ and a product of two distinct primes at least $0$. With
three distinct factors the deductions total at least $1$ ($\frac32$ when none is large), so the score is at most $0$; with
four or more, two factors lie below $e^y$. The triple deduction is the one bounded from above by the switched sum, which
counts primes $p$ with the factors of $m$ fixed.}\label{fig:odd}
\end{figure}

For the last deduction we can replace \(\log p\) by the larger \[
 B-P_3(m/M),\qquad P_3(t)=t+t^2/2+t^3/3.
\] We keep the first slot prime \(q\ge e^z\), weighted by
\(1-r(\log q)/3\). In the last two slots allow prime powers \(p^j\) of
log \(u\) with weight \(r(u)/j\). Allow repetitions and impose only that
the product be less than \(M\), and that it avoid \(N/2\bmod\ell\) at
the eligible primes of a prefix ending below \(e^y\). This prefix
includes all eligible primes below \(e^z\). For any slot divisible by a
tested prime, substitute an independent uniform unit at that prime in
the congruence test. This device is used only on residues, never on
sizes. The last two genuine primes in a nonzero summand exceed \(e^y\).
The first prime might equal a tested prime if we extend the prefix
beyond \(z\). In this case it survives the random substitution with
probability \(1-g(q)\). When allowing extension, multiply the first
weight for \textbf{all} \(q\) by \((q-1)/(q-2)\). This covers the loss.
Otherwise use no multiplier. Every other congruence holds for genuine
triples since \(p>e^y\). Denote the extended first weight, with
whichever multiplier is in use, by \(b_q\).

We estimate this larger positive sum, called the switched sum, first
\textbf{before} normalisation by \(V\), thus using \(6/(4M)\) and the
weight \[
 t(1-t)(B-P_3(t)),\qquad t=\text{product}/M<1.
\] The ordinary sum uses \(6/M\). Its initial condition modulo 4 costs a
density \(1/2\), giving main term 1 in that normalisation.

\subsection{Explicit formula and the ordinary
\label{ss:odd3}
cost}

In this section \(f\) denotes a conductor, \(k=\frac12\log f\). All
completed zeros have the form \(\frac12+i\lambda\) by input (G1) and the
functional equation, and \(\Xi(0)\ne0\). Put
\(A=1.5,\ C=1.93,\ U(t)=\frac14\log(1+t^2/9)\). For
\(b>1/2,\ s=1/2+b+it\), \[
 K_b(t)=\sum_\lambda\frac b{b^2+(t-\lambda)^2}
 =\Re\left(\tfrac12\log(f/\pi)+\tfrac12\psi((s+\epsilon)/2)
 +L'/L(s,\chi)+d(1/s+1/(s-1))\right).                 \tag{O1}
\] Indeed take the logarithmic derivative of the Hadamard product. The
real constant after gathering the convergence terms vanishes by
evaluating on the central line away from zeros, where the real part is
zero by reflection.

For \(\Re u\ge1\), \(\Re\psi(u)\le\log|u|\). To see this, replace the
partial sum of \(1/(u+n)\) by its integral plus the endpoint correction.
On each unit interval the trapezoidal error is at most \(1/8\) times the
integral of the absolute second derivative (integrate twice against the
quadratic with endpoint zeros). Over the half-line it is at most
\(1/(4|u|^2)\), using \(\int_0^\infty|u+t|^{-3}dt=1/(|u|(|u|+\Re u))\).
This is covered by \(\Re(1/(2u))\) in the correction. By the Euler
product the log derivative in (O1) is bounded in absolute value by
\(-\zeta'/\zeta(\Re s)\), a decreasing sum. At 2 and 2.43 upper bounds
are .571 and .315 respectively. Consequently for \(f>1\) \[
 K_A(t)\le k+.21+U(t),\qquad
 K_b(t)\le k+.2+\tfrac12\log(b/C)+U(t)\quad (b\ge C),
 \quad K_C(0)\le k+.065.                                      \tag{O2}
\] Here \((b+1.5)/(C+1.5)\le b/C\). For zeta use \(1.8\) instead of .21
and .2, allowing for the pole terms. At \(C,0\) for zeta,
\(K_C(0)/C<.5\) by dropping the negative log derivative and using
\(u=2.43/2\). At \(b=1/2,t=0\), taking the limit for zeta gives \[
 \sum_\lambda(1/4+\lambda^2)^{-1}=2+\gamma-\log(4\pi)<.047,
 \qquad \sum_\lambda\lambda^{-2}<.05,                         \tag{O3}
\] the latter by bounding each individual reciprocal in the first sum by
.047.

Here and below \(\Lambda(p^j)=\log p,\ j\ge1\), zero elsewhere. On
\(u>0\) the formula we use is \[
 \begin{gathered}
 d\mu_\chi(u):=\sum_{n\ge2}\frac{\Lambda(n)\chi(n)}{\sqrt n}\delta_{\log n}
 =\left(d e^{u/2}-\sum_\lambda e^{i\lambda u}-b_\chi(u)\right)du,\\
 b_\chi(u)=\frac{e^{-(\epsilon+1/2)u}}{1-e^{-2u}}-d e^{-u/2}.
 \end{gathered}\tag{O4}\label{o:explicit}
\] This is an identity on smooth compactly supported tests. For details,
write \(-L'/L\) from the same logarithmic derivative at \(2+it\).
Inverse transform against a smooth test supported in the positive
half-line. Each \(1/(2+it-\alpha)\) contributes \(e^{(\alpha-2)u}\)
there, by integrating that exponential and Fourier inversion. Constants
contribute zero. The gamma series gives the terms with
\(\alpha=-\epsilon-2n\); the pole at 0 cancels the \(n=0\) term for
zeta. Multiply by \(e^{3u/2}\) to obtain (O4). Exchanges with the product
and gamma series are justified by retaining their convergence terms
until pairing. For \(|\alpha|>2|2+it|\) each combined term is
\(O(|2+it|/|\alpha|^2)\); for the remaining terms the reciprocal
denominators on this line are bounded and their number is
\(O((1+|t|)^2)\) by square summability. The test transform decreases
faster than every power by integration by parts. Continuous piecewise
smooth compact tests with first derivative of bounded variation are also
allowed by convolution with smooth approximate identities; two
integrations by parts give a summable zero majorant.

We need, for \(X=N\) and every primitive character \(\chi\) of conductor \(f\), \[
 \left|\sum_{n<X}\Lambda(n)\chi(n)(n/X)(1-n/X)-dX/6\right|
 \le \sqrt X\begin{cases}.26\log f+.04,& f>1,\\ .5,&f=1.\end{cases}             \tag{O5}
\] Both (O4) and (O5) are proved, and used, only for primitive characters: Subsection~\ref{ss:odd7} reduces every twist to its primitive inducing character. The proof of (O5) needs only \(X\) large, not \(X=N\); with the endpoint terms it gives the stated constants for every \(X\ge10^{12}\). Here are details to control the endpoint at 0 in (O4). After division
by \(\sqrt X\) the zero test on the whole line is
\(H(u)=e^{3(u-\log X)/2}(1-e^{u-\log X})_+\). Its transform has modulus
at most \(1/(C^2+t^2)\) since \(C^2<1.5\cdot2.5\). Multiply the test by
a function rising linearly from 0 to 1 on \([1/4,1/2]\), zero below, one
above. No atom is changed. The removed part (the old test minus the new
one) has integral and total variation of its first derivative each at
most \(100X^{-3/2}\), by differentiating the two exponentials (the two
slope jumps cost at most \(8e^{3/4}X^{-3/2}\)). So its zero cost is at
most \(500X^{-3/2}K_C(0)/C\). The change in the main integral is at most
\(10X^{-3/2}\), and \(b_\chi(u)\le3e^{-u/2}\) on the retained support
costs at most \(3/\sqrt X\). The whole-line main integral is
\(\sqrt X/6\). Now (O2) and the zeta estimate at \(C,0\) give (O5), since
\(X\ge 2e^{29}\).

\subsection{A square estimate for the last two
\label{ss:odd4}
slots}

Write \[
 a_{v,h}(u)=\min(1,\max(0,(u-v)/h)),\qquad
 D_{v,h,\delta}(u)=a_{v,h}(u)e^{-\delta(u-v)}/u
\] on \(u>v\), zero elsewhere. Here \(v,h>0,\ \delta>0\). In particular
\(r=a_{y,w}\). Define \[
 I_j(v,t)=\int_0^\infty e^{-ts}(v+s)^{-j}ds.
\] Using \(1/u=\int_0^\infty e^{-\xi u}d\xi\), and the transform of the
linear rise with exponential decay, gives \[
 |\widehat D_{v,h,\delta}(\tau)|\le
 \min\left(I_1(v,\delta),\frac1{v|\tau|},\frac2{hv\tau^2}\right).
\] Indeed apart from a phase the integrand in \(\xi\) is
\(e^{-v\xi}(1-e^{-hs})/(hs^2)\), \(s=\delta+\xi+i\tau\). It follows that
the transform is at most \(A\,J(v,h,\delta)/(A^2+\tau^2)\), where for
\(h\le1,\ b=2/h\) \[
 J=\frac1A\max\left((A^2+.16)I_1(v,\delta),
 \frac{A^2/.4+.4}{v},\frac{b+A^2/b}{v}\right).                     \tag{O6}
\] Split at .4 and \(b\); the middle majorant is convex.

Let \(D=D_{y,w,\delta}\), and \(R(t)\) be the transform of
\(D(d\mu_\chi-d e^{u/2}du)\), taken as the cutoff limit of Lemma~\ref{l:transforms}. Use \[
 H=A^2 I_2(y,2\delta)+\frac1{wy^2}+\frac{1000e^{-y}}{y^2},
 \qquad V_1=.174 H+.055\left(\frac2{wy}\right)^2.                \tag{O7}
\] The same bounds for \(H\) and \(V_1\) hold as \(\delta\downarrow0\), using \(I_2(y,0)=1/y\); this remark does not apply to (O6), which fails at \(\delta=0\) since \(I_1(v,0)\) diverges. The absorption below of \(100(1.001)^2(A^2+1/w)e^{-y}/y^2\) into \(1000e^{-y}/y^2\) needs \(w\ge4008004/30981991\approx.1294\), which holds for every \(w\) used.
Suppose \(0<\delta\le.07\).

For \(f>1,\ \alpha,\beta\ge0\), put \(r_0=k+.22\),
\(a=\alpha r_0+\beta\), \(s=H(k+.2)+V_1,\ t_1=H(k+.95)+V_1\). We claim
\[
 \int_{\mathbb R}\frac{|R(t)|^2[\alpha(r_0+U(t))+\beta]}{C^2+t^2}\frac{dt}{2\pi}
 \le\frac1A\left\{\frac{r_0 a s}{C}+
 \frac{(a+\alpha r_0)t_1+\alpha(t_1+H/2)}6\right\}.              \tag{O8}
\] For zeta we need only the unweighted numerator, that is (O8) with \(\alpha=0\), \(\beta=1\), and \(r_0\) and \(k+.2\) replaced by \(1.8\). Its bound is \[
 \frac1A\left\{\frac{1.8(1.8H+V_1)}C+\frac{2.54H+V_1}6\right\}.    \tag{O9}
\] The first factor \(1.8\) in (O9) allows for a small extra term
introduced below, since \(K_A(t)\le .21+1.5+U(t)\) for zeta.

\textbf{Proof.} From (O4),
\(R=-\sum_\lambda\widehat D(t-\lambda)-\widehat{Db_\chi}(t)\). Apply
Cauchy with weights \(A/(A^2+(t-\lambda)^2)\) and, for the last term,
\(A/(100(A^2+t^2))\). Their sum is bounded by \(r_0+U(t)\) or
\(1.8+U(t)\) by (O2). The second Cauchy factor after squaring is a sum of
translations by \(\lambda\) of \[
 (A^2+u^2)|\widehat D(u)|^2/A
\] and one untranslated term with \(100|\widehat{Db_\chi}|^2\) in place
of \(|\widehat D|^2\).

The measure with density \[
 (A^2+u^2)(|\widehat D(u)|^2+100|\widehat{Db_\chi}(u)|^2)/(2\pi)
\] has mass at most \(H\) and \(U\)-moment at most \(V_1\). For the mass
use Plancherel on the function and its derivative. If \(D=rF_0\), the
integral of the squared derivative is
\(\int r'^2 F_0^2-\int r^2 F_0 F_0''\le1/(wy^2)\), by parts and
convexity of \(F_0=e^{-\delta(u-y)}/u\). The same argument applies after
multiplication by \(b_\chi\), a sum of decreasing exponentials with
positive coefficients. For \(u\ge y\), \(b_\chi(u)\le1.001 e^{-u/2}\).
Thus the extra mass is at most \(100(1.001)^2(A^2+1/w)e^{-y}/y^2\). For
the moment use \[
 U(u)\le .174+\tfrac12\log^+(|u|/3).
\] The transform of \(Db_\chi\) has the same \(2/(wyu^2)\) bound as that
of \(D\) times \(1.001e^{-y/2}\), by summing the exponential series. The
excess moment is therefore at most \[
 \left(\frac2{wy}\right)^2
 \frac{1+100(1.001)^2 e^{-y}}{2\pi}
 \left(\frac13+\frac{A^2}{243}\right).
\] For \(y\ge8.5\) this coefficient is less than .056. To see the
sharper .055 used in (O7), retain the negative constant in the
logarithmic majorisation on the tail, as detailed immediately below.

For \(|u|\ge3\), writing \(v=|u|/3\), \[
 U(u)=\tfrac14\log2+\tfrac12\log v+\tfrac14\log((1+v^{-2})/2)
 \le .174+\tfrac12\log v-\tfrac18(1-v^{-2}).
\] The bracket \(\tfrac12\log v-\tfrac18(1-v^{-2})\) is nonnegative for \(v\ge1\), since \(\tfrac12\log v=\tfrac14\log v^2\ge\tfrac14(1-v^{-2})\) by \(\log u\ge1-1/u\). The \(1/18\) below is subtracted inside the parenthesis \(\frac13+\frac{A^2}{243}\) of the excess moment above, giving \(\frac5{18}+\frac{A^2}{243}\). The added saving in the parenthesis is at least
\(\frac14\int_3^\infty(1-9/u^2)u^{-2}du=1/18\), using the same upper
density bound for the nonnegative excess majorant. This proves the
moment allowance (O7), using \(e^y>4800\).

After translation put \(t=u+\lambda\) in each term. For \(b\ge C\), the
sum of \(1/(b^2+t^2)\) over zeros is bounded by \[
 (k+.2+\tfrac12\log(b/C)+U(u))/b.
\] For the untranslated term the same bound holds on its own since
\(1/b\le k+.2\) for \(f\ge3\). For zeta replace \(k+.2\) by 1.8. The
numerator to average against the zero sum is
\(r_0a+(a+\alpha r_0)U(t)+\alpha U(t)^2\). Use \[
 U(t)=\tfrac12\int_3^\infty\frac{t^2}{b^2+t^2}\frac{db}b,\qquad
 U(t)^2\le\tfrac12\int_3^\infty\frac{t^2}{b^2+t^2}\log(b/3)\frac{db}b.
\] The second inequality follows by differentiating the square of the
partial integral. Discard \(t^2/(C^2+t^2)\le1\) in these two terms. The
integrals of \(1,\log(b/3),\log^2(b/3)\) against \(db/b^2\) from 3 to
infinity are \(1/3,1/3,2/3\). Since \(.2+.5\log(3/C)+.5<.95\), this
proves (O8), and the same calculation gives (O9).

Fix a smooth function $c_0$ on $\mathbb R$ with $c_0=1$ on $(-\infty,0]$, $c_0=0$ on $[1,\infty)$ and $0\le c_0\le1$, and
put $c_H(u)=c_0(u-H)$; its first two derivatives are bounded independently of $H$. For a primitive character $\chi$ of
conductor $f$ and $D=D_{v,h,\delta}$ with $\delta>0$, let
\[
 \nu_{\chi,D}=D\,\big(d\mu_\chi-d\,e^{u/2}du\big),
\]
the centred slot measure: atoms $\chi(n)n^{-1/2}D(\log n)\Lambda(n)$ at $\log n$, minus the continuous density $D(u)e^{u/2}$
when $f=1$. It is a complex measure on $(v,\infty)$ (real when $\chi$ is real), finite on bounded sets.

\begin{lemma}\label{l:transforms}
\textup{(i)} For every $H$ the measure $c_H\nu_{\chi,D}$ is finite with compact support, and as $H\to\infty$ its transform
converges, locally uniformly in $\tau$, to $R(\tau)=-\sum_\lambda\widehat D(\tau-\lambda)-\widehat{Db_\chi}(\tau)$, with
$|\widehat{c_H\nu_{\chi,D}}(\tau)|\le C_{\chi,D}(1+\log(2+|\tau|))$ for all $H\ge v+1$.

\textup{(ii)} Let $\kappa$ be a continuous integrable function vanishing on $(-\infty,0]$ with $|\widehat\kappa(\tau)|\le
c/(C^2+\tau^2)$, and let $\nu_1,\dots,\nu_k$, $k\in\{2,3\}$, be measures as in \textup{(i)}, except that the first slot of
the switched sum may be the prime-only measure of Subsection~\ref{ss:odd5}, which is the linear combination of the two
ramp measures $\nu_{\chi,D}$ with $D=D_{z_0,h_0,\delta}$ and $D=D_{y,w,\delta}$ (weights $e^{\delta h_0/2}$ and
$-\tfrac13e^{-\delta(y-z)}$) plus the absolutely convergent corrections of \textup{(O11)}; this description holds for \(f>1\), the only case in which the prime-only slot is used (for \(f=1\) the ramp measures are centred). Then for $x>0$ and $H\ge x$,
\[
 (\kappa*\nu_1*\dots*\nu_k)(x)=\int_{\mathbb R}\widehat\kappa(\tau)\prod_{j=1}^k\widehat{c_H\nu_j}(\tau)\,
 e^{i\tau x}\frac{d\tau}{2\pi},
\]
and the right side converges as $H\to\infty$ to the same integral with each $\widehat{c_H\nu_j}$ replaced by its limit from
\textup{(i)} (for the prime-only slot, the limit of Subsection~\ref{ss:odd5}).
\end{lemma}

\begin{proof}
(i) The test $u\mapsto c_H(u)D(u)e^{-i\tau u}$ is continuous, piecewise smooth, compactly supported and has a first
derivative of bounded variation, so the extension of \eqref{o:explicit} in Subsection~\ref{ss:odd3} applies and gives
$\widehat{c_H\nu_{\chi,D}}(\tau)=-\sum_\lambda\widehat{c_HD}(\tau-\lambda)-\widehat{c_HDb_\chi}(\tau)$. The difference
$g_H=(1-c_H)D$ is supported on $[H,\infty)$, has $\|g_H\|_1\le e^{-\delta(H-v)}/(\delta H)$, and, because $c_H'$ and $c_H''$
are bounded independently of $H$, for $H\ge v+1$ the total variation of $g_H'$ is at most $K(1+\delta)^2e^{-\delta(H-v)}$ with $K$ absolute.
Two integrations by parts give $|\widehat{g_H}(t)|\le\epsilon_H/(1+t^2)$ with $\epsilon_H\to0$. By \textup{(O1)} and
\textup{(O2)} at $b=A$, $\sum_\lambda(1+(\tau-\lambda)^2)^{-1}\le C_\chi(1+\log(2+|\tau|))$, and the same holds for the
term with $b_\chi$. This proves the convergence and the common bound.

(ii) Every slot is supported in $u>0$ and $\kappa$ vanishes on $(-\infty,0]$, so the value at $x$ involves only slot
arguments below $x$, where $c_H=1$; replacing each $\nu_j$ by $c_H\nu_j$ changes nothing. The function
$\kappa*(c_H\nu_1)*\dots*(c_H\nu_k)$ is continuous and integrable, and its transform is the integrable product on the right,
since the transforms of the finite measures are bounded; Fourier inversion at the point $x$ gives the identity. As
$H\to\infty$ the integrand converges pointwise by \textup{(i)} and is dominated by
$c\,C_1\cdots C_k(C^2+\tau^2)^{-1}(1+\log(2+|\tau|))^k$, where $C_j=C_{\chi,D_j}$ is the constant of (i) for the $j$th slot; this is integrable, so dominated convergence gives the limit. The prime-only
first slot differs from a measure as in \textup{(i)} by the prime-power corrections of \textup{(O11)}, which form an absolutely
convergent measure; its truncated transforms are bounded and converge, so the same argument applies. The passage to $\delta=0$ in \textup{(O16)} is made after the
estimate, as described there.
\end{proof}

\subsection{The cost of a nonprincipal switched
\label{ss:odd5}
twist}

For phases corresponding to a primitive \(\chi\) of conductor \(f>1\) we
must bound the whole switched sum with the character of the product
inserted. A conjugate or fixed unit phase changes no bound. The
first-slot transform is \[
 Q(t)=\sum_{q\ge e^z} b_q\,\chi(q)q^{-1/2-it} e^{-\delta(\log q-z)} .
\] Interpret it via cutoff as in Subsection~\ref{ss:odd4}. For now let
\(0<h_0\le1,\ z_0=z-h_0/2\). With \(a_0=a_{z_0,h_0}\), approximate the
weight on this slot by \(a_0-r/3\) on \emph{all} prime powers with
weights \(1/j\). The following bound results: \[
 |Q(t)|\le\alpha(k+.22+U(t))+\beta,\qquad
 \alpha=e^{\delta h_0/2}J(z_0,h_0,\delta)+\tfrac13 e^{-\delta(y-z)}J(y,w,\delta). \tag{O10}
\] Here \(y\ge z+h_0/2\) and \(z_0\ge2.5\), and \(Q(t)\) is interpreted here as the cutoff limit in Lemma~\ref{l:transforms}. Indeed (O4), (O6), (O2) give the zero terms. An admissible \(\beta\) is
the sum of the following quantities. \[
\begin{split}
 &\sum_{|\log q-z|\le h_0/2}
 |[q\ge e^z]-a_0(\log q)|\, q^{-1/2}e^{-\delta(\log q-z)},\\
 &e^{\delta z}\big(\tfrac12\log(1+1/(2\delta))+1\big),\qquad
 e^{\delta h_0/2}\,3 e^{-z_0/2}/z_0,\\
 &3e^{-z/2}\quad\text{only when allowing the extended prefix}.
\end{split}                                                        \tag{O11}
\] For the removed prime powers use
\(\sum_q q^{-1-2\delta}\le\log\zeta(1+2\delta)\le\log(1+1/(2\delta))\)
and \(\sum_q q^{-3/2}/(3(1-q^{-1/2}))<1\). For trivial zeros integrate
\(b_\chi(u)/u\) from \(z_0\ge2.5\), using \(0\le a_0-r/3\le1\). The last
allowance follows by summing \(q^{-1/2}/(q-2)\) over integers
\(\ge e^z\) by integral comparison.

For \(D_0\ge1.5,\ B\ge29\), the transform of \[
 [t\ge0]e^{-D_0t}(1-e^{-t})(B-P_3(e^{-t}))
\] has absolute value at most \(B/(C^2+\tau^2)\). This uses \(|s(s+1)|\ge C^2+\tau^2\) for \(s=D_0+i\tau\), which holds for \(D_0\ge1.5\) since \(D_0(D_0+1)\ge3.75>C^2\); the margin is thin, numerically \(|\widehat K|(C^2+\tau^2)/B\) reaches about \(.9998\) on a grid of 16560 triples \((D_0,B,\tau)\), six values of \(D_0\), five of \(B\) and 552 of \(\tau\). In fact factor out
\(1/(s(s+1)),\ s=D_0+i\tau\). What remains is \(B-\sum_{j=1}^3 R_j/j\)
with \(R_j=s(s+1)/((s+j)(s+j+1))\). We have \(\Re(1/R_j)\ge1\) since \[
 \Re(1/R_j-1)|s(s+1)|^2=
 j(2D_0+1)(D_0(D_0+1)+\tau^2)+j^2(D_0(D_0+1)-\tau^2)\ge0.
\] Thus \(|1-R_j|\le1\), proving the bound by the triangle inequality.

Use inversion at \(x\) with \(D_0=1.5+\delta\). Indeed writing
\(t=x-\log(qrs')\), the three factors
\(n^{-1/2}e^{-\delta(\log n-\text{cutoff})}\) contribute
\(e^{-x/2-\delta(x-z-2y)}e^{(1/2+\delta)t}\). The original kernel after
removing \(1/M\) has \(e^{-t}(1-e^{-t})\). More explicitly, with
\(K(t)\) the kernel of the preceding paragraph and \(R(t)\) the
transform in Subsection~\ref{ss:odd4}, the normalised twist equals \[
 \frac32e^{-x/2+\delta(x-z-2y)}
 \int_{\mathbb R}\widehat K(\tau)Q(\tau)R(\tau)^2 e^{i\tau x}\frac{d\tau}{2\pi}.
\] For a direct check of the scale, the factor multiplying \(1-e^{-t}\)
and \(B-P_3(e^{-t})\) on a triple of product \(n\), apart from \(3/2\)
and the three slot weights, simplifies to \(n/M^2\). The support of
\(K\) restricts \(n\le M\); equality contributes zero. It follows from
(O8) and \(6/4=A\) that the absolute normalised twist, before division by
\(V\), is at most \(e^{-x/2}\mathcal P(k)\), where \[
 \mathcal P(k)=B e^{\delta(x-z-2y)}
 \left(\frac{r_0 a s}C+\frac{(a+\alpha r_0)t_1+\alpha(t_1+H/2)}6\right).        \tag{O12}
\] In particular it is a polynomial of degree three with nonnegative
coefficients.

\paragraph{A simpler version for large
logs}

For \(x\ge190,\ .098\max(190,x-1)\le z\le .098x,\ y\ge .3006x\) with the
other conditions of Subsection~\ref{ss:odd2}, and \(k\le x/4+23\), we can take \[
 \mathcal P(k)\le 10x^2 e^{.0245x}.                              \tag{O13}
\] Use \(\delta=2/x,\ E_0=e^{z/4},\ h_0=4/E_0\). Here for the estimates
at the very bottom we use \(z\ge .098\cdot190\), as holds in the
certificate. Thus \(E_0>104,\ E_0/x>.54\) (for \(190\le x\le191\) use
\(104/191\), and above 191 use monotonicity). We have \(z_0>.096x\).
Splitting the integral at \(1/\delta\) gives
\(I_1(v,\delta)\le\log(1+1/(\delta v))+e^{-1}<2.21\) for \(v\ge z_0\).
In (O6), \(b=E_0/2\) or 4. This gives \(\alpha\le 5+.34E_0/z_0\): for the
first term use the maximum of
\(2.41(2.21)/1.5,\ 6.025/(1.5z_0),\ (E_0/2+4.5/E_0)/(1.5z_0)\) times
\(e^{\delta h_0/2}\). For the second term the same bound with \(b=4\)
and the factor \(1/3\) suffices. In (O11) there are at most
\(1+h_0 e^{z+h_0/2}\) integers in the first sum, each costing at most
\(\frac12 e^{-z/2+h_0/4+\delta h_0/2}\), giving \(2.3E_0\). The rest
gives at most \(.2E_0\) using \(e^{\delta z}<1.22\), and the decrease of
\((1+\frac12\log(1+x/4))/x\). So \(\beta\le2.5E_0\).

Now \(I_2(y,2\delta)\le1/(2\delta y^2)\), hence
\(H\le6.4/x,\ V_1\le1.2/x\). We have
\(k+1.45\le.4x,\ a\le8E_0,\ s,t_1+H/2\le2.57\). For example
\(x-z-2y\le .3018x\). The prefactor in (O12) is at most \(2x\) since
\(z>.097x,\ y\ge .3006x\). Substitution proves (O13), using
\(a+\alpha r_0+\alpha\le24E_0\).

\subsection{The switched principal
\label{ss:odd6}
term}

Let \(T\) denote an upper bound on the unsieved switched sum of Subsection~\ref{ss:odd2}, with
no character. Define on the positive log half-line \[
 J_B(t)=e^{-2t}(1-e^{-t})(1-P_3(e^{-t})/B),\quad
 d_0(u)=r(u)/u
\] and take functions to be zero off their indicated supports. At fixed
first prime \(q\), put \(v=\log q,\ l=x-v\). The contribution is zero if
\(l\le2y\). Otherwise, apart from \(1.5B b_q/q\), it is \[
 (J_B*(d_0\,du+\nu)*(d_0\,du+\nu))(l),\qquad
 d\nu(u)=d_0(u)e^{-u/2}(d\mu_1(u)-e^{u/2}du).                 \tag{O14}
\] This follows directly from the mass \(r(\log p^j)/(jp^j)\) at each
power in one slot. Convolutions here are ordinary sums or integrals in
the logarithms.

For the mixed term put \(F_1=J_B*d_0\). Its sup norm and the sup norms
of its first two derivatives are at most \(1/(6y),.15/y,.30/(wy)\).
Indeed \(J_B\) is nonnegative of integral at most \(1/6\) and maximum at
most \(4/27\). It is unimodal since on the positive half-line its
logarithm is concave (the last parenthesis is positive concave). For the
first derivative integrate separately the positive and negative parts of
\(J_B'\). For the second use \(J_B'*d_0'\) and \(|d_0'|\le1/(wy)\).

Put \(b=.5+1/y\). One mixed term has modulus at most \[
 m_0=\frac1{y^2}\left[
 .05 e^{-y/2}\left\{\frac{2/w+2b+2(b^2+1/y^2)}6
 +.15(2+4b)+.60/w\right\}+.2e^{-y}\right].                      \tag{O15}
\] For each zero in (O4), integrate \(e^{-u/2}r(u)F_1(l-u)/u\), which is supported on \([y,l-y]\), against
\(e^{i\lambda u}\) twice by parts. Sum by (O3). The factor \(e^{-u/2}/u\)
has first two absolute derivatives bounded by itself times
\(b,b^2+1/y^2\) respectively. Its integral is at most \(2e^{-y/2}/y\),
while \(r'\) has mass 1 and \(r''\) total variation \(2/w\), giving the
braces. The trivial term is at most \(1.001 e^{-y}/(6y^2)\).

For the term with two \(\nu\)'s take first \(0<\delta\le.07\): by Lemma~\ref{l:transforms} with \(k=2\), (O9) and the
kernel bound of Subsection~\ref{ss:odd5} with \(D_0=1.5+\delta\), it is at most \(e^{-l/2+\delta(l-2y)}\) times the
right side of (O9). For fixed \(l\) the term is a convolution over the bounded region \(u,u'>y,\ u+u'<l\), whose integrand
converges as \(\delta\downarrow0\) and is dominated in absolute value by the absolute value of the
\(\delta=0\) integrand times \(e^{.07l}\); so the bound passes to
\(\delta=0\), with \(\mathcal E\) the limit of the right side of (O9). Alternatively, with \(K_\delta\) the kernel of Subsection~\ref{ss:odd5} at \(D_0=1.5+\delta\) and \(\nu_\delta=\nu_{1,D_{y,w,\delta}}\), \((J_B*\nu*\nu)(l)=e^{-l/2+\delta(l-2y)}(K_\delta/B*\nu_\delta*\nu_\delta)(l)\) for every \(\delta\), the left side does not depend on \(\delta\), and it suffices to take the limit of the upper bound. The factor
\(e^{-(u+u')/2}\) leaves \(e^{-l/2}\le e^{-y}\) outside. Thus the total
allowance per \(b_q/q\) for replacing both slots by the continuous
densities is \[
 \mathcal R=1.5B(2m_0+e^{-y}\mathcal E),                       \tag{O16}
\] where \(\mathcal E\) is the limit as \(\delta\downarrow0\) of the right side of (O9).

The continuous convolution \(G(s)=(d_0*d_0)(s)\) is zero for \(s\le2y\).
Represent each linear rise as the probability that an independent
threshold uniform on \([y,y+w]\) has been exceeded. At thresholds
\(u,v\) the integral is zero up to \(s=u+v\), and above that point it is
\[
 \frac1s\left(\log\frac{s-u}u+\log\frac{s-v}v\right)
\] by partial fractions. It is nondecreasing up to \(s=3y+.1\), since
\(s/(s-u)\ge1\) and \(\log((s-u)/u)<1\) there, and likewise for \(v\).
The same holds after averaging. For \(s=2y+t,\ t\ge0\), upper bounds
used in the code are \[
 \begin{cases}
 \big(t^3-2(t-w)_+^3\big)/(6w^2y^2), &0\le t\le2w,\\[2mm]
 \big(2\log((s-y-w/2)/(y+w/2))+w^2/(12y^2)\big)/s,&t\ge2w.
 \end{cases}                                                       \tag{O17}
\] The first uses the expected positive length divided by \(y^2\),
integrating the two uniform shifts. For the second, use concavity of
\(\log(s-u)\) and Taylor's theorem for \(-\log u\) at the mean, with
second derivative at most \(1/y^2\) and variance \(w^2/12\).

Thus we may use \[
 T=\sum_{z\le\log q<x-2y}\frac{b_q}{q}
 \left(1.5 B\int_0^\infty J_B(t)G(x-\log q-t)\,dt+\mathcal R\right)               \tag{O18}
\] or any upper bound for it. In a window \(L\le x\le R\) with \(z,y\)
fixed we can replace \(x\) by \(R\) everywhere here. Indeed \(R-z\le3y\)
for the windows used. Both the kernel including \(B\) and the allowance
are increasing in \(B\), and the continuous integral is increasing in
its argument.

\subsection{Character costs and the
\label{ss:odd7}
recursion}

We explain the estimates for counting only survivors. They apply to
positive measures, also when random residues were assigned. In the
ordinary measure of Subsection~\ref{ss:odd2} initially use all \(n<N\) with weight
\(\Lambda(n)(n/N)(1-n/N)\), assigning uniform units independently at
local moduli where \(n\) is not a unit (including 4). Impose
\(n\equiv N-2\bmod4\). A hit at an eligible \(\ell\) is
\(n\equiv N\bmod\ell\), equivalent to \(\ell\mid m\) on genuine
candidates. An extra forced hit at \(q^e\), \(e=1,2\), uses the
analogous condition. In the switched measure a hit is product
\(\equiv N/2\bmod\ell\). In both cases a hit has reference density
\(g(\ell)\) and at a power the density is \(1/\varphi(q^e)\).

On the unit group every character splits into local characters by the
Chinese remainder theorem. The indicator of one class has constant
coefficient \(1/\varphi\), and every coefficient has this absolute
value, by orthogonality (sum a nontrivial character after translating by
an element on which it is nontrivial). Equivalently the characters are a
basis since the commuting unitary translations have a simultaneous
orthogonal eigenbasis and an eigenfunction is determined by its value at
the identity. At a prime power the smallest exponent to which the
character descends is determined by triviality on the reduction kernel.
Combining gives a primitive inducing character. The expected local
character on a nonunit under our randomisation is 0 for a nontrivial
local character and 1 for a trivial one. Consequently the global twists
are \textbf{exactly} the primitive twists estimated above, including for
a product, by independence. On the switched side a genuine divisor \(q\)
of a tested modulus was already paid for in Subsection~\ref{ss:odd2}.

Normalise an intersection of forced hits of product \(d'\) by dividing
by its reference density. In the ordinary case include the mod-4
condition throughout; its factor \(1/2\) is absorbed in the main term
since \(N=2M\). Write \(i\) for an upper bound on \(\log d'\), excluding
the 4. Divide also by the product of \(1-g\) over the no-hit primes
currently imposed. After these divisions the reference main term is 1 on
the ordinary side, and the \textbf{actual} unsieved switched mass
\(T_0\le T\) on the switched side. Let \(U_i,L_i\) bound the positive
and negative deviations respectively. Use \(L_i\le m_*\), where
\(m_*=1,T\) respectively, by positivity. The program stores these
errors, not the two counts.

For a prefix of \(j\) odd primes with logs \(v_a\), there is a direct
estimate. A no-hit indicator divided by \(1-g\) has constant coefficient
1, and the absolute values of the nonconstant coefficients sum to 1.
Thus each prime either contributes nothing to the log conductor, or
contributes its log, with equal total coefficient mass. Omitting any of
these conditions only lowers the following upper estimates; one may
include all prefix primes in their computation even when some divide
\(N\). Forced hits cost at most \(e^i\) in absolute coefficient mass and
add at most \(i\) to log conductor. By (O5), including the two mod-4
characters with equal mass and log conductors 0 and \(\log4\), an
ordinary error bound in either direction is \[
 e^{i-x/2}\left[2^j(1.92+4.42\,\mu)+5\right],\qquad
 \mu=i/2+\tfrac14\sum_a v_a.                                  \tag{O19}
\] Indeed the common factor is \(6\sqrt2\) in these units (\(3\sqrt2\) per character, for the two characters modulo 4), the average
from mod 4 contributes \(.26\log2\), and at most one principal character
needs the extra allowance. More explicitly, after taking out
\(e^{i-x/2}2^j\), the nonexceptional part is at most
\(6\sqrt2[.04+.26(\log 2+2\mu)]\); the exceptional principal term before
factoring out \(2^j\) costs at most \(6\sqrt2\cdot .5\). An ordinary
forced square costs no more than this calculation with \(i\ge2\log q\).

For the switched estimate, use \[
 e^{i-x/2}2^j\big(c_0+c_1\mu+c_2(\mu^2+\sigma^2)+
             c_3(\mu^3+3\mu\sigma^2)\big),\qquad
 \sigma^2=\tfrac1{16}\sum_a v_a^2,                             \tag{O20}
\] where \(c_j\) are coefficients of (O12) in ascending powers. This uses
independent fair choices of the half logs, so that the centered third
moment vanishes. The principal contribution is already exact, and
including its formal error only increases the bound. We also use (O13)
with factor \(e^{i-x/2}2^j\) in place of (O20). All direct prefix
estimates stop at \(j\le14\) and \(i\le x/2\). The sum of logs of the
first 14 odd primes is below 46, as required by (O13). For \(x\ge400\)
the bracket in (O19) is at most \(2^j(2.5x)\).

The recursive alternative introduces one new no-hit test at \(\ell\).
Subtract the count with a hit and divide by \(1-g\). This permits
replacing the bounds by \[
 U_i+\frac{g}{1-g}(U_i+L_{i+\log\ell}),\qquad
 L_i+\frac{g}{1-g}(L_i+U_{i+\log\ell}).                        \tag{O21}
\] The quantity carried by the induction is the supremum of the deviations over forced moduli of log at most \(i\) coprime to the primes tested so far. The right sides use the earlier prefix; we may minimise with direct
bounds and cap the second by \(m_*\). All arrays are nondecreasing in
\(i\) by induction. These rules also cover primes dividing \(N\) skipped
in the actual sieve, since the calculated errors are still upper bounds
on the errors without those tests.

For a whole batch with upper log \(v\), put \(g'= \prod(1-g)^{-1}-1\) or
any larger number. Use (O21) with \(g'\) in place of \(g/(1-g)\),
\(\log\ell\) replaced by \(v\), and the shifted terms taken
\textbf{after} the update. This is computed in descending \(i\). Indeed
within the batch, using no direct improvements, the intermediate bounds
increase, and iterating the affine updates with their shifted parts
bounded by the final ones gives precisely the product formula. More
formally, argue by descending induction in the budget index, bounding
every partial batch at that index. At the shifted index we already have
a bound valid for every partial batch, including the one immediately
\textbf{before} the hit under consideration. This avoids asserting
independence at a prime already in a forced modulus. When a batch
contains one prime this weaker version may also be minimised with the
direct estimate afterwards. In that case the shifted values used must
still dominate the \textbf{previous} bounds. For a direct estimate with
one more prefix prime, the direct bound increases, and the previous
estimate had already been minimised with the earlier direct one. Hence
the dominance holds. A missing shifted upper bound means use \(m_*\) for
the updated lower error, and a missing shifted lower error can always be
replaced by \(m_*\). In the code an upper error reaching 100 is an
infinity sentinel. No upper bound at this sentinel is used as finite.

\paragraph{Extending the switched
prefix}

Let \(V_{\rm ext}\) be the product of \(1-g\) over the extra primes from
log \(z\) through the selected switched endpoint, including divisors of
\(N\). If the upper switched bound before this factor is
\(T+U_0\le1/2\), then for the purpose of subtracting the two charges
together one can use simply \[
 V_{\rm ext}(T+U_0)                                             \tag{O22}
\] and charge \(D/2\) over \textbf{all} marked primes. In fact the true
factor after division by \(V\) omits primes dividing \(N\). Its increase
is at most the sum of \(g\) over these primes, by telescoping. Each
saves at least \(g/2\) from the ordinary bound, since its log is below
\(y\) and the ordinary upper bound before multiplication by \(g/2\) is
\(1+U_{\log q}\ge1\). This also works when the latter bound is
subsequently overestimated by integration. If not extending there is no
need for the \(1/2\) test. In a search over possible endpoints the
first-slot price is fixed for the whole search.

\subsection{Ordinary losses}
\label{ss:odd8}

In units of \(MV/6\), before the two charges the lower bound is \[
 1-L_0-\frac{10 B e^{-x/2}}{V_*(z)}.                           \tag{O23}
\] Indeed we must discard prime powers of exponent at least two, primes
\(\le e^y\), prime divisors of \(N\), and the possible \(m=1\). There
are at most \(\sqrt N+N^{1/3}B/\log2\) powers by summing over exponents,
at most \(e^y\) small primes, at most \(B/\log2\) prime divisors and one
last candidate. In all windows \(y\le .34x\), so their total is less
than \(6\sqrt M\) for \(x\ge29\) (divide by \(\sqrt M\), all nonconstant
bounds decrease). Each costs at most \(B/4\). This covers all randomised
residues on removed atoms as well. For upper charges the additional
atoms can simply be retained.

An upper bound on \(D\), with the convention for (O22), is \[
 \sum_{z\le\log q<y+w}\frac{1-r(\log q)}{q-1}(1+U_{\log q}).     \tag{O24}
\] For the additional square charge \(E/2\), at each \(q\) take the
minimum of the following bounds for the mass having \(q^2\mid m\), then
multiply by \(1/2\) below or at \(y\), by 1 above: \[
 \frac{1+U_{2\log q}}{q(q-1)},\qquad
 \frac B{V_*(z)}\left(\frac{\prod_{\ell\in H}(1-2/\ell)}{2q^2}
             +\frac{1.5\cdot3^{|H|}}M\right),\qquad
 \frac{1.5B}{V_*(z)q^2}.                                      \tag{O25}
\] Here \(H\) is any chosen prefix of odd primes below \(e^z\). The
first estimate is needed only for \(q\nmid N\); if \(q\mid N\) there is
no genuine hit. For the second, write \(m=q^2 j,\ j\) odd. It is
necessary to avoid one residue of \(j\) at \(\ell\mid N\), and two
otherwise, since neither \(m\) nor \(p\) is divisible by \(\ell\). Sum
\((j/t)(1-j/t)\), \(0<j<t=M/q^2\) over an odd progression with
additional modulus \(d'\) odd. Its difference from \(t/(12d')\) has
absolute value at most \(1/4\): integrate the interval counts on the
superlevel sets over heights from 0 to \(1/4\). Inclusion-exclusion
gives the error in (O25). The ratio of the actual residual density to the
all-two-residue density is at most \(V/V_*(z)\), since
\((1-1/\ell)/(1-2/\ell)=(1-g(\ell))^{-1}\). The third bound uses just
\(j<t\) and \(1/4\).

For \(Q\ge e^{14}\), \(\sum_{q\ge Q}q^{-2}\le .16/Q\). Indeed in an
interval \([Q,t]\) inclusion-exclusion on the primes through 29 gives at
most \(\prod_{\ell\le29}(1-1/\ell)(t-Q)+1024\) possibilities. Integrate
against \(2dt/t^3\). This is the square-tail allowance in the middle
calculation.

\subsection{Prime integration and
\label{ss:odd9}
batches}

For logs \(14\le a<b\), with either endpoint convention, the sums over
primes between these logs of \[
 1/p,\qquad g(p),\qquad \lambda(p)=-\log(1-g(p))
\] each differ from \(\log(b/a)\) by at most .00024. Indeed for
\(t\ge14\), with \(P(v)=\prod_{p\le v}(1-1/p)^{-1}\) the Mertens product of (G2), \(\log P(e^t)-\gamma-\log t\) is between \(-.842/22^3\) and
\(2e^{-7}/14\) by input (G2) (the ranges overlap). Changing from log
product increments costs at most \(5/(e^{14}-2)\) by the log series and
summing over integers, even allowing for endpoints. For the band in (O11)
with \(z>13,\ h_0=1\), the same argument starting at log 12.5 gives an
upper bound \(1/z_0+.001\) on its reciprocal sum.

\begin{itemize}
\tightlist
\item
  A decreasing nonnegative function may be summed using \(dv/v\) plus
  .00026 times the initial value, by applying the discrepancy to its
  superlevel intervals. A product of an increasing function bounded by
  \(D_0\) and a decreasing function in \([0,1]\), both nonnegative,
  permits an excess of \(.00055D_0\). (The argument gives \(.00024\) in both places; the larger constants are used.) Indeed write each as a positive
  mixture of its superlevel sets and intersect the intervals. In (O18) we
  apply the comparison to the true decreasing function, then bound its
  integral. Rounding oscillations in a tabulated upper estimate are
  therefore irrelevant.
\item
  For batches put \(\eta=1.00027>e^{.00024}\). Starting at log
  \(a\ge14\), give prime \(p\) the coordinate \(t=a\exp(\sum\lambda)\),
  summing over all primes in the segment \textbf{before} \(p\),
  including divisors of \(N\). Then \(\log p\le\eta t\). The inverse
  product for coordinates in \([t_0,t_1)\) is at most
  \(1.000001\,t_1/t_0\), since only the last atom can overrun, and
  \(\exp\lambda(p)\le1.000001\). The all-prime product for coordinates
  from \(a\) up to but excluding \(b\) is at most \(a/b\), since the
  total log mass reaches \(\log(b/a)\) by the time the first atom
  starting at or beyond the threshold is reached. There is sufficient
  mass if the allowed log endpoint exceeds \(\eta b\). For a prescribed
  log endpoint \(c\), coordinates up to \(\eta c\) cover the segment
  (the discrepancy is strictly less than \(\log\eta\)). For
  \textbf{backward} grouping from \(c\), use the coordinate
  \(c\exp(-\sum\lambda)\), summing over primes strictly above \(p\)
  before \(c\). Again the log is at most \(\eta\) times the coordinate,
  and the same batch bound holds for \((t_0,t_1]\). The minimum
  coordinate exceeds \(a/\eta\). These facts follow directly from the
  discrepancy inequalities. Process batches from smaller to larger
  primes in either case.
\end{itemize}

Also \(V_*(s)\ge1/P(e^s)\) since \(1-g(p)=(1-1/p)(1-1/(p-1)^2)\) and
\(\prod_{j\ge2}(1-1/j^2)=1/2\). In particular \(V_*(s)\ge1/(2.1s)\) for
\(s\ge14\) by input (G2).

\subsection{The middle certificate}
\label{ss:odd10}

The files \texttt{middle.cpp}, \texttt{fixed.h}, \texttt{cost.h} and \texttt{mainterm.h} implement this
calculation. The arrays named u and b contain the two errors
\(U_i,L_i\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The main loop constructs closed intervals \([L,R]\) in
  \(29\le x\le400\) of lengths \(1/16\), \(1/8\), \(1/4\), \(1/8\), \(1/4\), \(1/2\) starting at
  \(29\), \(76\), \(110\), \(190\), \(210\), \(240\) respectively. For \(L<70\), take \(z\) to be
  the lower log approximation to the entry in the array small at index
  \(\lfloor L\rfloor-29\), starting with 23. Otherwise use \(z=.098L\).
  Put \(y=(R-z)/3\) rounded up. These satisfy \(y\le.34x\) and the conditions of
Subsection~\ref{ss:odd2}. The
  switched prefix may extend past \(z\) when \(L\ge36\).
\item
  The function price computes (O12) for \(L<190\) as a cubic in \(k\)
  with \(h_0=1,\ \delta=\lfloor 10^{12}(2/L)\rfloor/10^{12}\), using
  \(R\) for \(x\) in the increasing factors. In (O11) use the individual
  primes when \(z\le13\); otherwise take the reciprocal estimate from Subsection~\ref{ss:odd9}
  times \(\frac12e^{\delta/2+(z+1/2)/2}\). The side of \(z\) used in
  taking the distance to a ramp end follows from the log enclosures
  checked by the program. The integral routine for \(I_j(v,t)\) uses the
  variable \(s=t u\), with left rectangles of width \(1/32\) to 16. The
  tail before division by \(32t\) is bounded by \(32e^{-16}\) since
  \(v>1\). The function amp gives (O6). The variables U, B, H, V in price
  represent \(\alpha,\beta,H,V_1\). Poly.val uses the moments in (O20).
  For \(L\ge190\) use (O13) at \(L+1\) instead, with \(j\log2\le.694j\),
  directly in DP.direct.
\item
  The function mainterm implements (O18) and residue implements
  (O15)--(O16), with (O9) for \(\mathcal E\). Write \(h\) for the numerical
  mesh, \(1/128\) for \(L<110\), \(1/64\) from 110 to \(L<220\), and
  \(1/32\) thereafter. At prime log \(v\), round \(R-v-2y\) up to
  \(ih\). On \(jh\le t<(j+1)h\) bound \(G(R-v-t)\) by (O17) at
  \(2y+(i-j)h\) for \(j<i\), and zero beyond. This is valid by Subsection~\ref{ss:odd6}
  including the extra mesh width. To integrate against this staircase
  expand \(BJ_B\) in exponentials \(e^{-at}\) for \(a=2,\ldots,6\), with
  coefficients \(B,-B-1,1/2,1/6,1/3\). For each term update its signed
  convolution from \(i-1\) by multiplying the old value by \(e^{-ah}\)
  and adding the new \(G\)-bound times the coefficient times
  \((1-e^{-ah})/a\). The negative coefficient uses a lower multiplier on
  the old nonpositive value and a lower integral factor. The staircase
  is the same in all five terms and \(BJ_B\ge0\).
\item
  Table contains primes below \(e^{14}\) by Eratosthenes. Those below
  1000 are taken individually, the rest grouped by the lower log rounded
  down to the mesh, also storing the highest upper log. Use sums of
  \(1/p\) for (O18), and of \(1/(p-1)\) for (O24), keeping a whole group
  if it straddles \(z\). For (O18) take the lower log raised to \(z\) if
  necessary. The extra multiplier \(1+1/(q-2)\) when enabled uses the
  lower log. For (O24) use the upper log in the rising factor and the
  lower log in the falling factor. Above log 14 apply Subsection~\ref{ss:odd9} from
  \(\max(14,z)\) with intervals of width \(h\), mass at most \(h/v\) at
  left endpoint \(v\), allowing the last interval in full. In (O18) an
  extra multiplier 1.000001 on the entire result when extension is
  enabled covers \(q\ge e^{14}\). In (O24) use the upper bound at
  \(y+w+h\) for the discrepancy.
\item
  DP uses mesh \(h\) for upper bounds on log forced moduli, through
  \(L/2\), rounding shifts up. Initialise with the direct bounds at
  empty prefix. Use singleton steps by (O21) below 200, with the option
  of direct costs for the first 14. For remaining primes below
  \(e^{14}\) group consecutively from the first remaining upper log over
  widths \(1/32\) if \(L<110\) and \(1/16\) otherwise, stopping at
  prefix boundaries. The batch method is the rule following (O21). For
  \(z>14\) use forward coordinates from 14 up to \(\eta z\) in the same
  widths to finish the ordinary prefix. For the extension use the
  enumerated part first if \(z<14\), then forward coordinates from
  \(\max(14,z)\) up to at most \(.999y\). Endpoint tests use an upper
  log below \(y\). Take the minimum applicable (O22), with vr an upper
  bound on the all-prime product over the extension.
\item
  The square calculation uses (O25) up to 50000 with prefixes of length
  at most six. For \(z<14\) larger primes below \(e^{14}\) use their
  reciprocal-square sum times \(\min(3B/V_*(z),2.0001(1+U_{28}))\) for
  \textbf{twice} the full square cost, since \(q/(q-1)<1.00005\). Beyond
  \(\max(14,z)\) use the reciprocal-square bound of Subsection~\ref{ss:odd8} and the last
  estimate in (O25). The variable V in trial bounds \(V_*(z)\) from below
  by the batch products.
\item
  Test \(1-L_0-D/2-E/2-\text{best}-10(R+.694)e^{-L/2}/V_*(z)\) with
  those upper allowances for the deductions. For example, on
  \([190.125,190.25]\) the lower bound before discards is .998147225291
  and the four deductions \(D/2,E/2,\text{best}\) and the discard bound
  are .684007040928, .000009333765, .311671592735 and .000000048028. The
  row fields D and E give the halved deductions. The rows are in
  \texttt{middle.out}. Its summary is
\end{enumerate}

\begin{verbatim}
blocks=1944 worst=2459209835 at=190125000000000 (1e12 units)
\end{verbatim}

This proves positivity for the middle range.

\subsection{Uniform continuation}
\label{ss:odd11}

In \texttt{tail.cpp} use \(x\ge400,\ z=.098x,\ y=(x-z)/3\). Put
\(a=z/x=.098,\ b=y/x,\ h=1/20000\). First let \(X\le x\le Y\) in the
consecutive finite blocks of the program. The grid is for log moduli
divided by \(x\), and the normalised ramp width is at most \(w_*=.5/X\).

\paragraph{Simplified charges}

In (O18) bound \(G\) at the top argument with both thresholds set to
\(y\), and integrate \(J_B\) by its mass bound \(1/6\). This gives \[
 f(v)=\frac{\log((1-v-b)/b)}{2(1-v)}
 \begin{cases}1,&v<b+w_*,\\2/3,&v\ge b+w_*,\end{cases}
 \qquad a\le v<1-2b.
\] For \(v=(\log q)/x\), this decreasing function times \(1+.694/X\)
bounds the continuous contribution per \(1/q\) before the extra
multiplier. Integrate with \(dv/v\), left rectangles of width .00002,
using the Subsection~\ref{ss:odd9} discrepancy at \(a\). The code rounds \(b\) down in the log
and up for the first branch. The additional .00001 covers the multiplier
and (O16). In detail, \(y\ge .3x,\ x\ge400\), so the \(b\) of (O15) is
below .51. Its braces are below 4, hence \(m_0\le e^{-y/2}/y^2\). At
\(\delta=0\), (O7) gives \(H<3/y,\ V_1<1/y\), and (O9) gives
\(\mathcal E<10/y\). Thus \(\mathcal R<100e^{-.15x}\). The multiplier is
at most \(1+2e^{-.098x}\), the reciprocal mass on this range below 2 by
Subsection~\ref{ss:odd9}, and the continuous contribution per reciprocal below 1. These bounds
suffice already at 400.

For (O24) sum over \(a\le v<b+w_*\) with step \(h\), the same two
endpoint rules and .00055 discrepancy as in Subsection~\ref{ss:odd10}. The loss in (O23) and
the whole square cost together are below .0002 by \(V_*(z)\ge1/(2.1z)\)
and (O25) with \(\sum_{q\ge e^z}q^{-2}\le .16e^{-z}\). These estimates
decrease from 400. The same simplified charges apply on a half-line with
lower endpoint \(X\).

\paragraph{Finite blocks}

For a forced product of normalised log at most \(i\le .5\), the direct
estimates before the factor \(2^j\) are \[
 (2.5Y)e^{-(.5-i)X},\qquad 10Y^2 e^{-(.4755-i)X}.
\] For the second we use a finite bound only for log of the full
displayed expression below 4, so \(i<.4755\). These follow from (O19),
(O13). Sieve in normalised steps of \(h\), as in (O21), using singleton
primes with optional direct estimates for the first 14, then batches of
width \(1/32\) in unscaled logs up to 14, dividing upper logs by \(X\).
For the remainder up to \(z\) use the backward coordinates of Subsection~\ref{ss:odd9} divided
by \(x\), from \(14/(\eta Y)\) rounded down through \(a\). This covers
the entire segment for all \(X\le x\le Y\). For the extension use
forward coordinates divided by \(x\) from \(a\), testing endpoints up to
.18 plus a mesh increment. The widths are at most \(2h\) and at most
\(1/16\) of the left endpoint. At candidate endpoint \(t\) take \(a/t\)
in (O22); all primes so included have normalised logs \(\le\eta t<b\).
Start with the unextended estimate and search only while
\(T+U_0\le1/2\). Apply the positivity test with the simplified charges.

\paragraph{The infinite block}

Let \(x\ge80000\). First impose all eligible primes below log
\(s_0=x/5000\). For any disjoint forced product of normalised log at
most .491 on the ordinary side or .440 on the switched side, both
normalised errors after this initial sieve are at most \(10^{-12}\).

To prove it, partition the small prime logs into \([s_j/2,s_j)\),
\(s_j=s_0/2^j,\ j=0,1,\dots\). On each block \(\sum g\le1.4\). For
\(s_j/2<\log4\) sum odd primes below 16. Otherwise set \(v=s_j/2\). For
\(2v\le22\) use the log product bound \(\log(2+2e^{-v}/v)\) and add at
most \(1/2\) by summing \(1/(p(p-1))\) over integers \(\ge4\). For
\(2v>22,\ v<14\) use the large upper bound at \(2v\), the small lower
bound at \(v\), and the same correction. For \(v\ge14\) apply Subsection~\ref{ss:odd9}.
Omitting primes cannot hurt.

Let \(B_j\) be inclusion-exclusion through even degree \(n_j=18+2j\) on
the hit indicators in block \(j\), and \(E_j\) the elementary symmetric
polynomial of degree \(n_j+1\). The true no-hit indicator lies between
\(B_j-E_j\) and \(B_j\), with \(B_j\ge0\), by the alternating binomial
identity (for \(m>0\) hits the partial sum to degree \(n\) is
\((-1)^n{m-1\choose n}\)). Hence the product is bounded above by
\(\prod B_j\) and below by that product minus
\(\sum E_j\prod_{i\ne j}B_i\), by telescoping. Only finitely many blocks
are nonempty.

In the independent density model the true block probability \(V_j\) is
at least \(e^{-2.8}\) since \(-\log(1-g)\le2g\). Divide expectations by
the true product. The relative error is at most \[
 \left(\sum_j r_j\right)\prod_j(1+r_j),\qquad
 r_j=e^{2.8}\frac{1.4^{19+2j}}{(19+2j)!}.
\] Indeed the relative expectation of \(E_j\) is at most \(r_j\), that
of \(B_j\) is between 1 and \(1+r_j\), and the difference of the
approximants is bounded as indicated. This is less than
\(3\cdot10^{-13}\) by a geometric series. The switched reference mass is
below one.

Each polynomial separately has coefficients of absolute value at most
one on squarefree products. The lower correction families, distinguished
by their unique overfull block, are disjoint. Every product has log at
most \(\sum n_j s_j+s_0=41s_0=.0082x\). Each of the extra
\textbf{unnormalised} hits has character coefficient mass 1. There are
at most \(e^{.0082x}\) terms. Normalise the small-prime part by its
product, with inverse at most \(2.1s_0<x\). By (O5) as in (O19) with no
prefix, allowing all product logs up to \(.4992x\), or by (O13), the
remaining errors are at most \[
 2.5x^2 e^{-.0008x},\qquad 10x^3 e^{-.0273x},
\] respectively. Here (O13) is applied per unit of coefficient mass, with no prefix, which its proof allows for log conductor up to \(.4482x\); the condition ``below 46'' of Subsection~\ref{ss:odd7} concerns only prefixes. For (O13) the full log is at most \(.4482x\). Both
estimates are below \(10^{-13}\) at 80000 and decrease. This proves the
initialisation.

For larger normalised forced logs take infinite upper error and the
trivial lower error \(m_*\). Apply the finite-block procedure starting
at normalised prime log \(1/5000\) instead of \(14/x\), using backward
coordinates from \(a\). The discrepancy hypothesis holds since
\(s_0\ge16\). The last computational row of \texttt{tail.out} applies to the
whole half-line. It prints the lower endpoint twice. The summary is

\begin{verbatim}
finite blocks=57 worst=6744398589 infinite=4479442884 (1e-12)
\end{verbatim}

\textbf{Counting the representations.} In both ranges the certified
margin exceeds .0024. A repeated factor has exhausted the score in Subsection~\ref{ss:odd2},
and each positive term has \(p\nmid N\) and \(m\) odd. Thus \(2pm\) is
squarefree. Each term before normalisation weighs at most \(B/4\), so
the number of qualifying primes is greater than \[
 \frac{.0024\,MV}{6}\frac4B=\frac{.0024\,NV}{3B}.
\] For \(z\ge3\) the bound \(V\ge1/(2.1z)\) of Subsection~\ref{ss:odd9} still holds, by
\(e^{.58}(1+2e^{-1.5}/3)<2.1\) and input (G2). Also \(z\le x/8<B/8\)
throughout, by the chosen cutoffs (the middle rows are checked again in
\texttt{crosscheck.py}). Since \(330\cdot.0024\cdot8>3\cdot2.1\), this proves the
stated quantitative analytic theorem.

\subsection{Arithmetic verification and the unconditional
\label{ss:odd12}
range}

\textbf{Rounding.} Use assertions throughout. The C++ analytic programs
use fixed point with unit \(10^{-12}\), signed 64-bit stores, signed
128-bit intermediates for scaled operations. The functions up, down, m,
d, ml, dl in \texttt{fixed.h} are respectively integer ceiling and floor
division, scaled product and quotient rounded toward \(+\infty\), and
the same toward \(-\infty\). Integer divisions elsewhere on nonnegative
quantities round down. Unsuffixed mesh lengths in the code are exact
multiples of the unit. The sentinel and comparisons are performed before
display rounding. The programs can be built with overflow traps or
undefined-behaviour checks. In particular shifts for the powers of two in
direct estimates run only through 14.

For a log ratio reduce to \(2^k v,\ 1\le v<2\), and use \[
 \log v=2\sum_{j\ {\rm odd},\,1\le j\le25}
 ((v-1)/(v+1))^j/j+\epsilon,\qquad 0\le\epsilon\le 3(1/3)^{27}/27.
\] Use the two adjacent grid points bracketing \(\log2\). The lower
routine rounds the argument and positive powers down. For the prime
table, \(0\le k\le20\). In units of last place, the error of each
successively stored odd power is at most 3, since the update multiplies
twice by a number at most \(1/3\) with two downward roundings (if the
old error is \(e\), the new one is at most \(e/9+1/3+1+2/3\)). The total
log error is less than \(20+1+13+6\sum_{j\le25,\ j\ {\rm odd}}1/j<100\)
units. For general upper logs take the negative lower log of the inverse
ratio.

For \(e^{-v},\ 0\le v<28\), evaluate the degree-20 exponential
polynomial at \(v/32\) by the downward nested recursion, take the
reciprocal upwards, and square upwards five times. For \(v\ge28\) return
one unit. For positive arguments through 14, use \(v/16\) rounded up,
starting the degree-20 nested calculation with 2 in place of 1 for the
top coefficient (the tail is less than the last term), and square
upwards four times. Only the five small negative exponentials for the
signed convolution need two-sided error. Here \(0\le v\le6/32\). On
dividing by 32 the argument is below .006. The error per nested step is
bounded by 2 units for the product and division, plus 2 for rounding the
argument, plus .006 times the previous error. The omitted exponential
tail is below one unit even before scaling back. Thus the reciprocal has
error below 8 units; all subsequent operands are at most 1 so
\(32\cdot8+31<500\) units suffice. The signed update uses the
exponential upper bound minus 500 for a lower bound, and subtracts 1000
units from the upper integral factor when a lower bound is required.
These factors stay positive. This proves the rounding directions used in
Subsection~\ref{ss:odd10}. No floating point quadrature or prime table from another run enters
the tests.

The short numerical comparisons are in \texttt{constants.py} and \texttt{extra.py}. The
former uses positive rational logs through odd degree 49 after binary
reduction, with residual at most \(3(1/3)^{51}/51\) per series, and
through degree 200 for \(e^v,\ 0\le v\le50\), with remaining sum bounded
by twice the next term. The lower bound for \(\pi\) uses
\(\pi/4=4\arctan(1/5)-\arctan(1/239)\) (tangent addition gives 1 in the
first quadrant), with alternating series bounds. The harmonic sum
through 10000 minus \(\log10000\) bounds \(\gamma\) from above by
integral comparison. For (O1) sum \(\log p/(p^\sigma-1)\) through 10000.
The routine zratio forms an upper log on scale \(10^{22}\) by rounding
the argument upwards, adding one unit for the series tail. Subtracting
100 units gives a lower log: the 13 binary shifts cost at most 26 units,
the 25 terms cost 25, and the argument change costs less than 3 by the
derivative of \(2\operatorname{arctanh}\). The lower exponential for
\(p^\sigma\) uses the positive series at one thirty-second of this
reduced exponent followed by five squarings. For \(n>10000\) use
\(1.001\int_{10000}^\infty(\log u)u^{-\sigma}du\) since the integrand
decreases and \(1/(1-n^{-\sigma})\le1.001\). For powers of exponent at
least three use upper reciprocal square roots by integer square root,
bounding the tail above 10000 by \(2/(3\cdot99)\) by integration. The
output includes

\begin{verbatim}
upper -zeta prime/zeta x1e6 570884 314716
higher power majorant x1e6 709967
\end{verbatim}

\textbf{Unconditional finite check of the orientation \(N=2q+m\).} The programs \texttt{small.py} and \texttt{finite.cpp} test \(N-2q\) for odd primes \(q\), so they verify \(N=2q+m\) with \(\Omega(m)\le2\), the orientation of Theorem~\ref{thm:chen}; Proposition~\ref{prop:finite3}, in the orientation \(p+2m\), is proved in Subsection~\ref{ss:odd14} by \texttt{special.py} through 200000 and \texttt{uniform.cpp} above it, with the exceptions listed there. The file \texttt{small.py} initialises a
factor-count array to zero and adds one to each multiple of every prime
power. A base is prime exactly when its entry is still zero when
reached, since any composite has a smaller prime factor. The search up
to 200000 with \(N=2p+m,\ p\) an odd prime not dividing \(N\),
\(m>1,\ \Omega(m)\le2\), fails only for \(3,5,7,9,15\) (\texttt{small.out}).
For these five, \(2+(N-2)\) gives the product bound; for \(N=5,7,9,15\) the doubled-prime form is \(N=2\cdot2+m\) with \(m=1,3,5,11\), and \(N=3\) has none with \(m\ge1\).

For the remaining range \texttt{finite.cpp} uses the integer index \(i\) for
\(2i+1\). For a job testing \(\ell\le i\le H\) it sieves the indices of
the prospective odd complement, crossing out every multiple of every odd
prime through \((2H+1)^{1/3}\), possibly more. An uncrossed positive
integer no larger than \(2H+1\) has at most two prime factors, since
otherwise its least prime factor is at most this cube root. The base
primes are generated by Eratosthenes through 60000, and \(60000^3>2H+1\)
is checked.

Specifically an odd prime \(p\) crosses out indices congruent to
\(\lfloor p/2\rfloor\bmod p\). The masks cover the odd primes through 97
with period the product of their factors in 64-bit words (a multiple of
the required period in bits). For larger primes the first offset is
computed modulo \(p\) from the starting index of the segment. After each
segment the next unprocessed offset minus the segment length is the new
first offset. A set bit at \(i-q\) certifies the complement
\(2(i-q)+1=N-2q\) for an odd prime \(q\). The two shifts in the inner
loop supply exactly these bits across word boundaries, with
\(1\le q\bmod64\le63\). The assertion \(q<8192\) ensures that the 128
preceding words suffice, provided initially by starting that far before
the first tested word and subsequently by copying the last 128 words.
All first indices are at least 100000 so complements are positive.
Endpoint masks clear just the bits outside the job. The missing mask
must become zero on every tested word. Splitting the interval into eight
jobs uses successive floor endpoints, so their union is the required
interval. In particular \(\Omega(2q(2(i-q)+1))\le4\) even with repeated
factors.

The run with block numbers \(0\le j<8\) checks every
\(100000\le i\le4\cdot10^{12}\), with no gaps between blocks. The file
\texttt{finite8.out} holds the eight block rows (the first four from the original run, the next four from its continuation). Its largest reported required prime is 1777 at
\(N=6672781866391\); this is a record for the particular sufficient
sieve only. The first eight blocks suffice for overlap; the program was
also run further, but we state nothing beyond \(8\cdot10^{12}+1\).

\textbf{Reproduction.} Run \texttt{sh run.sh} for the analytic certificates and
the small scan, or \texttt{sh run.sh} full to include the eight segmented blocks.
Use Python 3 with assertions and Clang C++17 with signed 128-bit
integers. The drivers compare with the supplied outputs. The exploratory
programs of the original working folder are not included and are not part of this proof.

\subsection{Further checks}
\label{ss:odd13}

The following calculations check parts of the argument a second way.
Neither is required by the analytic proof.

\begin{itemize}
\tightlist
\item
  \texttt{first.py} recalculates \(29\le x\le29+1/16\) with its own cutoffs \(z\)
  just below \(\log23\), \(y=8.643\), \(w=.5,\ \delta=.069\). The switch
  stops at \(z\). Instead of the grid of forced moduli, (O21) is expanded
  at the actual integer arguments, and the moments in (O20) are replaced
  by summing over every subset of the prefix. This version uses separate
  prime sums through 200000 (beyond \(e^{R-2y}\)), a trivial square tail
  over all larger integers, and trapezoidal integration of the convex
  decreasing integrands for \(I_j\) after the substitution in Subsection~\ref{ss:odd10}. It
  sums kernel masses at step \(1/256\) directly. The auxiliary scale is
  \(10^{18}\). The reduced-log sum through degree 45 has a 250-unit
  allowance including the downward log of 2 and the power roundings.
  Positive exponentials use degree 200 and twice the next term, and
  negative ones an upper reciprocal of the positive partial sum rounded
  down. For the small negative exponential steps, 50 units cover the
  roundings and truncation. At the junction of the two upper estimates
  in (O17), the bounds can jump down. The comparison uses the
  monotonicity of the exact \(G\) before taking either bound. This
  recalculation gives a margin \(2908889631801588/10^{18}\).
\item
  \texttt{crosscheck.py} parses all interval endpoints and verifies the reported
  margin arithmetic. For the infinite block it repeats the calculation
  in Python integers at a normalised grid \(1/16000\), with initial
  errors as in Subsection~\ref{ss:odd11} and a fixed switch endpoint .145. In bounding (O24) it
  charges the full mark all the way through the ramp. The logarithm in
  the principal term uses \(2\operatorname{arctanh}\) through degree 39
  with argument at most \(1/2\), powers rounded up and one final unit
  for the tail. The resulting margin is \(5639606494/10^{12}\).
\end{itemize}

\subsection{Uniform shape in the finite
\label{ss:odd14}
check}

There is a separate, stronger finite test. It uses the same orientation
as the analytic theorem. For the initial scan through 200000, \texttt{special.py}
sieves as in \texttt{small.py}, also marking nonsquarefree multiples whenever the
exponent of a prime power is at least two. It searches the odd primes
\(p<N\) with \(p\nmid N\) for which \(m=(N-p)/2\) is odd, squarefree and
\(\Omega(m)\le2\). With \(m\ge1\) only 3 fails. With \(m>1\) precisely
\(3,5,7,9,15\) fail. For \(5,7,9,15\) one can take \(p=N-2,\ m=1\).

For the rest use \texttt{uniform.cpp}. For each \(i\) test two targets \(4i+1\)
and \(4i+3\). The odd complement is \(2j+1\). A prime \(p\equiv3\bmod4\)
is used for the first target, and \(p\equiv1\bmod4\) for the second. In
either case \[
 j=i-\lfloor(p+1)/4\rfloor .
\] The source bits are sieved at all odd primes through 16000. Also
strike \(j=2t(t+1)\) for every integer \(t\ge0\), precisely the odd
squares. A remaining complement satisfies
\(1<m\le4\,000\,000\,000\,001<16000^3\), so is a prime or a product of
two distinct primes larger than 16000. All the tested \(p\)'s are at
most 16000, and consequently \(p\nmid m\).

The alignment and overlap proof of Subsection~\ref{ss:odd12} applies with 64 preceding words
and shifts at most 4000. Here a whole-word shift is possible and the
code handles its zero residual shift separately. The initial index is
50000. Blocks have outer endpoints \(250000000000\,k\), with the first
starting at 50000; each earlier block ends just before the next starts.
The eighth block includes the last index \(2\cdot10^{12}\) for its first
target only. The code counts tested bits separately and asserts both the
expected total and an empty missing mask. Each completed line of
\texttt{uniform.out} therefore certifies the asserted form throughout its printed
interval. All eight blocks passed, with counts \(499999900000\), six
times \(500000000000\), and \(500000000001\). Their union is all odds
from \(200001\) through \(8000000000001\). The largest recorded first
prime required by this particular sieve occurs at \[
 4\,839\,188\,564\,303=4597+2\cdot2\,419\,594\,279\,853.
\] Together with \texttt{special.out} this proves the finite uniform assertion.
Combining it with Subsection~\ref{ss:odd11} gives the stated uniform form for every odd
\(N\ge5\).

\textbf{Further reproduction.} The command sh run\_extra.sh checks the
two alternative computations and the small squarefree scan. Use sh
run\_extra.sh full to repeat \texttt{uniform.cpp} as well. To repeat all the
optional continuation blocks, compile \texttt{finite.cpp} as in \texttt{run.sh} and run
the executable with arguments 4 23. The script \texttt{checklog.py} checks the
rows of the three finite logs for continuity and verifies the reported
witnesses by trial division. It also tests all earlier allowed primes
for each reported uniform witness. This row check complements the
exhaustive bit computations and does not take their place.

\section{Why the weighted sieve stops short of four for odd \texorpdfstring{$N$}{N}}\label{sec:limits}
For odd $N$, the bound $\Omega(ab)\le4$ asks for $\Omega(m(N-2m))\le3$. Without the Riemann hypothesis,
Propositions~\ref{prop:finite}, \ref{prop:finite2} and~\ref{prop:finite3} give it for $N\le8\cdot10^{12}+1$ and
Theorem~\ref{thm:chen} above $e^{18106}$; with it, Theorem~\ref{thm:allodd} gives it for every odd $N$. The finite ranges
are direct searches, and both analytic results use Chen's switching principle. The weighted sieve of
Theorems~\ref{thm:main}--\ref{thm:weighted}, with the weights used here, does not reach it in the large range: replacing the threshold $5$ by $4$
in \eqref{a:9} lowers the no-hit term alone by $1-D_{7249}>0.98$, while the certified margins are about $0.003$.

A computation suggests a stronger limitation that does not depend on the chosen weights; we record it as a model
computation, not as a theorem. Model the two factors by two lists of positive
reals, each summing to $v$ (the logarithmic sizes of the prime factors in units of $w$), allow zero, one or two prescribed small
entries in $(0,1]$, and give the remaining entries arbitrary nonnegative prices depending on side and size, vanishing at the full
remaining size of a side. If every configuration with four entries must carry total price at least $W\ge0$, then
$f(v-U)\,W\le\int_1^v(h_1+h_2)\,dt/t$, where $f$ is the envelope of the lower table of Section~\ref{sec:lower} and $U$ the size
of the prescribed entries; this would mean that no choice of the weights, cut-offs or multipliers in this framework gives a
strict gain at three factors of $F$. We have not written a proof of this. What is checked, in integer arithmetic by
\texttt{barrier.py}, is a finite discretisation: for the rows in \texttt{patterns.txt} (found by \texttt{search\_barrier.py})
the discrete capacities, masses and deficit thresholds satisfy the required inequality with minimum slack $0.00039436$. The
passage from these rows to measures on the continuous model, the interpolation between the certified sizes and the cases with
one or two prescribed entries are not proved here. Only the fixed-weight calculation of the previous paragraph is a proved
limitation. Methods that use correlations
between different primes, such as Chen's switching principle, are not covered by it; Sections~\ref{sec:chen} and~\ref{sec:odd} use
it for odd $N$, and the even case is the subject of \cite{LS26}.

\section{Lean formalisation of the logical skeleton}\label{sec:lean}
The file \texttt{lean/\allowbreak LeanProofs/\allowbreak AlmostPrimeSums.lean} (Lean~4 with Mathlib;
Appendix~\ref{app:comp}) proves a conditional implication for the case $I=(0,N)$, $\alpha=h$, $\beta=d=1$, that is, the
first assertion of Theorem~\ref{thm:main} without the count, the size conditions and the selection. Its main theorem
\texttt{four\_five} states that every $N\ge2$ is $a+b$ with $a,b\ge1$, $ab$ squarefree and $\Omega(ab)\le4$ or $5$
according to the parity of $N$, under three hypotheses: \texttt{DirectCheck}, which is the existence of a good $m$ for
$2\le N\le5\cdot10^6$ and is verified by \texttt{direct.c}, not by Lean; the existence of a \texttt{MiddleCertificate} for
each $N$ in each of the $376$ blocks $q^i\le N/(2h)\le q^{i+20}$; and the existence of a \texttt{LargeCertificate} for
each $N$ with $\log(N/(4h))\ge87$. The certificates are structures whose fields are a set of candidates, scale parameters, weights and inequalities; the
candidate sets, parameters and weights are left abstract, so the hypotheses that such structures exist already contain the
substantive existence argument, and Lean checks only the deduction from them. For a middle block the fields are a survivor
lower bound $GX$ and a charge upper bound $\mathcal TX$ with $\mathcal T<(5-\theta)G$, where Lean normalises the charge by
$b\log q$. For the large range the field \texttt{main} is a strict aggregate surplus: the weighted charge summed over
\emph{all} candidates is less than the weighted allowance summed over the candidates with $F$ squarefree. This is not
\eqref{a:9} summed over the squarefree candidates; it is the aggregate form that Section~\ref{sec:large} establishes, with
the cost of the exclusions, from Lemma~\ref{lem:smooth}, the Poisson law, the error tables, \texttt{prep.py},
\texttt{large.cpp} and \cite[Lemma~A.1]{DJ25}. The structures are not instantiated from the program outputs.

Without hypotheses the file proves the passage from a good $m$ to the pair $(a,b)=(N-hm,hm)$ with $ab=hF$; the local facts
of Section~\ref{ssec:forms} for the case at hand (for an odd prime $p$ and a unit $h$ modulo $p$, at most two classes of
$k$ with $p\mid(2k+1)(N-h(2k+1))$, and at most one if $p\mid N$); the passage from each certificate to a good $m$, through
the pointwise inequality \eqref{a:9} and its unweighted form used in Section~\ref{sec:middle}, which are the lemmas of the
Lean skeleton of \cite{J27} applied to $F$; and the covering of all $N\ge2$ by the three ranges ($376$ blocks,
$4q^{1320}<5\cdot10^6$ and $2.1\,(2.7182818286)^{87}\le q^{8840}$). The certificates are stated in terms of Lean-defined
objects (the candidates $m$, the product $F=m(N-hm)$ and its factorisation), so the step from the certified inequalities to
the theorem is checked rather than assumed. The computations, the Fourier estimate \eqref{a:3}, the Poisson law, the error
tables, the interval recursion and the Mertens bounds are not formalised, nor are the count, the size conditions,
Theorems~\ref{thm:interval} and~\ref{thm:weighted} in general, Section~\ref{sec:coprime} and
Proposition~\ref{prop:finite}. Sections~\ref{sec:chen} and~\ref{sec:odd} are not formalised. A suite of $18$ proof-sensitivity variants of the file (weaker bounds, fewer
blocks, shifted thresholds, a wrong parity factor, dropped hypotheses, and some strengthened conclusions that this file
does not prove) is rejected by Lean in every case with an error in the mutated file, while the file itself compiles
(variant 014, which deletes a hypothesis field, is rejected because the proof uses that field); the runner, the suite and one log per variant are in \texttt{lean/};
the only axioms used are \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, as recorded in
\texttt{lean/axiom-validation.txt}.

\appendix
\section{Computations and how to reproduce them}\label{app:comp}
The programs and outputs accompany this preprint in one folder. Run \texttt{sh run.sh uniform} with Python~3.9 or later,
Clang and Clang++ on a system with $64$-bit \texttt{long}, $8$-bit bytes and signed $128$-bit integers;
\texttt{sh run.sh} adds the long finite search of Proposition~\ref{prop:finite}. Every proof program asserts its own
conclusions, including the exact exception sets and records stated in the text; the C and C++ programs refuse to compile
with assertions disabled and the Python programs refuse to run under \texttt{-O}; and \texttt{run.sh} compares each
regenerated \texttt{.out} file listed below with a stored copy in \texttt{expected/} and stops at the first difference; the
intermediate files \texttt{initial.txt} and \texttt{deficit.out} are regenerated but not compared. \texttt{start.py} and
\texttt{search\_barrier.py} are exploratory and not part of any proof. The proof programs use no floating-point arithmetic. The file \texttt{initial.txt} is written by \texttt{prep.py} and read by \texttt{large.cpp}.
\begin{verbatim}
direct.out:  h=1 total=5000000 exceptions=3 max_prime_m=751 at=3807404
             h=2 total=4999999 exceptions=5 max_prime_m=743 at=9456677
             h=1 total=2500000 max_span=2734 at=4894852
             h=2 total=2499999 max_span=1434 at=4942943
prior.out:   R = 5 blocks = 376 max = (49972, 8820, 72707, 6350)
             min count coefficient in millionths, i = (16345, 8820)
prep.out:    loss terms rounded up in millionths: 112242 16299 23179 6623 10 1
             scaled kernel maximum 655177/277200
large.out:   blocks 245 minimum general 3167484843 full 3100154906
audit.out:   cross-checked grid coverage, base, loss and margin in 490 rows
barrier.out: blocks 10 rows 471 minimum slack/1e12 394360000
finite.out:  through=100000000001 total=49995000001 max_odd_q=2719
record.out:  92635306249 = 92635300811 + 2 * 2719 odd primes tried 396
\end{verbatim}
In \texttt{direct.out} the first two lines are the search for representations by two distinct odd primes ($p+q$, resp.
$p+2q$) through $10^7$, with the listed exceptions, and the last two the uniform check of Section~\ref{sec:finite}, whose
required number of successes is enforced by an assertion for every input.
Independent checks: \texttt{run.sh uniform}, run twice from clean copies of the package, reproduced every output of
the proof byte for byte. A separate checker based on a smallest-prime-factor sieve confirmed the direct range for every
$2\le N\le5\cdot10^6$ with the exact logarithm and the true size cut-offs, and the literal statement of
Theorem~\ref{thm:main}, over all pairs, for $N\le20000$. Floating-point reimplementations of the interval certificate and of
the block computation of Section~\ref{sec:large}, written from the text, reproduced the maximum test value $4.99716$ and the
margins of the first and last blocks to six decimals; the six losses were recomputed to $30$ digits. The finite search
behind Proposition~\ref{prop:finite} was checked on three slices of $2\cdot10^6$ odd inputs, including the record, and on
$4000$ random inputs, but not rerun in full. These reimplementations are checks, not certificates.

The folder \texttt{chen/} holds the programs of Section~\ref{sec:chen}: \texttt{sh chen/run.sh} reruns \texttt{check.py},
\texttt{margin.py} and \texttt{record.py} and compares their outputs, and \texttt{sh chen/run.sh full} adds the finite search
of Proposition~\ref{prop:finite2}.
\begin{verbatim}
check.out:   distribution and bin constants OK
             pre-sieve and exceptions OK
             density, Selberg and remaining error allowances OK
margin.out:  f,D,T,S,net units 1e-6 990265 694975 382162 282998 12291
             rounded net lower bound per million: 4009
record.out:  rows 40 total 1999995000001 max least q 3617
             2929019798513 = 2929019791279 + 2 * 3617 odd primes tested 505
\end{verbatim}
An independent check of Section~\ref{sec:chen} read the six external results at their sources and found them quoted
correctly, without re-deriving them; recomputed the sieve functions, the distribution allowances and the final margin in
$40$-digit floating point, obtaining a net $0.00404$ (and $0.00401$ with the rounded constants); tested \eqref{c:charge}
pointwise at $N=100001$, $300001$, $1000001$ with no violation; and reproduced three full blocks and four windows of the finite
search against a separate program.

The programs of Section~\ref{sec:odd} are in the folder \texttt{odd/}: \texttt{sh run.sh} reruns \texttt{small.py},
\texttt{constants.py}, \texttt{extra.py} and the certificates \texttt{middle.cpp} and \texttt{tail.cpp} (with \texttt{fixed.h},
\texttt{cost.h}, \texttt{mainterm.h}), and \texttt{sh run.sh full} adds the eight blocks of \texttt{finite.cpp};
\texttt{sh run\_extra.sh full} reruns the squarefree search \texttt{uniform.cpp} with \texttt{special.py}, the second
computations \texttt{first.py} and \texttt{crosscheck.py} of Subsection~\ref{ss:odd13}, and the row checker \texttt{checklog.py}.
Each driver compares every output with the stored copy. The certificates use integer arithmetic with unit $10^{-12}$ and assert
a positive margin on every block.
\begin{verbatim}
small.out:   h 2 bound 2 exceptions [3,5,7,9,15] max least p 43 at 159619
special.out: minimum m 2 exceptions [3,5,7,9,15] max least p 109 at 145151
middle.out:  blocks=1944 worst=2459209835 at=190125000000000 (1e12 units)
tail.out:    finite blocks=57 worst=6744398589 infinite=4479442884 (1e-12)
finite8.out: to 8000000000001, max_q=1777 at=6672781866391
uniform.out: to 8000000000001, max_p=4597 at=4839188564303
\end{verbatim}
An independent check of Section~\ref{sec:odd} re-derived every displayed inequality, reimplemented the middle and tail
certificates from the text in floating point (with margins at least as large at every tested point, for example $0.00269$
against $0.00246$ at $\log(N/2)=190.125$), tested the unsieved switched mass, the character twists, the bound (O5) and the pointwise charge inequality by brute force, and reran all sixteen finite blocks.

\paragraph{Data and code.} The programs and outputs listed above accompany this preprint, together with the folder
\texttt{lean/}: the Lean file of Section~\ref{sec:lean}, the project configuration (\texttt{lakefile.toml},
\texttt{lean-toolchain}, \texttt{lake-manifest.json}, Lean~4.36 with Mathlib), the mutation runner \texttt{mutate.py}, the
suite \texttt{almostprimesums.toml} and one log per variant.

\section*{Acknowledgement and use of AI}
% Before submission: check the target venue's AI policy (gate J6).
The question of improving the all-$N$ bound with the sieve of \cite{J27} was raised by Mike Lawler \cite{Lawler27}. The author
used AI tools in this work. OpenAI's Codex found the proofs, including those of Sections~\ref{sec:chen} and~\ref{sec:odd}, wrote the
certificate programs and refereed a draft. Anthropic's Claude Fable checked the proofs independently, re-derived the
inequalities of Section~\ref{sec:odd}, reimplemented its certificates and reran the computations. Anthropic's Claude (Opus~5.5) reran the certificates, checked the
constants and the citations, wrote the Lean formalisation and drafted the text. The author is responsible for the content.

\section*{Version history}
Version 1 (2 January 2027). Version 2 (2 January 2027) adds the references to Huixi Li's theorem \cite{Li19}, which it incorrectly
associated with Theorem~\ref{thm:chen}, and to its extension \cite{Li22}, and to the paper in Lawler's repository \cite{Lawler27b}, which first proved
the bounds four and five of Theorem~\ref{thm:main}; the statements, proofs and certificates are unchanged. Version 3
(2 January 2027) corrects the attribution of Version 2: Theorem~\ref{thm:chen}, in the orientation $N=2p+P_2$, is an
explicit case of Li's theorem on $ap+bP_2$ \cite{Li22}, and Li's earlier theorem \cite{Li19} is the orientation of
Theorem~\ref{thm:odd}. It adds the references \cite{RLi23,Ross76,Lawler27c}, states in Section~\ref{sec:odd} several steps
that were used without being stated, renames the heading of the finite check of Theorem~\ref{thm:chen}'s orientation, and
says where the programs are. These points were found in the note and AI referee reports sent by Mike Lawler \cite{Lawler27c}, whom
the author thanks. The theorem statements and the certificate values are unchanged.

\end{document}